\documentclass[11pt,english]{article}

\usepackage[margin=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[inline]{enumitem}
\usepackage[nopatch=footnote]{microtype}
\usepackage{xurl}
\usepackage{setspace}
\usepackage[square,sort,comma,numbers]{natbib}
\usepackage{thmtools}
\usepackage{thm-restate}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\theoremstyle{plain}

\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\usepackage{cleveref}

\Crefname{thm}{Theorem}{Theorems}
\Crefname{lem}{Lemma}{Lemmas}
\Crefname{prop}{Proposition}{Propositions}
\Crefname{cor}{Corollary}{Corollaries}
\Crefname{claim}{Claim}{Claims}
\Crefname{defn}{Definition}{Definitions}
\Crefname{rem}{Remark}{Remarks}

\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\e}{\mathrm e}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\hypersetup{pdftitle={Polynomial diameter bounds for alternating and symmetric groups}}
\title{Polynomial diameter bounds for alternating and symmetric groups}
\author{
    Matija Buci\'c\thanks{Faculty of Mathematics, University of Vienna, Vienna, Austria. This research was funded in whole or in part by the Austrian Science Fund (FWF) 10.55776/AST2416125. Email: \href{mailto:matija.bucic@univie.ac.at} { \ttfamily matija.bucic@univie.ac.at}. } 
\and
Fankang He%
    \thanks{Faculty of Mathematics, University of Vienna, Vienna, Austria. Email: \href{mailto:fankang.he@univie.ac.at} {\ttfamily fankang.he@univie.ac.at}.}
\and
Filip Ku\v{c}er\'ak
    \thanks{Institute of Mathematics, Leipzig University, Augustusplatz 10, 04109 Leipzig. This author was supported by the Alexander von Humboldt Foundation in the framework of the Alexander von Humboldt Professorship of Daniel Kráľ endowed by the Federal Ministry of Education and Research. Email: \href{mailto:filip.kucerak@mis.mpg.de} {\ttfamily filip.kucerak@mis.mpg.de}.}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that there is an absolute constant $C$ such that every undirected Cayley graph of the alternating group $A_n$ or the symmetric group $S_n$ has diameter at most $n^C$. This proves Babai's diameter conjecture for alternating groups. 
Our proof avoids the classification of finite simple groups. 
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let $S$ be a generating set of a finite group $G$. Write $\ell_S(g)$ for the least number of factors from $S\cup S^{-1}$ whose product is $g$, and put
\[
        B_R=B_R(G,S)=\{g\in G:\ell_S(g)\le R\}.
\]
The diameter $\diam(G,S)$ of the undirected Cayley graph $\operatorname{Cay}(G,S)$ is the least $R$ for which $B_R=G$. We may always replace $S$ by $S\cup S^{-1}$.

Babai's conjecture~\cite[Conjecture~1.7]{bs92} asserts that $\diam(G,S)\le(\log|G|)^{O(1)}$ for every nonabelian finite simple group $G$, uniformly in $S$. For $G=A_n$ with $n\ge 5$, this amounts to a polynomial bound in $n$. Babai and Seress~\cite{bs88} proved the upper bound $\exp((1+o(1))\sqrt{n\log n})$ for both $A_n$ and $S_n$. Helfgott and Seress~\cite[Main Theorem]{helf-seress} subsequently obtained the quasipolynomial bound
\[
        \diam(A_n,S)\le\exp\!\bigl(O((\log n)^4\log\log n)\bigr).
\]

We prove the following polynomial upper bound which establishes Babai's conjecture for alternating groups. All logarithms are natural unless a base is indicated.

\begin{restatable}{thm}{mainthm}\label{thm:main}
There is an absolute constant $C>0$ such that, for every $n\ge3$ and every generating set $S$ of $A_n$,
\[
    \diam(A_n,S)\le n^C.
\]
\end{restatable}

Since $A_n$ has index two in $S_n$, Schreier's lemma (see, e.g.,~\cite[Lemma~3.8]{helf-seress}) implies that the same polynomial bound holds for $S_n$ after increasing $C$. 

The proof of Helfgott and Seress uses a reduction for transitive groups due to Babai and Seress~\cite[Theorem~1.4]{bs92}. This is where the classification of finite simple groups enters their induction~\cite[discussion following Corollary~1.2]{helf-seress}. Helfgott discusses the same issue for his growth theorem~\cite[Section~1, Theorem~1.4]{helfgott}. Under an additional conjecture, Dona obtained a classification-free diameter bound for transitive groups~\cite[Conjecture~4.5 and Theorem~4.7]{dona}.

Our proof avoids the classification of finite simple groups. We induct on the degree in a volume criterion for $16$-transitive groups (\Cref{prop:volume-to-diameter}). At each reduction in degree, \Cref{lem:centralizers} gives a $16$-transitive action directly. 

\subsection{Proof overview}

Write $L=\log n$. We may assume that $n$ is sufficiently large. It suffices to find a short nonidentity permutation moving at most $0.51n$ points. Indeed, we can then reduce its support by taking the cube of a commutator with a suitable conjugate. Iterating this argument and taking one more commutator gives a three-cycle. Short conjugations give all three-cycles, and at most $n$ of them suffice to express any even permutation. We give the details in \Cref{sec:preliminaries}.

For a ball of radius $W$ put
\[
        T=\log_n|B_W|=\frac{\log|B_W|}{L}.
\]
The images of $k$ points can be specified in at most $n^k$ ways. Thus at least $n^{T-k}$ elements of $B_W$ agree on these points. We use this observation in two ways. We study how the remaining images are distributed, and we take quotients of elements with the same prescribed images to find short words fixing the prescribed points.

\textbf{Step 1} (\Cref{sec:large-order,sec:small-rotations,sec:dimension}).
Our first aim is to obtain $T\ge HL$ at polynomial radius, for a sufficiently large absolute constant $H$. If a short word has order greater than $n^2$, we use its cycles to send any ordered tuple of $\ceil{(2H+2)L}$ distinct points to any other, unless we have already found a word of small support. Counting the images of one tuple gives the required bound. If all words in a suitable ball have order at most $n^2$ and the diameter is large, an eigenvector of a random walk on the group gives an action by affine isometries. Reducing the dimension gives an upper bound on the return probability. This yields a lower bound on the size of the ball.

\textbf{Step 2} (\Cref{sec:almost-invariant,sec:separation,sec:averaging,sec:harmonics,sec:block-mixing,sec:extra-coordinate}).
Assuming that no word of small support occurs, we use $T\ge HL$ to construct random words which send each ordered tuple of a prescribed length nearly uniformly to the set of all such tuples. We first prove a spectral gap on tuples of length $O(L)$. We then extend the estimate to longer tuples by conditioning on the images of an initial segment. The main estimate, \Cref{lem:conditional-averaging}, compares the resulting conditional averages with averages over all relabellings of the points.

\textbf{Step 3} (\Cref{sec:centralizers,sec:iteration}).
Put $D=\ceil{L^4}$. While $T<4D$ we use the short words obtained in Step~2 to increase $T$ or to pass to an action of smaller degree. For the latter, we take a word $h$ with many fixed points. If the ball grows too little, many of the conjugates of $h$ coincide. The corresponding quotients commute with $h$, and their restrictions to a subset of its fixed points allow us to apply induction. We formulate the induction for $16$-transitive groups so that it applies to these restrictions. One such application suffices to reach $T\ge4D$.

\textbf{Step 4} (\Cref{sec:recovery,sec:last-range} and \Crefrange{sec:precision}{sec:iteration}).
At $T\ge4D$ we have a law on short words acting nearly uniformly on ordered $D$-tuples. We improve its error by taking independent products. We then keep track of the largest length $k$ at which we retain a relative error bound of $n^{-100k}$. We can finish as soon as $T$ reaches a fixed positive power of $n$, by \Cref{cor:polynomial-criterion}. The same is true if $k$ reaches such a power, since every ordered $k$-tuple is then an image of any fixed one. Until that happens, we increase one of $T$ and $k$ without decreasing the other. The quantity
\[
        \log k+\log T\le 2\log n
\]
controls the total increase in the logarithm of the radius. The main point is to extend the law to longer tuples when the growth of the ball is too small to pay for the increase in radius on its own.

Suppose first that some short nonidentity word fixes at least $n^{1-\tau}$ points, where $\tau=10^{-160}$. In \Cref{sec:many-fixed} we select a family of words with many fixed points and control both the intersections of their fixed sets and the number of points on which two members agree. By weighting the event that the image of a prefix lies in a translate of a fixed set, we obtain a contraction on functions of the remaining entries.

In the other case, \Cref{sec:tree,sec:lists} give a family $\mathcal A\subseteq B_W$ of size at least $n^{0.99T}$ and a set of at least $n^{0.49}$ points $y$ with $|\mathcal A y|\le n^{10^{-180}}$. Thus we can leave some images of a prefix unspecified and later sum over short lists of possibilities. In \Cref{sec:tensor,sec:suffix} we bound the cost of this operation by a second moment on the complement of the prefix. This allows us to increase $k$ by a fixed proportion at the cost of a constant factor in the radius.

The argument for Step~1 is independent of the growth estimates. We give it after completing the induction. In \Cref{sec:main-proof} we combine the two arguments and deduce the result for $S_n$ by passing to the subgroup $A_n$ of index two.

\medskip
\noindent\textbf{Statement on the use of AI.}
The proof presented in this paper was found by ChatGPT~6.3 Astra over the course of multiple rounds of interaction with the authors. 
We had previously obtained a weaker improvement with the help of ChatGPT~6 and spent several months working towards a better understanding of the earlier proof. 
In the process, we substantially simplified the argument and removed its dependence on the classification of finite simple groups. 
Subsequent interactions with ChatGPT~6.3 Astra led to the nearly polynomial bound presented in the first version of this paper and eventually to the polynomial bound established here. 
The present manuscript was almost entirely generated by AI, and we are currently preparing a human-written version.

\section{Preliminaries and reduction to a three-cycle}\label{sec:preliminaries}

Write $[n]=\{1,\ldots,n\}$, and let $S_n$ and $A_n$ denote the symmetric and alternating groups on $[n]$. Permutations act on the left, so $(gh)x=g(hx)$. For a permutation $g$ put
\[
        \Fix(g)=\{x:gx=x\},\qquad \supp(g)=[n]\setminus\Fix(g).
\]
By a \emph{word of small support} we mean a word representing a nonidentity permutation of support size at most $0.51n$. We use $B_U B_V\subseteq B_{U+V}$ and $B_U^{-1}=B_U$ throughout. In particular, if two distinct elements $g,h\in B_W$ agree on at least $0.49n$ points, then $h^{-1}g\in B_{2W}$ is a word of small support.

For a finite set $X$ let $\Omega_k(X)$ be the set of ordered $k$-tuples of distinct elements of $X$. Write $\Omega_k=\Omega_k([n])$ and
\[
        (n)_k=|\Omega_k|=n(n-1)\cdots(n-k+1),
        \qquad (n)_0=1.
\]
There is one empty tuple. For $0\le k\le n/2$ we shall use
\[
        0\le k\log n-\log (n)_k
        =\sum_{j=0}^{k-1}-\log(1-j/n)
        \le \frac{k(k-1)}n,
\]
since $-\log(1-t)\le2t$ for $0\le t\le1/2$.

We write $gP$ for the tuple obtained by applying $g$ to each entry of $P$, and $BP=\{gP:g\in B\}$ for a set $B$ of permutations. When using set operations on a tuple we identify it with its set of entries. A group is $k$-transitive if its action on $\Omega_k$ is transitive. For $k\le n-2$, the map taking the entries of one ordered $k$-tuple to the corresponding entries of another extends to an even permutation, since we may interchange two unused images to correct the parity.

For a subgroup $G\le S_n$, the orbit of $x$ is $Gx=\{gx:g\in G\}$. The pointwise stabilizer of a set $P$ consists of the elements of $G$ fixing every point of $P$. The setwise stabilizer consists of those mapping $P$ onto itself. A permutation $v$ centralizes $G$ if $vg=gv$ for every $g\in G$. We shall repeatedly use the fact that if such a $v$ fixes $x$, it fixes the whole orbit $Gx$, since $v(gx)=g(vx)=gx$.

From here through \Cref{sec:iteration} we allow $S$ to generate any $16$-transitive subgroup of $S_n$, unless a different hypothesis is specified. We take $S=S^{-1}$ and $L=\log n$. Constants in $O(\cdot)$ and $\ll$ are absolute unless a dependence is indicated. In particular $Wn^{O(1)}$ denotes a radius at most $Wn^C$ for some absolute $C$.

\subsection{Random words on ordered tuples}

For a probability law $\mu$ on a finite set we write $\supp(\mu)$ for the set of outcomes of positive probability. We write $\delta_x$ for the point mass at $x$ and $\operatorname{Unif}(X)$ for the uniform law on a nonempty finite set $X$. A law on permutations is \emph{symmetric} if $g$ and $g^{-1}$ have the same distribution. The convolution $\mu*\nu$ is the law of $gh$ for independent $g\sim\mu$ and $h\sim\nu$, and $\nu^{*q}$ is the law of a product of $q$ independent samples from $\nu$. We say that a law is supported at radius $R$ if it is supported on $B_R$. We use $1\pm\varepsilon$ for a number in $[1-\varepsilon,1+\varepsilon]$.

The total variation distance of two probability vectors $p,q$ is
\[
        \frac12\sum_x|p_x-q_x|=\max_E|p(E)-q(E)|.
\]
To see this, take $E=\{x:p_x>q_x\}$. This distance cannot increase under a common random transition, by the triangle inequality. If two joint laws have the same first marginal, their distance is the mean distance between the corresponding conditional laws, by summing first over the second coordinate.

For an action on a finite set $\mathcal X$, let $U_g e_x=e_{gx}$ on the standard basis of $\mathbb R^{\mathcal X}$. The transition matrix $P=\mathbb E U_g$ has entry $P_{yx}=\Pr(gx=y)$. Its rows and columns sum to one. Write $J$ for uniform averaging. For a symmetric law, $P$ is self-adjoint and its \emph{spectral gap} is the largest $\delta$ such that
\[
        \frac12\mathbb E_{x,g}|f(gx)-f(x)|^2
        \ge \delta\,\mathbb E_x|f(x)-\mathbb E_x f(x)|^2
\]
for every real $f$, where $x$ is uniform and independent of $g$. Indeed the left side equals $\langle f,(\id-P)f\rangle$ in the uniform inner product. Diagonalizing on the orthogonal complement of the constants shows that the gap is one minus the largest eigenvalue there. If we stay put with probability $1/2$ and otherwise take a symmetric step, the matrix is $(\id+Q)/2$ for a symmetric contraction $Q$, so all eigenvalues are nonnegative. It follows that
\[
        \|P^b-J\|\le(1-\delta)^b\le\e^{-b\delta}
\]
in Euclidean operator norm. We use $\|\cdot\|$ for the Euclidean norm of a vector or the corresponding operator norm of a matrix, and $M^*$ for the transpose of a real matrix $M$.

For the action on ordered tuples, we recall the random walk argument of Babai, Beals and Seress~\cite[Section~2]{bbs}, in the form used by Helfgott and Seress~\cite[Lemmas~4.1--4.2]{helf-seress}.

\begin{lem}\label{lem:tuple-walk}
Let $1\le k\le n-2$ and suppose that $\ang{S}$ is $k$-transitive. There is a random word $h$ of length $n^{O(k)}$ such that, for every $1\le j\le k$,
\[
        \Pr(hX=Y)=\frac{1\pm n^{-3}}{(n)_j}
        \qquad (X,Y\in\Omega_j).
\]
\end{lem}

\begin{proof}
Starting with the trivial subgroup, successively adjoin a generator outside the current subgroup and its inverse. Each step at least doubles the order, so we obtain a symmetric generating subset of size $q\le2\log_2(n!)$. The graph on $\Omega_k$ given by this subset is connected.

Put $N=(n)_k$. At each step stay put with probability $1/2$ and otherwise apply a uniform generator from the subset. The gap is at least $1/(2qN^2)$. Indeed, take a simple path from a minimum to a maximum of a nonconstant real function $f$. By Cauchy--Schwarz the sum of the squared differences along this path is at least $(\max f-\min f)^2/N$. Each edge is traversed in each direction with probability at least $1/(2qN)$ from a uniform start, and the variance of $f$ is at most $(\max f-\min f)^2$. Substitution in the gap inequality proves the claim.

After $\ceil{2qN^2\log(Nn^3)}$ steps the norm of the difference from $J$ is at most $n^{-3}/N$. This bounds the absolute error of each entry. The number of steps is $n^{O(k)}$, and summing over completions gives the assertion for $j<k$.
\end{proof}

\subsection{Reducing the support}

For $A_n$ and $S_n$, Babai, Beals and Seress~\cite[Theorem~1.1]{bbs} proved a polynomial diameter bound when some nonidentity generator moves at most $\delta n$ points, for any fixed $\delta<1/3$. Bamberg et al.~\cite[Theorem~1.3]{bamberg} raised the threshold to $0.63n$.

We need a reduction that assumes only $16$-transitivity. We use the idea of cubing a commutator described by Bamberg et al.~\cite[Section~1.1, (NEW2)]{bamberg}. The threshold $0.51n$ suffices here and allows us to start with a permutation moving slightly more than half the points.

\begin{prop}\label{prop:small-support}
Suppose that $\ang{S}$ is $16$-transitive and $n$ is sufficiently large. If $B_W$ contains a word of small support, then
\[
        A_n\subseteq B_{Wn^{O(1)}}.
\]
\end{prop}

\begin{proof}
Choose $a\ne\id$ in $B_W$ with $M=\supp(a)$ of size $m\le0.51n$. Put $\delta=m/n$ and $f=1-\delta$. For a permutation $h$ let
\[
        b=hah^{-1},\qquad N=hM,\qquad I=M\cap N,
        \qquad c=aba^{-1}b^{-1}.
\]
We show that, whenever $m$ exceeds an absolute constant, we can choose $h$ of polynomial length so that $c^3\ne\id$ and $|\supp(c^3)|\le0.98m$.

\textbf{The expected support.}
First take $h$ uniform in $S_n$. We have
\[
        \supp(c)\subseteq I\cup aI\cup bI.
\]
Indeed, a point of $M\setminus N$ can move only if its $a$-preimage belongs to $I$, and a point of $N\setminus M$ can move only if its $b$-preimage belongs to $I$. Outside $M\cup N$ both permutations act trivially. Now $\mathbb E|I|=m^2/n$. For $x\in M$ the event $x\in I\cap aI$ requires both $x$ and $a^{-1}x$ to belong to $N$. These points are distinct, so
\[
        \mathbb E|I\cap aI|=m\frac{(m)_2}{(n)_2}=n\delta^3+O(1).
\]
Applying $h^{-1}$ gives the same estimate for $I\cap bI$. Counting $I$ first and then the parts of $aI$ and $bI$ outside $I$ gives
\[
        \mathbb E|\supp(c)|\le n(3\delta^2-2\delta^3)+O(1).
\]

Call $x\in I$ \emph{isolated} if $a^{\pm1}x\notin N$ and $b^{\pm1}x\notin M$ for both signs. Then $c$ sends $x$ to $ax$, $ax$ to $bx$, and $bx$ to $x$. This three-cycle meets $I$ only in $x$, so distinct isolated points give disjoint three-cycles. Cubing $c$ fixes all their points.

Fix $x\in M$. With probability $\delta$ the point $z=h^{-1}x$ lies in $M$. Conditional on this, the preimages of $a^{\pm1}x$ lie outside $M$ with probability at least $f^2-O(1/n)$. On this event the images of $a^{\pm1}z$ have yet to be exposed, since these inputs belong to $M$ and differ from $z$. Both images lie outside $M$ with conditional probability at least $f^2-O(1/n)$. In each estimate we sample one or two distinct points without replacement after excluding at most three points. Thus the errors are uniform in $m$. The expected number of isolated points is at least $n\delta^2 f^4-O(1)$, whence
\begin{equation}\label{eq:cube}
\begin{aligned}
        \mathbb E|\supp(c^3)|
        &\le n(3\delta^2-2\delta^3-3\delta^2 f^4)+O(1)\\
        &=m\bigl(1-f(1-2\delta+3\delta f^3)\bigr)+O(1)
        \le0.96m+O(1).
\end{aligned}
\end{equation}
For $\delta\le0.45$ the expression $1-2\delta+3\delta f^3$ is at least $0.10$. For $0.45<\delta\le0.51$ it is at least $-0.02+3(0.45)(0.49)^3>0.13$. In both cases $f\ge0.49$.

\textbf{Ensuring that the cube is nontrivial.}
Suppose $m>4$. We prescribe four images under $h$. If $p,x,y$ are three consecutive distinct points of an $a$-cycle, take $u\notin M$ and prescribe
\[
        h(p,x,y,u)=(u,x,y,p).
\]
Then $bu=x$, $bx=y$ and $bp=p$. Hence $cx=y$ and $cy=x$. Otherwise $a$ is an involution containing two transpositions $(u\,x)$ and $(y\,v)$. Send $u,x$ to $x,y$ and two distinct fixed points of $a$ to $u,v$. Then $b$ interchanges $x,y$ and fixes $u,v$. On these four points $ab$ is a four-cycle and $c=(ab)^2$ is a product of two transpositions. In both cases $c^3\ne\id$.

The conditional expectation still satisfies \eqref{eq:cube}. To see this, start with a uniform $h$ and impose each prescribed image by interchanging the current image with the required one. At each step the remaining bijection is uniform, since each resulting bijection has the same number of preimages. We change at most eight values of $h$. The number of disagreements between two permutations is invariant under left and right multiplication and under inversion. As $c^3$ contains twelve occurrences of $h^{\pm1}$, the triangle inequality bounds the change in its support size by $96$.

\textbf{Choosing a short conjugating word.}
Use \Cref{lem:tuple-walk} with $k=16$ and condition on the same four images. To compute $c^3x$ at any fixed $x$, we need at most twelve successive evaluations of $h$ or $h^{-1}$. Each consistent list of answers, together with the four prescriptions, specifies a partial bijection on at most sixteen inputs. Before conditioning, its probability is within a factor $1\pm n^{-3}$ of its probability for a uniform permutation. This holds also for the conditioning event, which has positive probability. Summing over the disjoint lists for which $c^3x\ne x$ and dividing by the probability of the prescriptions changes the conditional probability of moving $x$ by $O(n^{-3})$. Summing over $x$ preserves \eqref{eq:cube}.

Thus for $m$ above an absolute constant $m_0$ some such $h$ gives $|\supp(c^3)|\le0.98m$. Since
\[
        \ell_S(c^3)\le12\bigl(\ell_S(a)+\ell_S(h)\bigr),
\]
after $O(\log n)$ repetitions we have a nonidentity word of length $Wn^{O(1)}$ moving at most $m_0$ points.

\textbf{Obtaining a three-cycle.}
With $a$ now denoting this last word, fix $x\in M$. Take the law of \Cref{lem:tuple-walk} on pairs, conditioned on $hx=x$. For each $y\in M\setminus\{x\}$ the conditional probability that $hy\in M$ is at most $(1+O(n^{-3}))(m-1)/(n-1)$. Thus
\[
        \mathbb E|(hM\cap M)\setminus\{x\}|=O(m_0^2/n)<1.
\]
We may therefore arrange $I=\{x\}$ at polynomial cost. This point is isolated, so the support inclusion and the cycle computation show that $c$ is exactly one three-cycle.

The graph on ordered triples is connected and has at most $n^3$ vertices. Conjugating along paths in it gives every three-cycle. Finally, writing each cycle as a product of transpositions expresses any even permutation as an even number of at most $n-1$ transpositions. Pair them consecutively. Equal transpositions cancel, two distinct transpositions with a common point give a three-cycle, and on four distinct points we have
\[
        (i\,j)(k\,l)=(i\,k\,j)(i\,k\,l).
\]
Thus at most $n$ three-cycles suffice, which proves the proposition.
\end{proof}

\section{An almost invariant relation on ordered tuples}\label{sec:almost-invariant}

Fix $K\ge1$. Our first aim is to obtain a spectral gap on $\Omega_{\ceil{KL}}$ at polynomial cost. We pass from $k$ to $k+1$ points at a cost bounded by a fixed power of $1+L/k$. If this fails, we obtain an almost invariant subset of $\Omega_{k+1}$. In this section we use such a subset to construct a random set of points from $O(k+L)$ labels. In \Cref{sec:separation} we use the images of these labels to determine the images of most points.

The idea of separating pairs of points by a small number of random choices occurs in Babai's work on distinguishing sets~\cite[Lemma~5.4]{babai81} and in his splitting lemma~\cite[Lemma~3.1]{babai82}. Helfgott and Seress~\cite[Proposition~5.2]{helf-seress} give a splitting lemma for sets of permutations. Here the relation is only approximately preserved, so we must control the number of points whose images we fail to determine.

Let $6\le k<\ceil{KL}$, and let $\sigma,\xi,\nu$ be probability laws on $S_n$. Suppose that $\sigma$ is symmetric with spectral gap at least $1/2$ on $\Omega_k$ and that the transition probabilities of $\xi$ on $\Omega_6$ are within relative error $n^{-50}$ of uniform. Put
\[
        m=1+L/k,\qquad \lambda=\tau m^{-4},\qquad \varepsilon=\lambda^{10},
\]
where $\tau>0$ is a sufficiently small absolute constant. Suppose that $E\subseteq\Omega_{k+1}$ has density $0<\theta\le1/2$ and satisfies
\begin{equation}\label{eq:almost-invariant}
        \mathbb E_{g\sim\rho}|E\triangle gE|\le\varepsilon|E|
        \qquad(\rho=\sigma,\xi,\nu).
\end{equation}
All implicit constants in this construction are absolute. We take $n$ sufficiently large in terms of $K$ and $\tau$, so in particular $k^2/n=o(\lambda^9)$.

\subsection{Bounding the number of completions}

Consider the marginal of the uniform distribution on $E$ on any $j\le k$ specified positions. We claim that its probability mass function $f$ satisfies
\[
        \sum_{X\in\Omega_j}\bigl|f(X)-1/(n)_j\bigr|\le 2\varepsilon.
\]
Indeed, lifting functions from $\Omega_j$ to $\Omega_k$ gives the same lower bound on the gap. Applied to the indicator of a set $B\subseteq\Omega_j$ of density $p$, the gap inequality gives
\[
        \mathbb E_{g\sim\sigma}|B\triangle gB|/(n)_j\ge p(1-p).
\]
Let $X,Y\in\Omega_j$ be independent and uniform, and take $g\sim\sigma$ independently. Then $\mathbb E|\mathbf 1_B(X)-\mathbf 1_B(Y)|=2p(1-p)$. Integrating over the sets $B=\{f>u\}$, $u\ge0$, gives
\[
        \mathbb E|f(X)-f(Y)|
        \le 2\mathbb E_{X,g}|f(X)-f(gX)|
        \le 2\varepsilon/(n)_j.
\]
The last inequality follows from \eqref{eq:almost-invariant}, since taking a marginal cannot increase the $\ell^1$ distance. Averaging over $Y$ inside the absolute value proves the claim.

Write the entries of a tuple as $k-1$ labels followed by two points $x,z$. Put
\[
        d=(n-k)\theta,\qquad D=(1+\lambda)d.
\]
Call an entry of a $k$-coordinate marginal \emph{excessive} if it has mass greater than $(1+\lambda)/(n)_k$, or equivalently if it has more than $D$ completions in $E$. The total mass of excessive entries is at most $2\varepsilon(1+\lambda)/\lambda=O(\lambda^9)$. Delete a tuple if omitting $x$ or omitting $z$ gives an excessive entry. Also delete it if more than $(k-1)/10$ of the label positions give excessive entries upon omission. Averaging over these positions and applying Markov's inequality, we obtain a relation $E_0$ satisfying
\[
        |E\setminus E_0|\ll\lambda^9|E|,
        \qquad \mathbb E_{g\sim\rho}|E_0\triangle gE_0|\ll\lambda^9|E|
        \qquad(\rho=\sigma,\xi,\nu).
\]
In particular $E_0$ is nonempty and $D\ge1$.

For a list $Z\in[n]^{k-1}$, let $A_Z$ be the directed graph on $[n]$ with an edge $z\to x$ if $(Z,x,z)\in E_0$. The graph is empty if the labels repeat, and every in-degree and out-degree is at most $D$. Write $|A_Z|$ for the number of edges. For independent uniform entries of $Z$ and independent $g\sim\rho$, counting tuples gives
\begin{equation}\label{eq:graphs}
        \mathbb E_Z|A_Z|\ge(1-O(\lambda^9))nd,
        \qquad
        \mathbb E_{Z,g}|gA_Z\triangle A_{gZ}|\ll\lambda^9nd.
\end{equation}
Indeed, the two expectations are $|E_0|/n^{k-1}$ and $\mathbb E_{g\sim\rho}|gE_0\triangle E_0|/n^{k-1}$, respectively, and $(n)_k/n^k=1-O(k^2/n)$.

\subsection{Many lists from the same labels}

Put $\ell=k-1$. There are $Q\ge2$ binary strings of length $\ell$ with $\log Q\gg k$ such that any two differ in at least $\ell/4$ positions. We use Gilbert's covering argument~\cite[Theorem~1]{gilbert}. Take a maximal family with this property. The balls of Hamming radius $\floor{\ell/4}$ about its members cover the cube, and each has size at most
\[
        \sum_{j\le\ell/4}\binom{\ell}{j}
        \le 3^{\ell/4}(1+1/3)^\ell.
\]
The base $3^{1/4}(1+1/3)$ is strictly less than $2$.

For $1\le q\le Q$, fix $q$ of these strings. At each position sample two independent uniform labels, independently across positions. Each string selects one of the two labels at every position, giving lists $Z_1,\ldots,Z_q$.

Fix $z,x$ and expose the labels selected by the first of two distinct strings. The conditional probability that $z\to x$ occurs for the second string is at most $10D/n$. Indeed, at least $\ell/4$ positions use fresh labels. If the edge occurs, then at least $\ell/4-\ell/10$ of these give nonexcessive entries on omission. At each fresh position, conditional on all other labels, the probability of the edge occurring with this entry nonexcessive is at most $D/n$, by counting completions. The expected number of such positions is at most $\ell D/n$, proving the bound.

\subsection{Constructing the random set}

We construct $U=U(P)\subseteq[n]$ as a function of a list $P$ of independent uniform labels. We keep track of a deterministic target size $t$. Initially $P$ consists of one label, $U$ is its singleton and $t=1$. At each step we choose $q$ deterministically, append $2\ell$ independent labels to $P$ and form the $q$ lists above from these new labels. Replace $U$ by the union of its out-neighbours in the $q$ graphs and put $t'=qdt$.

After $i=O(m)$ steps, for $g$ of law $\xi$ or $\nu$ independent of $P$, we have
\begin{equation}\label{eq:equivariance}
        \max_z\Pr(z\in U)\le (1+\lambda)^i t/n,
        \qquad \mathbb E|gU(P)\triangle U(gP)|\ll i\lambda^9t.
\end{equation}
The first bound follows by induction, since each point has at most $qD$ possible predecessors counted with multiplicity. For the second, compare the two sets after one further step. An old discrepancy contributes at most $qD$ times its size. For the discrepancy between the graphs, it suffices to count changed edges starting in $gU(P)$. Conditional on $g$ and the new labels, each point belongs to this set with probability at most $(1+\lambda)^it/n$. Thus \eqref{eq:graphs} shows that the expected discrepancy divided by the target size satisfies
\[
        e_{i+1}\le(1+\lambda)e_i+O((1+\lambda)^i\lambda^9).
\]
As $e_0=0$ and $m\lambda\le\tau$, this proves \eqref{eq:equivariance}.

Let $b=\mathbb E(t-|U|)_+/t$, where $a_+=\max(a,0)$, and define $b'$ similarly after one more step. We claim that for $t\ge1$,
\begin{equation}\label{eq:shortfall}
        b'\le b+O(\lambda)+100t'/n.
\end{equation}
Take $h\sim\xi$ independently. Since $U(hP)$ has the same law as $U(P)$, we may use $hU(P)$ in place of $U(P)$ before the step at a cost of $O(i\lambda^9)(1+\lambda)$ in $b'$, by \eqref{eq:equivariance} and the out-degree bound. Before applying $h$, retain only $s=\min(|U|,\ceil{t})$ points of $U$ in any fixed order. This can only increase the shortfall.

Conditional on the old labels, let $J$ count all outgoing edges from the images of the retained points, with multiplicities. By one-point mixing and \eqref{eq:graphs},
\[
        J\le sqD,\qquad \mathbb E J\ge(1-O(\lambda^9))sqd.
\]
It follows that $\mathbb E(t'-J)_+\le qd(t-s)_++O(\lambda)sqd$, since $(sqd-J)_+\le sqD-J$.

The loss in passing from $J$ to the number of distinct endpoints is at most the number of pairs of edges with a common endpoint. For distinct sources, two-point mixing gives the conditional upper bound
\[
        (1+n^{-50})\frac{(s)_2}{2(n)_2}\,n(qD)^2
\]
on the expected number of such pairs, by summing the squared in-degrees over endpoints. For a common source the edges must come from different strings. Exposing the first list and using the preceding conditional probability bound gives at most $s\binom q2D(10D/n)$ in expectation. Since $s\le2t$ and $t\ge1$, the two bounds sum to at most $100(t')^2/n$. Dividing by $t'$ and using $(t-s)_+=(t-|U|)_+$ proves \eqref{eq:shortfall}.

Set $c_0=10^{-12}$ and $c_1=10^{-9}$. While $t<c_0n/d$, take
\[
        q=\min\{Q,\floor{c_1n/(td)}\}.
\]
Each multiplier $qd$ is at least $1.8$, since $D\ge1$ and $q\ge2$. If $q<Q$, then $t'\ge(c_1-c_0)n$ and the construction stops. Otherwise $\log(Qd)\gg k$. There are therefore $O(1+L/k)=O(m)$ steps, and the sum of $t'/n$ over them is at most $3c_1$ by geometric growth. By \eqref{eq:shortfall}, $b\le O(m\lambda)+300c_1<0.001$ for sufficiently small $\tau$. By \eqref{eq:equivariance}, $\mathbb E|U|\le (1+O(m\lambda))t$. Using $\mathbb E\bigl||U|-t\bigr|=\mathbb E|U|-t+2bt$ and Markov's inequality yields
\begin{equation}\label{eq:set-size}
        c_0n/d\le t\le c_1n,\qquad
        \Pr(t/2\le |U|\le 2t)\ge0.95,\qquad
        |P|=O(k+L).
\end{equation}
Here $|P|$ denotes the length of the list. We will use the lower bound $t\theta\ge c_0$.

\section{Separating points and extending the spectral gap}\label{sec:separation}

We retain the hypotheses and notation of \Cref{sec:almost-invariant}. In particular the relation $E$ satisfies \eqref{eq:almost-invariant} for all three laws.

\begin{lem}\label{lem:separation}
Suppose that any two distinct elements of $\supp(\nu)$ agree on fewer than $0.6n$ points. Then
\[
        \max_g\nu(g)\ge n^{-C(k+L)}
\]
for an absolute constant $C$.
\end{lem}

\begin{proof}
We construct a vector of real numbers for each point $x$. With high probability these vectors separate almost all points. Moreover, knowing the images of $O(k+L)$ labels under $g\sim\nu$ will allow us to approximate the vector at $x$ from $gx$. We first obtain the matrix estimates needed for these two assertions.

\textbf{The matrix of the relation.}
Split the $k-1$ labels as a common prefix $X$ of length $k-4$ and a triple $b$. Choose $X$ uniformly in $\Omega_{k-4}$. Let $Y$ be the complement of the entries of $X$ in $[n]$ and put $N=|Y|$. Define a matrix $G_X$ with rows $(x,z)\in\Omega_2(Y)$ and columns $b\in[n]^3$ by
\[
        G_X(x,z;b)=\mathbf 1_{E_0}(X,b,x,z)-\theta\mathbf 1_{\Omega_{k+1}}(X,b,x,z).
\]
Let $P_X$ denote the orthogonal projection onto functions of $(x,z)$ with all row and column sums zero. We use counting measure, write $\|\cdot\|$ for the Euclidean or induced operator norm, and put $\|B\|_{\mathrm F}^2=\sum_{i,j}|B_{ij}|^2$. We have
\begin{equation}\label{eq:relation-matrix}
\begin{aligned}
        \mathbb E_X\|G_X\|_{\mathrm F}^2&=(1-\theta+O(\lambda^9))n^5\theta,\\
        \mathbb E_X\|(\id-P_X)G_X\|_{\mathrm F}^2&\ll\lambda^9n^5\theta.
\end{aligned}
\end{equation}
For the first identity, summing over $X$ gives $(1-2\theta)|E_0|+\theta^2(n)_{k+1}$, and we divide by $(n)_{k-4}$.

For the second, project first onto functions of $x$ alone. The sum of a column over $z$ at $x$ is the number of completions in $E_0$ minus $d$ if the remaining entries are distinct, and is zero otherwise. The marginal bound in \Cref{sec:almost-invariant} and the estimate on $|E\setminus E_0|$ give an average absolute value $O(\lambda^9)d$ over $X,b,x$. The absolute value is at most $2d$ by the degree bound. Thus the mean square of the average over $z$ is $O(\lambda^9)\theta^2$. The same estimate holds for the projection onto functions of $z$ alone.

These two bounds suffice. In fact, after removing constants, unit vectors in the two spaces have inner product at most $1/(N-1)$ in absolute value. This follows by writing $\sum_{x\ne z}u(x)v(z)=-\sum_x u(x)v(x)$ for mean-zero $u,v$. Hence $\|u+v\|^2\ge(1-1/(N-1))(\|u\|^2+\|v\|^2)$ in the pair space. Taking the supremum of inner products with unit vectors in the sum of the two spaces bounds the squared projection norm by twice the sum of the individual squared projection norms. Including constants gives \eqref{eq:relation-matrix}.

Put
\[
        H_X=\bigl((P_XG_X)(P_XG_X)^*\bigr)^{1/2},
        \qquad
        H_X^0(p,p')=\mathbb E_{g\in S_n}H_{gX}(gp,gp'),
\]
where $p,p'\in\Omega_2(Y)$ and the average is uniform. We claim that
\begin{equation}\label{eq:invariant-approximation}
        \mathbb E_X\|H_X-H_X^0\|_{\mathrm F}^2\ll\lambda^9n^5\theta.
\end{equation}
For $g\sim\sigma$, the expected squared Frobenius distance between $G_X$ and the matrix with entries $G_{gX}(gp;gb)$ is $\mathbb E_g|E_0\triangle gE_0|/(n)_{k-4}\ll\lambda^9n^5\theta$. Projection commutes with relabelling. The map $B\mapsto(BB^*)^{1/2}$ is $\sqrt2$-Lipschitz in Frobenius norm by the inequality of Araki and Yamagami~\cite[Theorem~1]{araki-yamagami}, applied to adjoints. Indeed, for real symmetric matrices $C,C'$ use an eigenbasis of $C$ on the left and one of $C'$ on the right. The entries of $C-C'$ are $(c_i-c'_j)$ times the inner products of the respective eigenvectors. Replacing the eigenvalues by their absolute values cannot increase the squared sum. Apply this observation to
\[
        \begin{pmatrix}0&B\\ B^*&0\end{pmatrix},
\]
whose absolute value has upper left block $(BB^*)^{1/2}$. The expected squared change of $H_X$ is therefore also $O(\lambda^9)n^5\theta$. Each entry of $H_X$ involves at most $k-4+4=k$ distinct points. For each fixed pattern of equalities among the indices, their possible values form a copy of $\Omega_j$ for some $j\le k$. On each copy $H_X^0$ is the mean of the entries. Applying the gap inequality for $\sigma$ on each copy and adding proves \eqref{eq:invariant-approximation}.

Let $J$ interchange the two coordinates of a pair. On the range of $P_X$ we have
\[
        H_X^0=a\id+b_0J,
\]
where $a,b_0$ are independent of $X$. Indeed, an entry depends only on the coincidences between the two pairs. For a fixed $(x,z)$, summing a function with zero row and column sums over pairs sharing exactly one specified coordinate gives the negative of its value at $(x,z)$ or $(z,x)$. The sum over disjoint pairs follows by subtraction from the total sum, which is zero. On the orthogonal complement of this range $H_X^0$ vanishes, since all the matrices being averaged vanish there.

The symmetric and antisymmetric parts of the range each have dimension $N^2/2+O(N)$, as the zero sums impose at most $2N$ conditions. Their eigenvalues are $a+b_0$ and $a-b_0$, respectively. Averaging over $S_n$ is an orthogonal projection for the inner product obtained by averaging Frobenius inner products over $X$. Since $\|H_X\|_{\mathrm F}^2=\|P_XG_X\|_{\mathrm F}^2$, \eqref{eq:relation-matrix} and \eqref{eq:invariant-approximation} give
\[
        a^2+b_0^2=(1-\theta+O(\lambda^9))n^3\theta.
\]

Let $G'_X$ be obtained from $P_XG_X$ by replacing every singular value above $4\sqrt{n^3\theta}$ by $4\sqrt{n^3\theta}$. Then
\begin{equation}\label{eq:truncation}
        \|G'_X\|\le4\sqrt{n^3\theta},
        \qquad \mathbb E_X\|G_X-G'_X\|_{\mathrm F}^2\ll\lambda^9n^5\theta.
\end{equation}
Indeed, $\|H_X^0\|\le |a|+|b_0|<4\sqrt{n^3\theta}$. In an eigenbasis of $H_X$, the squared excesses above this bound sum to at most $\|H_X-H_X^0\|_{\mathrm F}^2$, by considering the diagonal entries. The second assertion now follows from \eqref{eq:relation-matrix} and \eqref{eq:invariant-approximation}.

\textbf{Separation in mean square.}
Independently of $X$, sample the list $P$ of \Cref{sec:almost-invariant} and $h\sim\xi$, and put $V=hU(P)$ and $s=|V|$. For $B\subseteq[n]$ write $u(B)=\mathbf 1_B-(|B|/n)\mathbf 1$ and put $u=u(V)$. Given a vector $v$ on $[n]$, define $w_x(v)(y,z)=\mathbf 1_{\{y=x\}}v_z$ on $\Omega_2(Y)$. For $b\in[n]^3$ define
\[
        F(x,b)=\bigl(G_X^*w_x(u)\bigr)_b.
\]
In particular $F(x,b)=0$ for $x\notin Y$. Conditional on $P$,
\begin{equation}\label{eq:covariance}
        \|\mathbb E_h uu^*\|\le 2s/n.
\end{equation}
For uniform $h$ the matrix is $s(n-s)/(n(n-1))$ times the projection onto mean-zero vectors, by counting single points and pairs in a uniform $s$-set. For $\xi$ each entry changes by $O(n^{-50})$ by one- and two-point mixing, so the operator norm changes by $O(n^{-49})$. This suffices for $s\ge1$, and $s=0$ is immediate. Consequently for any fixed matrix $B$ with the same row set as $G_X$,
\[
        \mathbb E_h\sum_x\|B^*w_x(u)\|^2\le (2s/n)\|B\|_{\mathrm F}^2.
\]

Fix $P$ with $t/2\le s\le2t$. With probability at least $0.99$ over $X,h$, we have $|V\cap Y|\ge0.99s$ and, except for at most $0.01n$ points $x$,
\begin{equation}\label{eq:score-errors}
        \|(H_X-H_X^0)w_x(u)\|+\|G_X^*(\id-P_X)w_x(u)\|
        \le 0.01\sqrt{tn^3\theta}.
\end{equation}
Indeed $\mathbb E_X|V\setminus Y|=(k-4)s/n$. By \eqref{eq:relation-matrix}, \eqref{eq:invariant-approximation} and \eqref{eq:covariance}, the expected sum over $x$ of the squares of the left sides is $O(\lambda^9)tn^4\theta$. Both assertions follow from Markov's inequality for small enough $\tau$ and large $n$.

On this event take distinct $x,y\in Y\setminus V$ satisfying \eqref{eq:score-errors}, and write $w=w_x(u)-w_y(u)$. We have
\[
        \|w\|^2\ge1.9s,\qquad
        \langle w,Jw\rangle=-2(s/n)^2,\qquad
        \|(\id-P_X)w\|^2\ll(k+1)^2/n.
\]
Each of the two rows contains $|V\cap Y|$ entries of absolute value $1-s/n$, and only $(x,y)$ and $(y,x)$ contribute to the inner product. At most two row sums and two column sums can be nonzero, each of absolute value at most $k+1$, so the projection estimate used in \eqref{eq:relation-matrix} gives the last bound. Since $J$ preserves the range of $P_X$ and its orthogonal complement,
\[
        \langle P_Xw,JP_Xw\rangle=-2(s/n)^2+O((k+1)^2/n).
\]
It follows from $s/n\le2c_1$, $s\ge t/2$ and $\theta\le1/2$ that
\[
        \|H_X^0w\|^2
        \ge (a^2+b_0^2)\bigl(\|P_Xw\|^2-|\langle P_Xw,JP_Xw\rangle|\bigr)
        \ge \tfrac14tn^3\theta.
\]
Using $\|G_X^*P_Xw\|=\|H_Xw\|$ and \eqref{eq:score-errors} twice now gives, for uniform $b\in[n]^3$,
\begin{equation}\label{eq:separation}
        \mathbb E_b |F(x,b)-F(y,b)|^2
        =n^{-3}\|G_X^*w\|^2\ge0.1t\theta.
\end{equation}

\textbf{Fourth moments.}
For each fixed $X,x,b,P$ with $t/2\le s\le2t$ we claim that
\begin{equation}\label{eq:fourth-moment}
        \mathbb E_h|F(x,b)|^4\ll(t\theta)^2.
\end{equation}
Extend $G_X(x,z;b)$ by zero to all $z\in[n]$ and subtract its mean over $z$ to obtain numbers $c_z$. Then
\[
        F(x,b)=\sum_{z\in V}c_z,\qquad
        \sum_z c_z=0,\qquad |c_z|\le2,\qquad B_2:=\sum_z c_z^2\ll d.
\]
The last estimate follows from the bound $D$ on completions and $n\theta^2\ll d$.

First let $h$ be uniform in $S_n$. In the fourth power expansion, the sum of products with $j$ distinct indices has weight $(s)_j/(n)_j\le(s/n)^j$. The sum with one index is at most $4B_2$. With two distinct indices the multiplicities $3,1$ give $\sum_{z\ne z'}c_z^3c_{z'}=-\sum_z c_z^4$, and the multiplicities $2,2$ give at most $B_2^2$, before the multinomial factors. For three distinct indices, summing over a singleton replaces its coefficient by the negative sum of the two remaining coefficients. Thus the sum is $O(B_2+B_2^2)$, and the same holds for four distinct indices by subtraction from $(\sum_z c_z)^4=0$. The fourth moment is therefore
\[
        O\bigl(sd/n+(sd/n)^2\bigr)=O((t\theta)^2),
\]
since $t\theta\ge c_0$. To pass to $h\sim\xi$, expand $(\sum_{z\in U(P)}c_{hz})^4$. Each term uses at most four distinct images and has absolute value at most $16$, so the total change in expectation is $O(n^{-46})$. This proves \eqref{eq:fourth-moment}.

By \eqref{eq:fourth-moment} and Markov's inequality applied to $\sum_x\mathbb E_b |F(x,b)|^4$, with conditional probability at least $0.99$ over $X,h$ all but $0.01n$ points satisfy $\mathbb E_b |F(x,b)|^4\le C_0(t\theta)^2$ for an absolute $C_0$. Combining this with \eqref{eq:set-size} and \eqref{eq:separation}, with probability at least $0.9$ there is a set of at least $0.95n$ points such that for every distinct pair $x,y$ in it,
\[
        \Pr_b\bigl(|F(x,b)-F(y,b)|\ge\gamma\sqrt{t\theta}\bigr)\ge\gamma
\]
for an absolute $\gamma>0$. Indeed, for $Z=|F(x,b)-F(y,b)|^2$ we have $\mathbb E_b Z\ge0.1t\theta$ and $\mathbb E_b Z^2\le16C_0(t\theta)^2$. Apply Cauchy--Schwarz to the contribution from $Z\ge0.05t\theta$.

Take $M=\ceil{C_1L}$ independent uniform triples $b_1,\ldots,b_M$. For sufficiently large absolute $C_1$, with probability at least $0.85$ the preceding set exists and each of its distinct pairs satisfies the separation inequality on at least $\gamma M/2$ triples. In fact, for the number $Z'$ of successes for a fixed pair,
\[
        \Pr(Z'<\gamma M/2)\le 2^{\gamma M/2}(1-\gamma/2)^M
        \le \e^{-\gamma M/8},
\]
and there are fewer than $n^2$ pairs.

\textbf{Recovering the images of points.}
The list of labels we use is
\[
        P^*=(hP,X,b_1,\ldots,b_M).
\]
Choose $g\sim\nu$ independently. From $gP^*$ and $gx$ alone we can compute
\[
        F'_j(gP^*,gx)
        =\bigl((G'_{gX})^*w_{gx}(u(U(ghP)))\bigr)_{gb_j},
\]
where the pair indices now lie in the complement of the entries of $gX$. We claim that
\begin{equation}\label{eq:recovery}
        \mathbb E\sum_x|F(x,b_j)-F'_j(gP^*,gx)|^2\ll m\lambda^9nt\theta.
\end{equation}

First use $gV$ in place of $U(ghP)$ in the second expression. Pull $G'_{gX}$ back by $g$ on both its rows and columns. By \eqref{eq:truncation} and the bound on $\mathbb E_{g\sim\nu}|E_0\triangle gE_0|$, its expected squared Frobenius distance from $G_X$ is $O(\lambda^9)n^5\theta$. These two matrices are independent of $P,h,b_j$. By \eqref{eq:covariance}, averaging over $h$ and the triple bounds the expected squared error summed over $x$ by
\[
        O(\lambda^9)n^5\theta\cdot(2\mathbb E s/n)n^{-3}
        \ll \lambda^9nt\theta,
\]
as $\mathbb E s\ll t$ by \eqref{eq:equivariance}. Next, since centring is an orthogonal projection,
\[
        \mathbb E\|u(gV)-u(U(ghP))\|^2
        \le \mathbb E|gV\triangle U(ghP)|\ll m\lambda^9t.
\]
For the last inequality insert $gU(hP)$ and apply \eqref{eq:equivariance} twice, using that $hP$ has the same law as $P$. For any difference vector $v$ we have $\sum_x\|w_{gx}(v)\|^2\le n\|v\|^2$. Applying the operator bound in \eqref{eq:truncation} and dividing by $n^3$ for the uniform triple gives \eqref{eq:recovery}.

Now sample $g'$ from the conditional law of $g$ given $P^*,gP^*$, independently of everything else given these two lists. If we fix all the original choices except $g$, the list $P^*$ is fixed and $g$ has law $\nu$. Averaging the conditional distribution of $g'$ over the possible image lists recovers $\nu$. Thus \eqref{eq:recovery} also holds with $g'$ in place of $g$. Summing over $j$ and applying Markov's inequality shows that with probability at least $0.95$, for each $f\in\{g,g'\}$ all but $0.01n$ points $x$ satisfy
\[
        \sum_{j=1}^M |F(x,b_j)-F'_j(fP^*,fx)|^2\le\gamma^3Mt\theta/16.
\]
Here we use $m\lambda^9\le\tau^9$ and take $\tau$ sufficiently small in terms of $\gamma$.

Suppose this event and the separation event both hold. Put $v=(g')^{-1}g$. For at least $n-2(0.05+0.01)n$ points $x$, both $x$ and $vx$ lie in the separated set and satisfy the respective error bounds for $g$ and $g'$. Since $gx=g'vx$ and $gP^*=g'P^*$, the comparison vectors coincide. Consequently
\[
        \sum_{j=1}^M |F(x,b_j)-F(vx,b_j)|^2\le\gamma^3Mt\theta/4.
\]
For $x\ne vx$ the separation property gives a lower bound $\gamma^3Mt\theta/2$, a contradiction. Thus $g$ and $g'$ agree on at least $0.88n$ points, so $g=g'$ by hypothesis.

The joint event has probability at least $0.85+0.95-1>1/2$. For fixed $P^*$, each possible image list $Q'$ of positive probability contributes
\[
        \frac{\sum_{f:\,fP^*=Q'}\nu(f)^2}{\sum_{f:\,fP^*=Q'}\nu(f)}
        \le\max_f\nu(f)
\]
to the collision probability. Hence $1/2\le\Pr(g=g')\le n^{|P^*|}\max_f\nu(f)$. Since $|P^*|=|P|+k-4+3M=O(k+L)$, the result follows.
\end{proof}

\subsection{The initial range of degrees}

We call a law a \emph{mixing law on $k$ points} if all its transition probabilities on $\Omega_k$ are at least $1/(2(n)_k)$. We first obtain a stronger estimate for $k=O(L)$.

\begin{prop}\label{prop:initial-mixing}
For every fixed $K\ge1$ there is a constant $H_0(K)$ with the following property for all sufficiently large $n$. Suppose $S$ generates a $16$-transitive group and $|B_R|\ge n^{H_0(K)L}$ for some $R\ge1$. Put $D=\ceil{KL}$. At radius $Rn^{O_K(1)}$ there is either a word of small support or a symmetric law whose transition probabilities on $\Omega_D$ are within relative error $n^{-100}\e^{-10D}$ of uniform.
\end{prop}

\begin{proof}
Suppose $B_{2R}$ contains no word of small support. Then any two distinct elements of $B_R$ agree on fewer than $0.6n$ points, since their quotient moves more than $0.51n$ points. Let $\nu$ be uniform on $B_R$. Choose $H_0(K)$ so large that $1/|B_R|<n^{-C(k+L)}$ for every $6\le k<D$, with $C$ as in \Cref{lem:separation}.

Take the product of twenty independent samples from the six-point law of \Cref{lem:tuple-walk} and average its law with the inverse law to obtain $\xi$. Indeed, if $J$ denotes uniform averaging, the original transition matrix is $J+B$ with $BJ=JB=0$ and $|B|\le n^{-3}J$ entrywise. Thus $(J+B)^{20}=J+B^{20}$ and $|B^{20}|\le n^{-60}J$. Symmetrizing preserves the entrywise bound, so $\xi$ satisfies the required six-point estimate at polynomial radius. The same bound gives operator norm at most $n^{-60}$ on mean-zero functions. We may therefore start with $\sigma=\xi$ on six points.

Given a symmetric law $\sigma$ with gap at least $1/2$ on $\Omega_k$, put
\[
        \rho=\tfrac12\delta_{\id}+\tfrac16(\sigma+\xi+\nu).
\]
Every nonempty $E\subseteq\Omega_{k+1}$ of density at most $1/2$ satisfies $\mathbb E_{g\sim\rho}|E\triangle gE|>\varepsilon |E|/6$. Otherwise \eqref{eq:almost-invariant} holds and \Cref{lem:separation} contradicts the choice of $H_0(K)$. For uniform $X\in\Omega_{k+1}$ and $Y=gX$, $g\sim\rho$ independent, it follows that
\[
        \Pr(X\in E,\ Y\notin E)\ge\phi\Pr(X\in E),
        \qquad \phi=\varepsilon/12.
\]
We include the level set proof of the conductance bound for the spectral gap~\cite[Lemma~3.3]{sinclair-jerrum}. For a general version see Lawler and Sokal~\cite[Theorem~2.1]{lawler-sokal}. Write $\mathcal E(f)=\tfrac12\mathbb E(f(X)-f(Y))^2$. For $f\ge0$ supported on a set of density at most $1/2$, integrate the preceding inequality over the level sets of $f^2$ and apply Cauchy--Schwarz to obtain
\[
        2\phi\mathbb E f(X)^2
        \le \mathbb E|f(X)^2-f(Y)^2|
        \le \sqrt{8\mathcal E(f)\mathbb E f(X)^2}.
\]
For arbitrary $f$, subtract a median and apply this bound to the positive and negative parts. The sum of their energies is at most $\mathcal E(f)$, and the sum of their second moments is at least the variance of $f$. Thus the gap is at least $\phi^2/2$.

The holding probability $1/2$ makes the spectrum nonnegative. Taking $\ceil{2\phi^{-2}\log 2}$ independent steps gives a symmetric law with gap at least $1/2$ on $\Omega_{k+1}$. Starting with a radius covering both $R$ and the cost of $\xi$, each step multiplies the radius by at most $C_2(1+L/k)^{80}$ for an absolute $C_2$. The logarithm of the total multiplier is $O_K(L)$, since
\[
        \sum_{k=1}^D\log(1+L/k)
        \le D\log(D+L)-\log(D!)=O_K(L),
\]
where $\log(D!)\ge\int_1^D\log x\,dx$. The final law also has nonnegative spectrum. Taking $O_K(L^2)$ independent steps reduces its norm off the constants to at most $n^{-100}\e^{-10D}/(n)_D$. This bounds the absolute error of every matrix entry, as required.
\end{proof}

\section{Averaging over larger sets of points}\label{sec:averaging}

Suppose that we know the images of $i$ points under a random word. We wish to bound the extent to which this information determines the images of a further $s$ points. We first reveal the images of a larger set of $m$ points and then average over the choice of this set. This averaging contracts the terms of high degree. A separate random word controls the terms of low degree.

Write probability vectors as columns and let $U_g e_x=e_{gx}$ on the space with standard basis indexed by $\Omega_s$. For a law $\mu$ on permutations, an $i$-set $P\subseteq[n]$ and $g\sim\mu$, put
\[
        C=\mathbb E[U_g\mid g|_P],
        \qquad M_{\mu,i}(P)=\mathbb E[C^*C].
\]
The restriction $g|_P$ records the image of each point of $P$. Thus $v^*M_{\mu,i}(P)v$ is the expected squared norm of the conditional mean of $U_gv$. In particular $0\le M_{\mu,i}(P)\le\id$ in the positive semidefinite order.

For a matrix-valued function $F$ on the $i$-sets, which we call a field, put
\[
        \|F\|_2^2=\mathbb E_P\operatorname{tr}\bigl(F(P)^*F(P)\bigr),
        \qquad (K_\sigma F)(P)=\mathbb E_{h\sim\sigma}U_h^*F(hP)U_h,
\]
where $P$ is uniform and $\sigma$ is a law on permutations. Write $K_{\mathrm{unif}}$ for the operator corresponding to the uniform law on $S_n$. For a field $F$ on the $m$-sets, let $(D_{m,i}F)(P)$ be the average of $F(Q)$ over all $m$-sets $Q$ containing $P$. We say that $\sigma$ has \emph{operator error at most $\xi$ on $D$ points} if its transition operator on $\Omega_D$ has norm at most $\xi$ on the orthogonal complement of the constants.

\begin{lem}\label{lem:conditional-averaging}
Let $0\le i\le m\le n/2$, $m\ge1$ and $1\le s\le D/2\le n/2$. Suppose that $\sigma$ is symmetric and has operator error at most $\xi$ on $D$ points. Let $\nu$ be the law of $ah$ for independent $a\sim\mu$ and $h\sim\sigma$. Put
\[
        d=D-2s+1,\qquad M=M_{\mu,m},\qquad
        Z_i=K_{\mathrm{unif}}D_{m,i}M,\qquad
        E_i=K_\sigma D_{m,i}M-Z_i.
\]
Then
\begin{equation}\label{eq:conditional-averaging}
        \begin{aligned}
        M_{\nu,i}(P)&\le Z_i(P)+E_i(P),\\
        \|E_i\|_2&\le\bigl(\xi+(1-d/m)_+^{(m-i)/2}\bigr)\|M\|_2.
        \end{aligned}
\end{equation}
Here $x_+=\max\{x,0\}$ and the second summand is $1$ when $i=m$.
\end{lem}

\begin{proof}
First reveal $h$, then choose a uniform $m$-set $Q$ containing $hP$ independently of $a$, and finally reveal $a|_Q$. These data determine $(ah)|_P$. Refining the conditioning can only increase the expected squared norm of a conditional mean, by Jensen's inequality. Applying this to $U_aU_hv$ gives
\[
        v^*M_{\nu,i}(P)v
        \le \mathbb E_{h,Q}\|M(Q)^{1/2}U_hv\|^2
        =v^*(K_\sigma D_{m,i}M)(P)v.
\]

For each $j\le m$ we decompose the space of functions on $j$-sets, with the uniform inner product, according to degree. The functions
\[
        f_A(P)=\mathbf 1_{\{A\subseteq P\}},\qquad |A|\le\ell,
\]
span the space $V_\ell$ of degree at most $\ell$. The part of degree exactly $\ell$ is $V_\ell\cap V_{\ell-1}^\perp$, where $V_{-1}=\{0\}$. These parts exhaust the space since the functions with $|A|=j$ are point indicators. We apply the decomposition entrywise to fields.

Relabelling preserves every degree. So do $D_{m,i}$ and its adjoint, which averages over subsets. Indeed, either average applied to $f_A$ depends only on the intersection of its argument with $A$, and is therefore a linear combination of $f_B$ for $B\subseteq A$. Both maps preserve the spaces of degree at most $\ell$, so adjointness gives the assertion for the exact degrees. A degree absent from the target is sent to zero.

\textbf{Degrees below $d$.}
The maps
\[
        (\rho(h)F)(P)=U_h F(h^{-1}P)U_h^*
\]
give an orthogonal action of $S_n$. Since $\sigma$ is symmetric, $K_\sigma=\mathbb E_{h\sim\sigma}\rho(h)$ is self-adjoint. The uniform average $K_{\mathrm{unif}}$ is the orthogonal projection onto the invariant fields. Thus $K_\sigma-K_{\mathrm{unif}}$ vanishes on the invariant fields and has norm at most one everywhere.

On degrees below $d$ we claim that the latter norm is at most $\xi$. Write $E_{xy}$ for the matrix unit indexed by $x,y\in\Omega_s$. The action takes $f_AE_{xy}$ to $f_{hA}E_{hx,hy}$. Each triple $(A,x,y)$ with $|A|<d$ uses at most $d-1+2s=D$ distinct labels. Its orbit is therefore an equivariant image of $\Omega_D$. Indeed, order the labels in one such triple and substitute the corresponding entries of an ordered $D$-tuple, ignoring any remaining entries. The fibres have equal size by transitivity. Lifting functions on the orbit to $\Omega_D$ now gives the bound $\xi$ off the constants on that orbit.

Take the space with formal orthonormal basis indexed by these triples and send each basis vector to $f_AE_{xy}$. This map intertwines the actions and is onto the space of degrees below $d$. On the orthogonal complement of its kernel it is an isomorphism, since the kernel is invariant. The eigenvalue bound for the difference of the two averages thus passes to the image. Self-adjointness gives the claimed norm bound.

\textbf{Degrees at least $d$.}
Write $D_j=D_{j,j-1}$. On $j$-sets, $D_j^*D_j$ deletes a uniform member and then adds a uniform available point. Consequently
\[
        D_j^*D_j=\frac{\id+(n-j)J}{n-j+1},
\]
where $J$ exchanges a uniform member and a uniform nonmember. Thus $J$ is the normalized adjacency operator of the Johnson graph on $j$-sets. We give the spectral calculation we need, a special case of Delsarte's formula~\cite[Section~4.2.1, Theorem~4.6]{delsarte}. If $|A|=\ell\le j$, then
\[
        Jf_A=\left(1-\frac{\ell}{j}\right)f_A
          +\frac{j-\ell+1}{j(n-j)}
            \left(\sum_{x\in A}f_{A\setminus\{x\}}-\ell f_A\right).
\]
Indeed, if $A$ is contained in the set then the removed point must lie outside $A$. If exactly one point of $A$ is missing, we must add that point and remove one of $j-\ell+1$ points. Otherwise the exchange cannot produce a set containing $A$.

Modulo terms of smaller degree, $D_j^*D_j$ therefore acts on degree $\ell$ by the scalar
\[
        1-\frac{\ell(n-\ell+1)}{j(n-j+1)}
        \le 1-\frac{\ell}{j}.
\]
Since it preserves exact degrees, this is its eigenvalue on that part. Iterating $D_m,D_{m-1},\ldots,D_{i+1}$ gives $D_{m,i}$. For $i<m$ its norm on degrees at least $d$ is at most $(1-d/m)_+^{(m-i)/2}$.

The projections onto the degrees commute with both group averages. Applying the two estimates to the corresponding parts of $(K_\sigma-K_{\mathrm{unif}})D_{m,i}M$ proves \eqref{eq:conditional-averaging}.
\end{proof}

\subsection{The invariant field for a word ball}

Take $\mu=\operatorname{Unif}(B_W)$, $T=\log_n|B_W|$ and $m<T$. Suppose that distinct elements of $B_W$ agree on at most $F$ points. For a fixed $m$-set $Q$, draw $a\sim\mu$. Given $a|_Q$, draw $a'$ independently of $a$ and uniformly from the same fibre. By conditional independence,
\begin{equation}\label{eq:collision}
        M(Q)=\mathbb E U_{(a')^{-1}a},
        \qquad \Pr(a=a')\le\frac{(n)_m}{|B_W|}\le n^{m-T}.
\end{equation}
Indeed, each nonempty fibre contributes $1/|B_W|$ to the collision probability. Since $|B_W|>(n)_m$, some fibre contains two distinct words, so $F\ge m$. For $s=1$ the trace counts fixed points, and $0\le M(Q)\le\id$ gives
\[
        \|M\|_2^2\le\mathbb E_Q\operatorname{tr}M(Q)\le F+n^{1+m-T}.
\]

To obtain $Z_i(P)$, choose $h$ uniformly in $S_n$ and $Q$ uniformly among the $m$-sets containing $hP$, and then choose $a,a'$ as above. The permutation $h^{-1}(a')^{-1}ah$ fixes $P$ pointwise and has mean matrix $Z_i(P)$. Replacing $h$ by $hb$ for a permutation $b$ fixing $P$ pointwise leaves the sampling rule unchanged. Thus the induced law on the $N=n-i$ remaining points is invariant under conjugation by $S_N$. Except on the event $a=a'$, it is a mixture of uniform conjugates of permutations with at most $F-i$ fixed points there.

For $s=1$, the average of the conjugates of a permutation with $f$ fixed points on the complement has constant diagonal and constant off-diagonal entries there. It acts by $1$ on constants and hence by $(f-1)/(N-1)$ on their orthogonal complement, by taking the trace. It follows that the norm of $Z_i(P)$ on mean-zero vectors supported outside $P$ is at most
\begin{equation}\label{eq:invariant-norm}
        \frac{F-i+1}{n-i-1}+n^{m-T}.
\end{equation}

\section{Functions on ordered tuples}\label{sec:harmonics}

We call a function on $\Omega_s([N])$ \emph{harmonic} if its sum over the available values of any one coordinate is zero whenever the other coordinates are fixed. We regard a function of no coordinates as a constant. For $S\subseteq[r]$, write $x_S$ for the entries of $x$ in positions belonging to $S$, in increasing order of position.

Extending a harmonic function by zero to tuples with repeated entries gives a tensor whose sums in each coordinate vanish and whose entries vanish whenever two indices coincide. Over $\mathbb C$ these are precisely the tensors in the space $T^N_{[s]}$ of Sam and Snowden~\cite[Section~6.1.3]{sam-snowden}. See also the earlier construction of Littlewood~\cite[Section~4]{littlewood}.

We first decompose a function according to the positions on which it depends. We shall need a bound on each term that grows only exponentially in the number of these positions.

\begin{lem}\label{lem:harmonic-expansion}
Let $N$ be sufficiently large and $1\le r\le N^{0.02}$. Every real function $f$ on $\Omega_r([N])$ has a unique expansion
\[
        f(x)=\sum_{S\subseteq[r]}g_S(x_S)
\]
with each $g_S$ harmonic. Moreover, $\|g_S\|_\infty\le 2^{|S|+1}\|f\|_\infty$.
\end{lem}

\begin{proof}
On $\Omega_s([N])$ the harmonic functions form the orthogonal complement of the sum of the spaces of functions omitting one coordinate. This follows by testing against indicators that prescribe all the other coordinates. Split off this orthogonal complement and apply induction to the functions of fewer coordinates. Collecting terms on the same set of positions gives an expansion.

Let $X$ be uniform on $\Omega_r([N])$. For $T\subseteq[r]$, put
\[
        h_T(X_T)=\sum_{R\subseteq T}(-1)^{|T|-|R|}
                         \mathbb E[f(X)\mid X_R].
\]
We claim that any harmonic expansion satisfies
\[
        \|h_T-g_T\|_\infty\le \frac12\max_{|S|\le |T|}\|g_S\|_\infty.
\]
Indeed, once this is proved, maximizing over $|T|\le j$ and using $\|h_T\|_\infty\le 2^j\|f\|_\infty$ gives the required bound. Applying it to the difference of two expansions gives uniqueness.

Consider the contribution of $g_S$ to $h_T$. Put $D=T\setminus S$ and $d=|D|$. Write $R=U\cup V$ with $U\subseteq S\cap T$ and $V\subseteq D$, and let $a=|S\setminus U|$. Given $X_R$, the $a$ missing entries of $X_S$ are sampled without replacement outside $X_U$ and $X_V$. We have
\[
        \mathbb E[g_S(X_S)\mid X_R]
        =\frac{(-1)^a}{(N-|U|-|V|)_a}
               \sum_{\phi:S\setminus U\hookrightarrow V}g_S(z^\phi),
        \qquad
        z^\phi_j=
        \begin{cases}
           X_j & j\in U,\\
           X_{\phi(j)} & j\in S\setminus U.
        \end{cases}
\]
To see this, first sum over distinct entries outside $X_U$ and use inclusion--exclusion to exclude the values in $X_V$. If any missing entry is left unrestricted, summing over it last gives zero by harmonicity. The surviving terms assign all $a$ entries to distinct positions in $V$, as claimed. When $d=0$ this requires $a=0$, so $S=T=U$ and the contribution is $g_T$.

Now suppose $d\ge1$. Fix $U$ and an injection $\phi$ into $D$, so that $a\le d$. The value of $g_S(z^\phi)$ is the same for every $V$ containing the image of $\phi$. For $|V|=v$ there are $\binom{d-a}{v-a}$ such sets. Thus the absolute value of the signed coefficient after summing over $V$ is
\[
        \left.\Delta^{d-a}\frac{1}{(N-|U|-v)_a}\right|_{v=a}
        =\frac{a(a+1)\cdots(d-1)}{(N-|S|)_d},
\]
where $\Delta b(v)=b(v+1)-b(v)$ and an empty product is one. The identity follows by iterating $\Delta((M-v)_a^{-1})=a(M-v)_{a+1}^{-1}$. There are at most $d^a$ injections, and the numerator is at most $d^{d-a}$. Since $|S|+d\le r$, the denominator is at least $(N/2)^d$. The sum of the absolute coefficients for this $S,U$ is therefore at most $(2d/N)^d$.

For fixed $S$ there are at most $(r+1)^d$ possible $U$, since one can list the at most $d$ omitted positions in order and pad with zeros. For fixed $T$ there are at most $(r+1)^{2d}$ possible $S$, by listing the two differences in the same way. Indeed, $|S\setminus T|\le a\le d=|T\setminus S|$, so in particular $|S|\le |T|$. We conclude that
\[
        \|h_T-g_T\|_\infty
        \le \max_{|S|\le |T|}\|g_S\|_\infty
           \sum_{d=1}^r\left(\frac{2(r+1)^4}{N}\right)^d
        \le \frac12\max_{|S|\le |T|}\|g_S\|_\infty
\]
for sufficiently large $N$.
\end{proof}

\begin{lem}\label{lem:harmonic-decay}
Let $N$ be sufficiently large and $1\le s\le N^{0.02}$. If $w\in S_N$ fixes at most $0.49N$ points, then
\[
        \mathbb E_{h\sim\operatorname{Unif}(S_N)}U_{h^{-1}wh}
\]
has norm at most $\e^{-s/8}$ on the harmonic functions on $\Omega_s([N])$.
\end{lem}

\begin{proof}
For a fixed input $x$, put $y=h^{-1}whx$. Record the positions of $y$ occupied by entries of $x$ and the indices of these entries in $x$. By conjugation invariance the probabilities of the resulting patterns are independent of $x$. Given a pattern, the remaining $k$ entries form a uniform ordered sample outside $x$.

Let $f$ be harmonic. As in the inclusion--exclusion argument of \Cref{lem:harmonic-expansion}, the conditional mean of $f(y)$ is $(-1)^k/(N-s)_k$ times the sum over the $k!$ bijections from the remaining positions to the unused entries of $x$. Each summand is obtained by permuting the coordinates of $x$, an isometry. The conditional operator thus has norm at most
\[
        \frac{k!}{(N-s)_k}
        \le \left(\frac{s}{N-2s+1}\right)^k
        \le \e^{-k/2}.
\]
This bounds the adjoint acting on functions. Both the operator and its adjoint preserve the harmonic space, so it remains to bound $\mathbb E\e^{-k/2}$.

The variable $k$ has the law of $|wX\setminus X|$ for a uniform $s$-set $X$. Each moved point belongs to $X$ with probability $s/N$ and, conditionally, its image lies outside $X$ with probability $(N-s)/(N-1)$. Hence
\[
        \mathbb E k=|\supp(w)|\frac{s(N-s)}{N(N-1)}\ge\frac{s}{2}.
\]
We use the exponential moment argument of Azuma~\cite[Section~2, (2.4)]{azuma}. Expose an ordered sample for $X$ one point at a time and take the martingale of conditional means of $k$. Each increment has conditional range of length at most two. Indeed, couple two possible choices of the next point by interchanging their labels in the remaining sample. The final sets differ by at most one exchange. Changing $X$ by one exchange and then changing $wX$ by one exchange alters $|wX\setminus X|$ by at most two.

We recall Hoeffding's estimate~\cite[(4.16)]{hoeffding}. For a centred variable $Y$ supported on an interval of length two, the function $b(u)=\log\mathbb E\e^{uY}$ satisfies $b(0)=b'(0)=0$ and $b''(u)\le1$. In fact $b''(u)$ is the variance under the law weighted proportionally to $\e^{uY}$, bounded by the second moment about the midpoint of the interval. Thus $b(u)\le u^2/2$. Apply this conditionally to each increment with $u=-1/2$ and iterate to obtain
\[
        \mathbb E\e^{-k/2}\le\exp\!\left(-\frac{\mathbb E k}{2}+\frac{s}{8}\right)
        \le\e^{-s/8}.
\]
This gives the asserted operator norm bound.
\end{proof}

\subsection{Conditioning on the successive images of a prefix}

Let $Y_0$ be a uniform ordered $i$-tuple and $X_0$ an ordered $s$-tuple outside it, with any conditional law given $Y_0$. Independently choose $g_1,\ldots,g_q$ with common law $\nu$. Set
\[
        Y_j=g_jY_{j-1},\qquad X_j=g_jX_{j-1},
\]
and let $P_j$ be the set of entries of $Y_j$. We call $Y_j$ the prefix. The history through time $j$ consists of $Y_0,\ldots,Y_j$. We may also include $X_0$ in the history at every time.

Given a prefix history, the permutations up to that time are independent, each conditioned on taking its prescribed input prefix to its prescribed output prefix. Indeed the history imposes a separate condition on each permutation. The conditional transition matrix for $X_j$ is an average of bijections between the ordered tuples on the two successive complements. Each such bijection comes from a relabelling and so intertwines the orthogonal projections onto the corresponding harmonic spaces.

Suppose that, for some $\theta\ge0$, all but a proportion at most $p$ of the $i$-sets $P$ satisfy
\begin{equation}\label{eq:contraction}
        v^*M_{\nu,i}(P)v\le\theta\|v\|^2
\end{equation}
for every harmonic vector $v$ on $\Omega_s([n]\setminus P)$ extended by zero to $\Omega_s$. Call a set satisfying this bound good. Let $v_j$ be the harmonic projection of the conditional probability vector of $X_j$ given the history through time $j$. Let $G_j$ be the event that $P_0,\ldots,P_{j-1}$ are good. Then
\begin{equation}\label{eq:good-prefixes}
        \Pr(G_q^c)\le qp,\qquad
        \mathbb E\bigl[\mathbf 1_{G_q}\|v_q\|^2\bigr]\le\theta^q.
\end{equation}
The first estimate follows by the union bound since every $Y_j$ is uniform unconditionally. For the second, $\|v_0\|\le1$. Given the history through time $j-1$, the intertwining property and the definition of $M_{\nu,i}$ give
\[
        \mathbb E[\|v_j\|^2\mid\text{history through time }j-1]
        =v_{j-1}^*M_{\nu,i}(P_{j-1})v_{j-1}.
\]
On $G_j$ this is at most $\theta\|v_{j-1}\|^2$. Since $G_j$ is determined by this history and $G_j\subseteq G_{j-1}$, iteration gives \eqref{eq:good-prefixes}.

If $f$ is a harmonic test function of supremum norm at most one on the final complement, possibly depending on the prefix history, then
\begin{equation}\label{eq:harmonic-test}
        \bigl|\mathbb E f(X_q)\bigr|\le qp+n^{s/2}\theta^{q/2}.
\end{equation}
Indeed, on good histories the conditional mean is the inner product of $f$ with $v_q$, and $\|f\|\le n^{s/2}$. Apply Cauchy--Schwarz and \eqref{eq:good-prefixes}, bounding the test by one on the remaining histories.

For $s=1$, the harmonic projection subtracts the uniform probability vector. Thus the right side of \eqref{eq:harmonic-test} also bounds the mean total variation distance of the conditional law of $X_q$ from uniform on the complement, since this distance is $\frac12\|v_q\|_1\le\frac12\sqrt n\|v_q\|$ and is always at most one. This remains true when the initial point is chosen as a function of the initial prefix and retained in the history.

\section{Extending the mixing law in blocks}\label{sec:block-mixing}

A law is \emph{accurate at $D$} if, for every input in $\Omega_D$, the output has total variation distance at most $\e^{-10D}$ from uniform. Taking marginals gives the same error bound on shorter tuples. If $g_1,g_2$ are independent samples from an accurate law, the law of $g_2^{-1}g_1$ is symmetric and remains accurate, since averaging permutations preserves uniformity and contracts total variation distance.

More generally, suppose that a transition matrix $P$ obtained by averaging permutations has total variation error at most $\varepsilon$ from every input. Write $\Pi$ for uniform averaging. The maximum absolute column sum of $P-\Pi$ is at most $2\varepsilon$. Since $P\Pi=\Pi P=\Pi$, we have $P^b-\Pi=(P-\Pi)^b$, so $b$ independent steps give total variation error at most $(2\varepsilon)^b$. When $P$ is symmetric, the absolute value of every eigenvalue of $P-\Pi$ is at most $2\varepsilon$. In particular, a symmetric law accurate at $D$ has operator error at most $2\e^{-10D}$ on $D$ points.

Fix the absolute constants
\[
        \eta=10^{-12},\qquad \alpha=10^{-5}\eta,\qquad K=100/\alpha.
\]

\begin{prop}\label{prop:block-extension}
Let $n$ be sufficiently large, $L=\log n$ and $T=\log_n|B_W|$. Suppose that $B_{2W}$ contains no word of small support and that $B_W$ supports a symmetric law accurate at $D\ge KL$. For each integer
\[
        D<J\le\min\{LD,(1-\eta)T,n^{0.001}\}
\]
there is a symmetric law accurate at $J$ supported on $B_{W L^{O(1)}}$.
\end{prop}

\begin{proof}
Put
\[
        m=J+\floor{\eta J/2},\qquad t=\floor{\alpha D/L},\qquad
        u=\floor{D/L^4},\qquad q=\ceil{L^6}.
\]
Then $0\le u<t$, $m\le 2J\le n/2$ and $T-m\ge\eta J/2$. Let $\sigma$ be the given law and let $\nu$ be the law of $ah$ for independent $a\sim\operatorname{Unif}(B_W)$ and $h\sim\sigma$. We use this same law $\nu$ at every increment.

\textbf{Contraction for most prefixes.}
Fix $0\le i\le J$ and $u<s\le 2t$. In \Cref{lem:conditional-averaging} we have $d\ge D/2$ and $m-i\ge\eta J/3$. Since $0\le M(Q)\le\id$ on a space of dimension $(n)_s$, we have $\|M\|_2\le n^{s/2}\le\e^{\alpha D}$. Thus \eqref{eq:conditional-averaging} gives
\[
        \|E_i\|_2
        \le \e^{\alpha D}\bigl(2\e^{-10D}+\exp(-\eta D/24)\bigr)
        \le \e^{-1000\alpha D}.
\]
By Markov's inequality, $\|E_i(P)\|\le\e^{-100\alpha D}$ outside a proportion at most $\e^{-100\alpha D}$ of the $i$-sets.

Each nonidentity quotient in \eqref{eq:collision} fixes fewer than $0.49n$ points, since it belongs to $B_{2W}$. After the conjugation defining $Z_i(P)$ it fixes $P$ pointwise and hence fixes at most $0.49(n-i)$ points of the complement. Since $s\le(n-i)^{0.02}$, \Cref{lem:harmonic-decay} bounds the norm of $Z_i(P)$ on the harmonic functions on the complement by $\e^{-s/8}+n^{m-T}$. We obtain \eqref{eq:contraction} with $\theta=\e^{-s/10}$ on the good sets, since
\[
        \e^{-s/8}+n^{m-T}+\e^{-100\alpha D}\le\e^{-s/10}
\]
for $1\le s\le 2\alpha D/L$ and large $n$. The bound in \eqref{eq:harmonic-test} is therefore at most
\begin{equation}\label{eq:suffix-contraction}
        q\e^{-100\alpha D}+n^{s/2}\e^{-sq/20}\le\e^{-50\alpha D},
\end{equation}
where we used $sq>DL^2$ and $\alpha D\ge100L$.

\textbf{Adding at most $t$ positions.}
Suppose that the current law has total variation error at most $\varepsilon$ from each input of length $k\ge D$. Fix $k<j\le\min\{k+t,J\}$ and an arbitrary input $j$-tuple. After applying the current law, all its marginals on at most $k$ positions have error at most $\varepsilon$. Split the output into a prefix of length $i=j-2t$ and a suffix of length $2t$. Replace the prefix law by the uniform law, keeping each conditional law of the suffix wherever defined and choosing an arbitrary completion elsewhere. This changes the joint law by at most $\varepsilon$ in total variation, since we use the same conditional distributions given the prefix. Now apply $q$ independent permutations with law $\nu$ on the left.

To compare the modified output with uniform, take the indicator of any event on $\Omega_j$. For each final prefix, decompose this indicator as a function of its suffix by \Cref{lem:harmonic-expansion}, with $N=n-i$ and $r=2t$. The term with no suffix coordinates has the correct expectation because the modified prefix remains uniform.

A term on $1\le s\le u$ suffix coordinates depends on at most $i+u\le k$ coordinates in all. Their joint marginal has error at most $2\varepsilon$ after the modification, and the new steps do not increase that error. Since the term has supremum norm at most $2^{s+1}$, the error in its expectation is at most $4\varepsilon\,2^{s+1}$.

Every term on $s>u$ suffix coordinates has mean zero under the uniform law by harmonicity. Its expectation under the modified law is at most $2^{s+1}\e^{-50\alpha D}$ in absolute value by \eqref{eq:suffix-contraction}. Indeed, before the $q$ steps the modified prefix is uniform and the selected suffix coordinates may have any conditional distribution. Summing the norm bounds over all subsets costs at most $2\cdot 3^{2t}$ by the binomial theorem.

Returning to the original prefix law costs at most $\varepsilon$. Thus the total variation error of the actual output is at most
\begin{equation}\label{eq:block-error}
        \left(1+4\sum_{s=1}^u\binom{2t}{s}2^{s+1}\right)\varepsilon
          +2\cdot 3^{2t}\e^{-50\alpha D}
        \le \e^{CuL}\varepsilon+\e^{-40\alpha D}
\end{equation}
for an absolute $C$, since $2t\le n$ and $t\le\alpha D/L$. The multiplier of $\varepsilon$ is one when $u=0$. The modification of the prefix law was used only in estimating the error. The word law itself is independent of the input.

\textbf{Accumulating the errors and lengths.}
Increase the degree from $D$ to $J$ by $t$ at a time, shortening the last increment if necessary. There are $b=\ceil{(J-D)/t}=O(L^2)$ increments. Since $buL=O(D/L)$, iteration of \eqref{eq:block-error} bounds the final error by
\[
        \e^{CbuL}\bigl(\e^{-10D}+b\e^{-40\alpha D}\bigr)
        \le\e^{-20\alpha D}.
\]
Each increment adds $q$ words of length at most $2W$, so the resulting radius is at most $(1+2bq)W$. Taking $\ceil{2L/\alpha}$ independent copies reduces the error to at most
\[
        (2\e^{-20\alpha D})^{\ceil{2L/\alpha}}\le\e^{-10J},
\]
since $J\le LD$. Symmetrizing doubles the radius and proves the proposition.
\end{proof}

\section{Mixing one additional coordinate}\label{sec:extra-coordinate}

We first record two ways of passing from estimates on one further point to estimates on a tuple. Let $g$ be a random permutation and let $(P,u)$ be a uniform ordered $(i+1)$-tuple, independent of $g$, with $P$ of length $i$. Write $e_i(g)$ for the mean total variation distance between the conditional law of $gu$ given $P,u,gP$ and the uniform law on $[n]\setminus gP$. We use $P$ also for the set of its entries. The quantity $e_i(g)$ depends only on the law of $g$.

\textbf{Uniform inputs.}
Given a uniform ordered $(j+r)$-tuple, independent of $g$, reveal the images of its first $j$ entries. The mean total variation distance of the remaining $r$ images from a uniform ordered sample without replacement from the remaining points is at most
\[
        \sum_{i=j}^{j+r-1} e_i(g).
\]
Indeed, for $j\le i\le j+r$, use the true law for the first $i$ images and complete the tuple uniformly. Two consecutive laws differ only in the choice of the next image before the uniform completion. Averaging the distance at this step gives $e_i(g)$, since the first $i+1$ inputs form a uniform tuple and the later inputs give no further information about $g$. The triangle inequality gives the bound.

\textbf{Arbitrary inputs.}
Suppose that, for every $0\le i<k$, the mean one-point distance is at most $\varepsilon$ even when $u$ is an arbitrary function of the uniform prefix $P$, with $u\notin P$. By averaging, the same holds for any random choice of $u$ given $P$ independent of $g$. Then the product of $k$ independent copies of $g$ has total variation error at most $k\varepsilon$ on every ordered $k$-tuple.

To see this, fix the input tuple. Suppose that after $i$ copies its first $i$ images have error at most $i\varepsilon$. Replace their law by the uniform law, retaining the conditional distribution of the remaining entries and choosing any completion law on prefixes of probability zero. The change in total variation is at most $i\varepsilon$. One more independent copy preserves the uniform law on the prefix. By hypothesis the mean error in the next image, given the old prefix, the next input and the new prefix, is at most $\varepsilon$. Forgetting the old inputs cannot increase this mean error, by convexity. This gives the induction step, starting with the empty prefix.

We apply the second observation to the one-point estimate in \eqref{eq:harmonic-test}. We keep $\eta=10^{-12}$ from \Cref{sec:block-mixing}.

\begin{lem}\label{lem:extra-coordinate}
Let $T=\log_n |B_W|$ satisfy $HL\le T\le 5L^4$, where $H$ is a sufficiently large absolute constant. Suppose that $B_V$ supports a symmetric law accurate at $D=\floor{(1-\eta)T}$ and that every nonidentity element of $B_{2W}$ fixes at most $F$ points, where
\[
        L^{20}\le F\le n^{0.999}.
\]
Put $m=\floor{T-1}$ and $k=m-\ceil{10^4\log F}$. For all sufficiently large $n$, there is a mixing law on $k$ points at radius $(W+V)L^{O(1)}$.
\end{lem}

\begin{proof}
Let $\sigma$ be the given law and put $\mu=\operatorname{Unif}(B_W)$ and $\nu=\mu*\sigma$. Apply \eqref{eq:conditional-averaging} with $s=1$, $d=D-1$ and $\xi=2\e^{-10D}$. Since $m\le T-1$, \eqref{eq:collision} gives $\|M_{\mu,m}\|_2\le\sqrt{F+1}$. Also $1-d/m\le 1/2$. Thus, for $i<k$,
\[
        \|E_i\|_2
        \le \sqrt{F+1}\bigl(2\e^{-10D}+2^{-(m-i)/2}\bigr)
        \le F^{-300},
\]
where we used $\log F\le L$ and took $H$ sufficiently large. By \eqref{eq:invariant-norm} the invariant field has norm $o(1)$ on the mean-zero space outside the prefix, since $F/n=o(1)$. Markov's inequality now gives \eqref{eq:contraction} with $\theta=1/2$ outside a proportion at most $F^{-200}$ of the prefixes.

Take $q=\ceil{100L}$. By \eqref{eq:harmonic-test} the mean one-point error after $q$ independent steps of $\nu$, even for an arbitrary extra input determined by the prefix, is at most
\[
        qF^{-200}+\sqrt n\,2^{-q/2}\le L^{-20}.
\]
Taking $k$ independent copies of this product gives error at most $kL^{-20}=o(1)$ on every input in $\Omega_k$.

Let $p_X,p_Y$ be the resulting output laws from two inputs $X,Y$. Their total variation distance is $o(1)$. Following the product by the inverse of an independent copy gives transition probability from $X$ to $Y$ equal to
\[
        \sum_Z p_X(Z)p_Y(Z)
        \ge \frac{1}{(n)_k}
              \left(\sum_Z\min\{p_X(Z),p_Y(Z)\}\right)^2
        \ge \frac{1-o(1)}{(n)_k},
\]
by Cauchy--Schwarz. This is a mixing law, and its radius is at most $2kq(W+V)$.
\end{proof}

\section{Recovering a permutation from products}\label{sec:recovery}

For an ordered tuple $P$ put
\[
        B_{U,(P)}=\{g\in B_U:gP=P\},
        \qquad B_U P=\{gP:g\in B_U\}.
\]
Thus $B_{U,(P)}$ fixes every entry of $P$. In this section put
\[
        T=\log_n|B_W|,\qquad D=\ceil{L^4},\qquad
        L^{-1/2}\le\eta<1/2,\qquad k=\floor{(1-\eta)T}.
\]
Here and in \Cref{sec:last-range} we choose $\eta$ and $K$ independently of the constants in \Cref{sec:block-mixing}. Assume that $T\ge4D$, that $B_W$ supports a symmetric law $\sigma$ accurate at $D$, and that $B_{4W}$ contains no word of small support. Restriction to any $\ceil{0.49n}$ points is injective on $B_W$, since two elements agreeing there have a quotient in $B_{2W}$ moving at most $0.51n$ points. In particular $T\le\ceil{0.49n}$. We take $n$ sufficiently large throughout.

\subsection{Random words fixing a prefix}

\begin{lem}\label{lem:invariant-law}
Fix $K>0$. For each $0\le i\le k$, all but a proportion at most $\exp(-cL^{7/2})$ of the tuples $P\in\Omega_i$ have the following property. There is a law $\kappa_P$ on $B_{4W,(P)}$ and a conjugation-invariant law on permutations of the $N=n-i$ points outside $P$ moving at least $0.51N$ points such that their transition probabilities on every ordered tuple of at most $KL^2$ outside points differ by at most $\exp(-cL^{7/2})$ in absolute value. The constant $c>0$ is absolute.
\end{lem}

\begin{proof}
Put $m=\floor{(1-\eta/2)T}$, $s=\ceil{KL^2}$ and $\mu=\operatorname{Unif}(B_W)$. Draw $h$ with law $\sigma$ and then a uniform $m$-set $Q$ containing $hP$. Independently draw $a$ with law $\mu$. Given $Q$ and $a|_Q$, draw $a'$ independently from the conditional law of $a$ given this restriction. Take for $\kappa_P$ the law of
\[
        h^{-1}(a')^{-1}ah.
\]
This word fixes $P$ pointwise and has length at most $4W$.

By \eqref{eq:collision} its mean matrix on $s$-tuples is $(K_\sigma D_{m,i}M_{\mu,m})(P)$. The corresponding invariant field $Z_i$ is obtained by taking $h$ uniform in $S_n$. Since $D-2s+1\ge D/2$, $m-i\ge\eta T/3$, $m\le T$ and $\|M_{\mu,m}\|_2\le n^{s/2}$, \Cref{lem:conditional-averaging} gives
\[
        \|K_\sigma D_{m,i}M_{\mu,m}-Z_i\|_2
        \le n^{s/2}\bigl(2\e^{-10D}+\exp(-\eta D/12)\bigr).
\]
Here $sL=O_K(L^3)$ and $\eta D\ge L^{7/2}$. The matrix norm inside the mean square dominates the absolute value of every entry. Markov's inequality therefore bounds both the proportion of exceptional prefixes and the largest entry error elsewhere by $\exp(-c_1 L^{7/2})$ for some absolute $c_1>0$.

For uniform $h$ the law on the complement of $P$ is invariant under conjugation. By \eqref{eq:collision} the probability of $a=a'$ is at most $n^{m-T}$. Otherwise $(a')^{-1}a$ moves more than $0.51n$ points, all of which after conjugation lie outside $P$. Conditioning on $a\ne a'$ changes each transition probability by at most $n^{m-T}$ and preserves conjugation invariance. To pass to a shorter tuple, extend the input to an $s$-tuple and sum over at most $n^s$ output completions. Since $sL=o(L^{7/2})$ and $T-m\ge\eta T/2$, decreasing the absolute constant in the exponent gives the required bounds for this single law on all the shorter tuples.
\end{proof}

Call a prefix satisfying \Cref{lem:invariant-law} \emph{good}, for the chosen $K\ge1$. The next lemma uses the transitions on just one and two points.

\begin{lem}\label{lem:recovery}
Let $L^{-1/2}\le\alpha\le1/2$, let $P$ be good and put $X=[n]\setminus P$, $N=|X|$. Let $\varnothing\ne C\subseteq B_{2W,(P)}$. Suppose that for each $u\in X$ there is a function $w_u:X\to[0,1]$ such that
\[
        \sum_{v\in X} n^{w_u(v)}\le2n
        \quad (u\in X),\qquad
        \frac1N\sum_{u\in X} w_u(cu)\ge\alpha
        \quad (c\in C).
\]
Then, for $b=\ceil{1000/\alpha}$,
\[
        |B_{8W,(P)}|^b\ge \tfrac12|C|^{b+1}.
\]
\end{lem}

\begin{proof}
Fix $c_0,\ldots,c_b\in C$ and draw $g_1,\ldots,g_b$ independently with law $\kappa_P$. We recover $c_0$ from the $g_j$ and the products $z_j=c_0^{-1}g_jc_j$ with probability at least $1/2$. For each $y\in X$ and each possible image $x\in X$ define
\[
        S_j(x,y)=\mathbf 1_{\{g_j^{-1}x\ne x\}}\,
                         w_{z_j^{-1}y}(g_j^{-1}x).
\]
For a fixed $j$, write $a=c_0y$, $t=g_j^{-1}a$ and $v=g_j^{-1}x$. Then $z_j^{-1}y=c_j^{-1}t$. Inversion transposes the transition matrices and preserves conjugation invariance and support size. Hence we may estimate expectations of functions of $t,v$ bounded in absolute value by $n$ using the conjugation-invariant law of \Cref{lem:invariant-law}, with error at most $n^3\exp(-cL^{7/2})$.

For $x=a$, under that law $t\ne a$ with probability at least $0.51$ and, conditionally, $t$ is uniform on $X\setminus\{a\}$. As $\sum_t w_{c_j^{-1}t}(t)\ge\alpha N$, this gives
\[
        \mathbb E S_j(a,y)
        \ge 0.51\,\frac{\alpha N-1}{N-1}-n^3\exp(-cL^{7/2})
        \ge \alpha/3.
\]
For $x\ne a$ we show that $\mathbb E n^{S_j(x,y)}=O(1)$. In the conjugation-invariant law the events $t=x$ and $v=a$ together have probability at most $2/(N-1)$, so their contribution is $O(n/N)=O(1)$. If $v=x$ the score is zero. In the remaining cases, given $t$ and $v\notin\{a,x,t\}$, the point $v$ is uniform outside $\{a,x,t\}$ by invariance under conjugation by permutations fixing $a,x,t$. This includes the case $t=a$, and $v=t$ is impossible by injectivity. The conditional expectation is at most $2n/(N-3)$ by the first weight bound. The error in transferring the estimate to $\kappa_P$ is $o(1)$.

Accept $x$ at $y$ when $\sum_{j=1}^b S_j(x,y)\ge5$. By independence and Markov's inequality, the probability of accepting any incorrect value at any point is at most
\[
        n^2 n^{-5} C_1^b=o(1)
\]
for an absolute $C_1$, since $b=O(\sqrt L)$. For the true value use $\e^{-s}\le1-(1-\e^{-1})s$ for $0\le s\le1$. The probability of rejecting it at a given $y$ is at most
\[
        \e^5\prod_{j=1}^b\mathbb E \e^{-S_j(a,y)}
        \le \exp\bigl(5-(1-\e^{-1})b\alpha/3\bigr)<10^{-3}.
\]
By Markov's inequality, with probability at least $1/2$ no incorrect value is accepted and we obtain the true values on at least $0.99N$ outside points. They determine $c_0$ uniquely in $C$, since two possible choices would agree on all of $P$ and these outside points, and their quotient lies in $B_{4W}$. Then $c_j=g_j^{-1}c_0z_j$ for each $j$.

Averaging over the choices of the $g_j$ gives a fixed choice for which at least half the tuples in $C^{b+1}$ are recovered. On these tuples the map to $(z_1,\ldots,z_b)$ is injective. Each $z_j$ belongs to $B_{8W,(P)}$, proving the lemma.
\end{proof}

\subsection{The loss of entropy at one coordinate}

For a nonnegative vector $v$ on $[n]$ of total mass at most one, set
\[
        \Phi(v)=\sum_z v_z\log_+(nv_z),\qquad
        \log_+ t=\max\{0,\log t\}\quad(t>0),\qquad \log_+0=0.
\]
The function $\Phi$ is convex, since each summand is the maximum of zero and the convex function $t\log(nt)$, extended by continuity at zero. Also $0\le\Phi(v)\le L$. For a probability vector $v$ its entropy satisfies
\[
        H(v)=-\sum_{z:v_z>0}v_z\log v_z
        =L-\sum_{z:v_z>0}v_z\log(nv_z)\ge L-\Phi(v).
\]
We shall use the support bound and the chain rule for Shannon entropy~\cite[Part~I, Section~6, properties~2 and~5]{shannon}. We write $H(Z)$ for the entropy of a random variable $Z$ with law $v$. By concavity of the logarithm, $H(Z)=\mathbb E\log(1/v_Z)\le\log\mathbb E(1/v_Z)=\log|\supp(v)|$. The conditional entropy $H(Z\mid Y)$ is the mean entropy of the conditional laws. Factoring each joint probability as a marginal times a conditional probability and taking the mean negative logarithm gives
\[
        H(Y,Z)=H(Y)+H(Z\mid Y).
\]
Iteration gives the chain rule for a tuple.

Let $b$ be uniform on $B_W$, and independently choose a uniform tuple $(P,u)\in\Omega_{r+1}$. Put $Y=bP$ and write
\[
        p_{Y,u}(z)=\Pr(bu=z\mid P,u,bP=Y),\qquad
        \Delta_r=\frac1L\,\mathbb E_{P,Y,u}\Phi(p_{Y,u}).
\]
We suppress the dependence of $p_{Y,u}$ on the input prefix $P$.

\begin{lem}\label{lem:entropy-loss}
Write $\lambda_r=1-r/T$. Suppose that $0\le r<T$, $\gamma\ge L^{-1/2}$ and $\gamma/\lambda_r\le10^{-5}$. If $|B_{9W}|<|B_W|^{1+\gamma}$, then
\[
        \Delta_r\le 3\cdot10^4\,\frac{\gamma}{\lambda_r}.
\]
\end{lem}

\begin{proof}
Apply \Cref{lem:invariant-law} at length $r$ with $\min\{\lambda_r,1/4\}$ in place of $\eta$ and $K=1$. Fix a good prefix $P$ and put $\alpha=10^4\gamma/\lambda_r$, so $L^{-1/2}\le\alpha\le1/10$. Suppose that $\mathbb E_{Y,u}\Phi(p_{Y,u})>2\alpha L$ at this prefix. Define
\[
        w_{Y,u}(z)=L^{-1}\log_+(np_{Y,u}(z)).
\]
These weights lie in $[0,1]$, and $\sum_z n^{w_{Y,u}(z)}\le2n$ since $n^{w_{Y,u}(z)}=\max\{1,np_{Y,u}(z)\}$. By conditioning on $Y,u$ we get $\mathbb E_{b,u}w_{bP,u}(bu)>2\alpha$. Consequently at least an $\alpha$ fraction of the $b\in B_W$ have mean weight at least $\alpha$ over $u$.

We apply the orbit--stabilizer count for sets~\cite[Lemma~3.1]{helf-seress}. Write $M=|B_W P|$. For some $Y$ at least $\alpha|B_W|/M$ of these elements send $P$ to $Y$. Choose one such $b_*$ and let $C$ consist of the elements $b_*^{-1}b$ obtained from this class. Then $C\subseteq B_{2W,(P)}$, and $w_u(v)=w_{Y,u}(b_*v)$ satisfies the hypotheses of \Cref{lem:recovery}. Use that lemma with $\ell=\ceil{1000/\alpha}$ trials. Left multiplying $B_{8W,(P)}$ by one representative in $B_W$ for each of the $M$ images gives disjoint sets in $B_{9W}$. Since $M\le n^r=|B_W|^{1-\lambda_r}$, we obtain
\begin{align*}
        |B_{9W}|&\ge M\,2^{-1/\ell}
                    \left(\frac{\alpha|B_W|}{M}\right)^{1+1/\ell}\\
                 &\ge 2^{-1/\ell}\alpha^{1+1/\ell}
                      |B_W|^{1+\lambda_r/\ell}.
\end{align*}
Here $\lambda_r/\ell\ge 9\gamma$ and $\gamma\log |B_W|\ge4L^{9/2}$. The logarithm of the prefactor is bounded below by $-O(\log L)$, contradicting the growth hypothesis. Hence the mean loss at every good $P$ is at most $2\alpha L$. Allowing loss $L$ on the exceptional prefixes gives $\Delta_r\le 3\alpha$.
\end{proof}

\subsection{The gain from two independent words}

Summing the estimate in \Cref{lem:entropy-loss} directly would introduce the sum of $\lambda_i^{-1}$ over the prefix lengths. Instead we insert a random permutation between two independent words from $B_W$. We show that the mean loss at position $i+1$ is then $O(1+L(\gamma/\lambda_i)^2)$.

\begin{prop}\label{prop:entropy-growth}
Suppose that $L^{-1/8}\le\eta\le1/4$ and $k=\floor{(1-\eta)T}$. There is an absolute constant $c_0>0$ such that if
\[
        |B_{9W}|<|B_W|^{1+c_0\eta},
\]
then at least half the ordered $k$-tuples $X$ satisfy $|B_{3W}X|\ge n^{(1-\eta)k}$.
\end{prop}

\begin{proof}
Take $0<c_0<10^{-6}$ sufficiently small and put $\gamma=c_0\eta$. Draw $a,b$ independently and uniformly from $B_W$ and $h$ independently with law $\sigma$. We use the same product $ahb$ for all prefix lengths. Fix $0\le i<k$ and put
\[
        m=i+\floor{(T-i)L^{-1/4}},\qquad \rho_i=\frac{\gamma}{\lambda_i}.
\]
Then $i<m\le n/2$, $\lambda_m\ge\lambda_i/2\ge\eta/2$ and $\gamma\ge L^{-1/2}$ for sufficiently large $n$. By \Cref{lem:entropy-loss},
\[
        \Delta_i+\Delta_m=O(\rho_i),
\]
with an absolute implied constant.

Independently of the words, choose $(P,u)$ uniform in $\Omega_{i+1}$. Write $Y=bP$ and $p=p_{Y,u}$. Reveal $Y,h$, choose a uniform $m$-set $Q$ containing $hY$ independently of the remaining data given $Y,h$, and reveal $a|_Q$. These data determine $(ahb)P$. In the point representation put
\[
        C_Q=\mathbb E[U_a\mid a|_Q],\qquad R=C_QU_h .
\]
Given the revealed data and $P,u$, the conditional law of $ahbu$ is $Rp$. Indeed, the conditional law of $bu$ is still $p$, its image under $h$ has law $U_hp$, and the remaining transition is $C_Q$. Given $Y$, the matrix $R$ is independent of $P,u,p$.

For a nonnegative vector or matrix $V$, let $V_0$ retain the entries at most $n^{-3/5}$, replacing larger entries by zero, and put $V_1=V-V_0$. Every probability vector $v$ satisfies
\[
        \|v_1\|_1\le\frac{5}{2L}\Phi(v),
\]
since $\log(nv_z)>(2/5)L$ for each retained entry of $v_1$. Thus $\mathbb E\Phi(p)=O(\rho_i L)$ and $\mathbb E\|p_1\|_1=O(\rho_i)$.

\textbf{Two estimates for the conditional transition.}
We claim that for all but a proportion at most $\exp(-cL^{7/2})$ of the tuples $Y$ we have, simultaneously for all $x,z$ outside $Y$,
\begin{align}
        \mathbb E[\Phi(Re_x)\mid Y]&\ll \rho_i L,\label{eq:column-loss}\\
        \mathbb E[(R_0^*R_0)_{xz}\mid Y]&\ll 1/n
                          \qquad (x\ne z).\label{eq:column-overlap}
\end{align}
Every diagonal entry of $R_0^*R_0$ is at most $n^{-3/5}$, since the column sums of $R_0$ are at most one.

To prove the claim, consider the two fields on $m$-sets
\[
        F(Q)=\operatorname{diag}_{x\in[n]}
                    \mathbb E_a\bigl[\Phi(C_Qe_x)/L\bigr],
        \qquad G(Q)=\mathbb E_a\bigl[(C_Q)_0^*(C_Q)_0\bigr].
\]
Both have field norm at most $\sqrt n$. For $G$, the row and column sums of $(C_Q)_0$ are at most one, so Cauchy--Schwarz in each row followed by summation gives operator norm at most one. Since truncation commutes with permuting columns, the quantities in \eqref{eq:column-loss} and \eqref{eq:column-overlap}, with the first divided by $L$, are respectively the $xx$ and $xz$ entries of $K_\sigma D_{m,i}F$ and $K_\sigma D_{m,i}G$ evaluated at $Y$.

The degree estimate in the proof of \Cref{lem:conditional-averaging} applies to any matrix field. Thus for either field the change in field norm on replacing $K_\sigma$ by uniform relabelling is at most
\[
        \sqrt n\left(2\e^{-10D}
             +\exp\left(-\frac{(D-1)(m-i)}{2m}\right)\right)
        \le \exp(-c' L^{7/2}),
\]
since $(m-i)/m\ge \tfrac12\eta L^{-1/4}$ and $\eta\ge L^{-1/8}$. By Markov's inequality, except on the stated proportion of tuples, every entry changes by at most $n^{-10}$.

After uniform relabelling, the off-diagonal entries of the second field outside $Y$ are equal and hence at most $1/(n-i-1)$ by nonnegativity and the row sum bound. The outside diagonal entries of the first field are all
\[
        \frac{m-i}{n-i}+\frac{n-m}{n-i}\Delta_m .
\]
Indeed, $Q$ is then uniform and, given $Q$, the underlying set of $hY$ is a uniform $i$-subset of $Q$. For $x\notin Y$, the point $hx$ lies in $Q$ with probability $(m-i)/(n-i)$, in which case $a(hx)$ is determined and its normalized loss is one. Otherwise $hx$ is uniform outside $Q$ given $Q$, and the mean normalized loss is $\Delta_m$, since conditioning on the restriction does not depend on the ordering of $Q$. Now $(m-i)/(n-i)\le L^{-1/4}=o(\rho_i)$ and $\Delta_m=O(\rho_i)$, which proves the claim.

\textbf{Combining the two words.}
Decompose
\[
        Rp=R_0p_0+R_1p_0+Rp_1.
\]
If $v^{(1)},v^{(2)},v^{(3)}$ are nonnegative vectors whose sum $v$ has mass one, then
\[
        \Phi(v)\le\sum_{j=1}^3\Phi(v^{(j)})+\log 3.
\]
At a coordinate $z$ with $v_z\ge1/n$, the difference between the two sides before the $\log 3$ term is at most $v_z$ times the entropy of the three proportions $v_z^{(j)}/v_z$, hence at most $v_z\log 3$. For $v_z<1/n$ the contribution on the left vanishes.

Fix a nonexceptional $Y$ and condition also on $P,u$, so $p$ is fixed. Since $p$ vanishes on $Y$, \eqref{eq:column-overlap} and the diagonal bound give
\[
        \mathbb E[\|R_0p_0\|^2\mid P,u,Y]
        \le n^{-3/5}\|p_0\|^2+O(1/n)
        \le n^{-6/5}+O(1/n).
\]
Since $\Phi(v)\le n\|v\|^2$, the expected loss of the first term is $O(1)$. For the other two terms Jensen's inequality gives
\begin{align*}
        \Phi(R_1p_0)&\le
           \sum_x\|R_1e_x\|_1(p_0)_x\log_+\bigl(n(p_0)_x\bigr),\\
        \Phi(Rp_1)&\le\sum_x(p_1)_x\Phi(Re_x).
\end{align*}
In the first inequality apply convexity within each row, assigning the unused weight to zero. In the second apply convexity to the columns with weights $(p_1)_x$, again assigning unused weight to zero. By \eqref{eq:column-loss}, for $x$ outside $Y$,
\[
        \mathbb E[\|R_1e_x\|_1\mid Y]
        \le \frac{5}{2L}\mathbb E[\Phi(Re_x)\mid Y]\ll\rho_i .
\]
Thus the conditional means of the two sums are $O(\rho_i\Phi(p))$ and $O(\rho_i L\|p_1\|_1)$. Since $Y=bP$ is uniform, we may average these bounds and allow the trivial loss $L$ on exceptional tuples, obtaining
\[
        \mathbb E\Phi(Rp)\ll 1+\rho_i^2L.
\]

\textbf{Summing over the prefix lengths.}
Given $P,u$ and only the final prefix $(ahb)P$, the law of the next image is an average of the laws $Rp$. By convexity the same mean loss bound holds. For a fixed $X\in\Omega_k$, write $H_X$ for the entropy of $(ahb)X$ over the words alone. Apply the chain rule at each fixed $X$ and then average over uniform $X$. Each prefix and its next input have the joint distribution used above. Since
\[
        \sum_{i=0}^{k-1}\lambda_i^{-2}
        \le \int_0^k(1-t/T)^{-2}\,dt\le T/\eta,
\]
we get
\[
        kL-\mathbb E_X H_X\ll k+L\gamma^2T/\eta.
\]
We have $k\ge T/2$ and $\gamma=c_0\eta$. Taking $c_0$ sufficiently small and then $n$ sufficiently large makes this at most $\eta kL/3$. The deficit $kL-H_X$ is nonnegative. By Markov's inequality at least half the inputs have $H_X\ge(1-\eta)kL$. Since $ahb\in B_{3W}$, we have $H_X\le\log|B_{3W}X|$, proving the proposition.
\end{proof}

\section{A polynomial diameter criterion from volume growth}\label{sec:last-range}

We first work under the assumptions of \Cref{sec:recovery}, with $K=100$. We shall find a bounded number of words fixing a given good prefix such that only $O(L)$ orbits of the group they generate cover almost all the remaining points. To account for the fixed points of each word, we weight the paths in its action by a polynomial in its proportion of fixed points.

\begin{lem}\label{lem:few-orbits}
For every good prefix $P$, there are $q=10^5$ words $h_1,\ldots,h_q\in B_{4W,(P)}$ such that $O(L)$ orbits of $\ang{h_1,\ldots,h_q}$ cover at least $0.99N$ of the $N=n-|P|$ outside points.
\end{lem}

\begin{proof}
Put $r=\ceil{L}$, $d=\ceil{20L}$ and let $p(h)$ be the fraction of outside points moved by $h$. Set
\[
        w(h)=\sum_{j=0}^d(1-p(h))^j.
\]
Choose $h_1,\ldots,h_q$ independently with law $\kappa_P$. For a fixed choice of these permutations and a starting point $x$ outside $P$, choose uniformly a sequence of colours $i_1,\ldots,i_r$ from $[q]$ in which consecutive colours are distinct. There are $q(q-1)^{r-1}$ such sequences. Starting at $x_0=x$, put $x_t=h_{i_t}x_{t-1}$. Discard the path if any vertex repeats. Otherwise assign the weight $\prod_{t=1}^r w(h_{i_t})$ to its endpoint. Let $P_x(y)$ be the mean weight assigned to $y$ over the colour sequences and write $Z_x=\sum_y P_x(y)$. We claim that, uniformly in $x$,
\begin{equation}\label{eq:path-moments}
        \mathbb E Z_x=1+o(1),\qquad
        \mathbb E Z_x^2\le 1.0001,\qquad
        \mathbb E\sum_y P_x(y)^2=O(r/N).
\end{equation}

\textbf{The conjugation-invariant law.}
First draw the permutations independently from the conjugation-invariant law of \Cref{lem:invariant-law}. Condition on their conjugacy classes, so each is uniform on its class. Put $p_i=p(h_i)\ge0.51$. We have
\[
        w(h_i)\le 1/p_i<2,\qquad
        p_iw(h_i)=1-(1-p_i)^{d+1}=1+O(n^{-10}).
\]

Expose each permutation only when its value is requested. Call a step of colour $i$ \emph{fresh} if its source is neither the source nor the target of an arrow already exposed for $h_i$. With at most two paths there are at most $4r$ exposed endpoints. Conditionally on the arrows revealed so far, the law of $h_i$ is invariant under relabellings fixing its exposed endpoints. Its total number of moved points is fixed, so a fresh source is moved with probability $p_i+O(r/N)$. Its probability of mapping to any specified target other than itself is at most $1/(N-4r-1)$. Indeed, after fixing that target as well, the remaining fresh sources are interchangeable and at most one maps to the target.

Until the first path fails, every step is fresh. The current vertex has not occurred earlier and the colour of the incoming step is excluded. It follows that the conditional probability of proceeding to a new vertex at a step of colour $i$ is $p_i+O(r/N)$. Multiplying by the weight and iterating over $r$ steps gives $\mathbb E Z_x=1+o(1)$.

\textbf{Two paths with the same permutations.}
Condition on a successful first path, including its colours and vertices. This specifies exactly the listed arrows of each colour. The conditional laws still have the relabelling invariance used above. Follow a second path from $x$ with independent colours. Write $H_j$ for its conditional expected surviving weight at step $j$ and $I_j$ for the part of this weight ending on a vertex of the first path.

Off the first path the next step is fresh. On the first path at most two colours can be nonfresh, since the incoming colour of the second path is excluded. Their total contribution to the conditional weight multiplier is at most $\rho=4/(q-1)$. A fresh step has expected surviving multiplier at most $1+C_1r/N$ for an absolute $C_1$. Its expected contribution from steps landing on the first path is at most $3(r+1)/N$, by the individual target bound and the exclusion of repeated vertices. Hence $H_0=I_0=1$ and
\begin{align*}
        H_{j+1}&\le (1+C_1r/N)H_j+\rho I_j,\\
        I_{j+1}&\le 3(r+1)H_j/N+\rho I_j .
\end{align*}
Writing $H_*=\max_{0\le j\le r}H_j$, we get
\[
        \sum_{j<r}I_j\le\frac{1+3r(r+1)H_*/N}{1-\rho}.
\]
Summing the first recurrence now gives $H_*\le (1-\rho)^{-1}+O(r^2/N)H_*$, so $H_*<1.00006$ for large $n$. Iterating the second gives $I_r\le\rho^r+O(r/N)=O(r/N)$. Equality of the two endpoints implies that the second endpoint lies on the first path. Multiplying the two bounds by the weight of the first path and averaging proves the other two estimates in \eqref{eq:path-moments} for the conjugation-invariant law, with room in the bound for $\mathbb E Z_x^2$.

\textbf{Returning to $\kappa_P$.}
Expand each factor $(1-p(h))^j$ as the probability that $h$ fixes $j$ independently sampled uniform outside points. For prescribed colours and vertices of one or two paths, every term now prescribes at most $2r(d+1)\le100L^2$ images per colour. After fixing the extra points, inconsistent prescriptions have probability zero in either law, and repeated prescriptions can be removed. Independence across colours and \Cref{lem:invariant-law} bound the change of probability by $q\exp(-cL^{7/2})$. There are at most $N^{2r}$ vertex assignments and $(d+1)^{2r}$ terms in each expansion, with the colours and extra points averaged. Each moment therefore changes by at most
\[
        N^{2r}(d+1)^{2r}q\exp(-cL^{7/2})=o(n^{-3}).
\]
This proves \eqref{eq:path-moments}.

Call $x$ exceptional if $Z_x<1/2$. By \eqref{eq:path-moments} the expected number of exceptional points is at most $4\sum_x\mathbb E(Z_x-1)^2\le4N(0.0001+o(1))$. Also $\mathbb E\sum_{x,y}P_x(y)^2=O(r)$. Markov's inequality gives a common choice of the permutations with at most $0.004N$ exceptional points and $\sum_{x,y}P_x(y)^2=O(r)$. In an orbit of size $z$ with at least half its points nonexceptional, the $z^2$ entries of $P_x(y)$ belonging to the orbit have sum at least $z/4$, since all paths stay in their orbit. By Cauchy--Schwarz their squares sum to at least $1/16$. There are therefore $O(r)$ such orbits. All remaining orbits together contain at most $0.008N$ points.
\end{proof}

\begin{lem}\label{lem:orbit-growth}
Under the hypotheses of \Cref{lem:few-orbits}, suppose also that $B_{12W}$ contains no word of small support. Let $P$ be a good $k$-tuple and $M=|B_{3W}P|$. Then, with $q=10^5$,
\begin{equation}\label{eq:orbit-growth}
        |B_{19W}|\ge M\left(\frac{M}{\binom nk\,n^{O(L)}}\right)^{1/q}.
\end{equation}
\end{lem}

\begin{proof}
We adapt the simultaneous conjugation argument of Helfgott and Seress~\cite[Lemma~6.1]{helf-seress} and Helfgott~\cite[Section~5.3]{helfgott}. Here we prescribe the image of one point in each of several orbits. Choose $h_1,\ldots,h_q$ as in \Cref{lem:few-orbits}. Group the $M$ tuple images according to their underlying sets and take one representative in $B_{3W}$ for each image in the largest class. Left multiply by the inverse of one of these representatives. This gives at least $M/\binom nk$ distinct elements $v\in B_{6W}$ preserving $P$ setwise.

Choose a point in each of the $O(L)$ orbits covering at least $0.99(n-k)$ points. Keep a fraction at least $n^{-O(L)}$ of the $v$ agreeing on those chosen points. On this family the map
\[
        v\longmapsto (vh_jv^{-1})_{1\le j\le q}
\]
is injective. Indeed, equality for $v,v'$ implies that $(v')^{-1}v\in B_{12W}$ commutes with every $h_j$ and fixes the chosen points. It therefore fixes their entire orbits, hence at least $0.99(n-k)>0.49n$ points. By hypothesis $(v')^{-1}v=\id$.

Each coordinate lies in $B_{16W,(P)}$, since $v$ preserves $P$ setwise and $h_j$ fixes it pointwise. If we retained $m$ elements, some coordinate takes at least $m^{1/q}$ distinct values. Left multiplying these values by representatives of the $M$ different tuple images in $B_{3W}$ gives distinct elements of $B_{19W}$, proving \eqref{eq:orbit-growth}.
\end{proof}

\subsection{Iteration of the growth estimate}

\begin{prop}\label{prop:last-range}
Suppose that $S$ generates a $16$-transitive group and that $B_W$ supports a symmetric law accurate at $D=\ceil{L^4}$. If
\[
        T=\log_n |B_W|\ge n^\delta,\qquad
        1/\log L\le\delta\le1/2,
\]
then for all sufficiently large $n$ we have
\[
        A_n\subseteq B_{W\exp(O(L\log(1/\delta)))},
\]
with an absolute implied constant.
\end{prop}

\begin{proof}
Write $x=(\log T)/L$. We claim that either $B_{12W}$ contains a word of small support or
\[
        |B_{19W}|\ge |B_W|^{1+cx}
\]
for an absolute $c>0$. Assume the first alternative fails. Then $T\le\ceil{0.49n}$ and $T\ge n^{1/\log L}\ge4D$ for large $n$. With $q=10^5$, put
\[
        \eta=\frac{x}{1000q},\qquad k=\floor{(1-\eta)T}.
\]
Since $x\ge1/\log L$, eventually $\eta\ge L^{-1/8}$. If $|B_{9W}|\ge|B_W|^{1+c_0\eta}$ the claim follows. Otherwise \Cref{prop:entropy-growth,lem:invariant-law} give a good $k$-tuple $P$ such that $M=|B_{3W}P|\ge n^{(1-\eta)k}$, since the proportion of exceptional prefixes is $o(1)$.

As $k\ge T/2$, we have $\log(k/\e)\ge xL-\log(2\e)$. Using $\binom nk\le(\e n/k)^k$, which follows from $k!\ge(k/\e)^k$ by integrating $\log t$, we get
\[
        \frac{M}{\binom nk}\ge(k/\e)^k n^{-\eta k}\ge n^{xk/2}.
\]
Since $xk/L\to\infty$, the factor $n^{O(L)}$ in \eqref{eq:orbit-growth} costs at most $xk/6$ in base-$n$ logarithms. Thus \Cref{lem:orbit-growth} gives
\[
        \log_n |B_{19W}|\ge (1-\eta)k+\frac{xk}{3q}
        \ge \left(1+\frac{x}{4q}\right)T,
\]
where the last inequality uses $k\ge(1-\eta)T-1$ and $xT\to\infty$. This proves the claim with $c=\min\{c_0/(1000q),1/(4q)\}$.

Keep the original accurate law as we replace $W$ by $19W$ at each growth step. Each step increases $\log T$ by at least $\log(1+cx)\ge c'x$ for an absolute $c'>0$, so $x$ increases by a factor at least $1+c'/L$. Initially $x\ge\delta$, and always $x\le1$ since $|B_W|\le n!$. A word of small support must therefore occur within $O(L\log(1/\delta))$ steps. Applying \Cref{prop:small-support} costs a further factor $n^{O(1)}$ in radius, which is absorbed in the stated bound.
\end{proof}

\begin{cor}\label{cor:polynomial-criterion}
Fix $0<\delta<1$. Suppose that $S$ generates a $16$-transitive group and $|B_R|\ge n^{n^\delta}$ for some $R\ge1$. Then, for all sufficiently large $n$,
\[
        A_n\subseteq B_{R n^{O_\delta(1)}} .
\]
\end{cor}

\begin{proof}
Use \Cref{prop:initial-mixing} with the constant $K$ of \Cref{sec:block-mixing} to obtain accuracy at $\ceil{KL}$. At any stage a word of small support gives the conclusion by \Cref{prop:small-support}. Otherwise, starting at a radius containing the initial law and at least $R$, apply \Cref{prop:block-extension} with target $\min\{\floor{LD},\ceil{L^4}\}$ from each current degree $D$. The volume condition holds throughout since $\log_n|B_R|\ge n^\delta$, and $\ceil{L^4}\le n^{0.001}$ for large $n$. At most four applications suffice. Now apply \Cref{prop:last-range} with $\min\{\delta,1/2\}$, which eventually exceeds $1/\log L$.
\end{proof}

\section{The action of a centralizer on the fixed points}\label{sec:centralizers}

Let $F$ be the set of all fixed points of a short word $h$. Every word commuting with $h$ preserves $F$. We shall find a subset of $F$ on which short words commuting with $h$ give both the transitivity and the number of distinct permutations needed for induction. Here we use that the bound on the number of words with prescribed tuple images holds for \emph{every} input tuple.

\begin{lem}\label{lem:centralizers}
Let $B_R$ be the word balls for a symmetric set of permutations of $[n]$, and put $L=\log n$. Suppose $W\ge1$ and $h\in B_W$ has fixed point set $F$ of size $f$, where
\[
        L^{20}\le f\le n^{0.999}.
\]
Let $HL\le k\le f^{1/3}$, where $H$ is a sufficiently large absolute constant. Suppose that $B_W$ sends any ordered $k$-tuple of distinct points to any other and that
\[
        \log|B_{4W}|\le kL+10^{-7}k\log f.
\]
For $X\subseteq F$ write
\[
        C_X=\{w\in B_{2W}:wh=hw,\ wx=x\text{ for all }x\in X\}.
\]
For all sufficiently large $n$ there are sets $X\subseteq F$ and $Y\subseteq F\setminus X$ with
\[
        |X|\le 10^3\log f,\qquad |Y|\ge f^{0.9999}
\]
such that $C_X$ preserves $Y$ setwise, $\ang{C_X}$ acts $16$-transitively on $Y$, and
\[
        |\{w|_Y:w\in C_X\}|\ge |Y|^{0.9998k}.
\]
\end{lem}

\begin{proof}
Put
\[
        D=\frac{|B_{4W}|}{(n)_k}\le f^{2\cdot10^{-7}k},
\]
where we used $\log(n)_k=kL-O(k^2/n)$. For any $P,Q\in\Omega_k$, at most $D$ elements of $B_{3W}$ send $P$ to $Q$. Indeed, for each $Z\in\Omega_k$ choose $u_Z\in B_W$ sending $Q$ to $Z$. Left multiplication by the $u_Z$ gives $(n)_k$ disjoint translates of this set of elements inside $B_{4W}$.

\textbf{Large invariant sets.}
Fix $X\subseteq F$ of size $a\le 3k/4$ and put $l=k-a$. Fix $P\in\Omega_k$. For every $Z\in\Omega_k(F)$ beginning with a fixed ordering of $X$, choose $v_Z\in B_W$ sending $P$ to $Z$. Each $v_Z^{-1}hv_Z$ fixes $P$ pointwise and belongs to $B_{3W}$, so there are at most $D$ possible conjugates. If $Z,Z'$ give the same conjugate, then $v_{Z'}v_Z^{-1}\in C_X$ sends $Z$ to $Z'$. Fixing $Z$ in the largest class and varying $Z'$ in that class gives
\[
        |C_X|\ge\frac{(f-a)_l}{D}.
\]

Let $U\subseteq F\setminus X$ be invariant under $C_X$, with $|U|\ge l$, and take any $l$-element subset $Z\subseteq U$. The restriction of $w\in C_X$ to $Z$ determines its values on the entire $k$-tuple obtained by ordering $X$ and then $Z$. The same bound on the fibres gives
\begin{equation}\label{eq:restrictions}
        |U|^l\ge |\{w|_Z:w\in C_X\}|
        \ge \frac{(f-a)_l}{D^2}
        \ge f^{l-10^{-6}k}.
\end{equation}
For the last inequality we used $\log(f-a)_l=l\log f-O(k^2/f)$ and $k^2/f=o(1)$. Since $l\ge k/4$, we have $|U|\ge f^{0.9999}$. In particular no such $U$ can have size between $l$ and $10k^2$, since $10k^2\le10f^{2/3}<f^{0.9999}$.

\textbf{Passing to an orbit.}
Start with $X=\varnothing$ and $Y=F$. At each stage $Y\subseteq F\setminus X$ is invariant under $C_X$ and has size $N\ge f^{0.9999}$. Let $G$ be the group induced by $\ang{C_X}$ on $Y$. If $G$ is $16$-transitive we stop.

If $G$ is intransitive, it has an orbit of size at least $k$. Otherwise, adding orbits until their union first has size at least $k$ gives an invariant set of size less than $2k$, contrary to \eqref{eq:restrictions}. Replace $Y$ by an orbit of size at least $k$, leaving $X$ unchanged. Its size is at least $f^{0.9999}$ by \eqref{eq:restrictions}, and the new action is transitive.

Suppose now that $G$ is transitive, and take $1\le t\le15$ maximal such that $G$ is $t$-transitive. The pointwise stabilizer of an ordered $t$-tuple in $Y$ has at least two orbits on the remaining points. Choose a smallest one, of size $b\le N/2$. If $b\ge k$, adjoin the $t$ points to $X$ and replace $Y$ by this orbit. The new set of short words is contained in the old one and fixes the $t$ points, so it preserves the orbit. Again \eqref{eq:restrictions} gives the required lower bound on its size.

Every step that enlarges $X$ at least halves $N$. Thus these steps together add at most $15\log_2 f\le 10^3\log f$ points. Taking $H$ large enough makes this at most $10^{-5}k$. In particular we may temporarily adjoin up to $\ceil{k/2}$ further points while keeping $|X|\le3k/4$.

\textbf{Excluding small orbits of the stabilizer.}
Suppose $b<k$. Let $E$ be the $G$-orbit of the ordered $t$-tuple followed by one point in the chosen orbit of its stabilizer. We have $|E|=(N)_t b$. Prescribing distinct values in \emph{any} $t$ positions of $E$ leaves exactly $b$ completions, since $G$ is $t$-transitive.

Choose an ordered list of $m=\ceil{k/2}$ distinct points of $Y$ uniformly at random. Fix in advance $m$ distinct $t$-subsets of the positions, ordering each in increasing order. This is possible since $1\le t<m$. For each of the resulting $t$-tuples, choose a uniform last coordinate completing it to a member of $E$, independently conditional on the list.

With positive probability the $m$ outputs are distinct and avoid the list. Indeed, conditional on its input tuple, an output hits one of the other points of the list with probability at most $m/(N-t)$. For two different input tuples, choose a position in the first absent from the second. Reveal the list except at that position, and also reveal the second output. The unrevealed point is still uniform among $N-m+1$ choices. At most $b$ of these allow the second output as a completion of the first tuple, by prescribing the other $t$ coordinates of $E$. For each such choice the first output equals the second with probability $1/b$. Thus the collision probability is at most $1/(N-m+1)$. Summing the two bounds over outputs and pairs gives a failure probability $O(k^2/N)=o(1)$.

Fix a successful list and adjoin its points to $X$, obtaining $X'$. Let $U$ be the union of all possible completions of the selected inputs, with the points of the list removed. Each element of $C_{X'}$ preserves $E$ and fixes the inputs pointwise, so $U\subseteq F\setminus X'$ is invariant under $C_{X'}$. But
\[
        k-|X'|=k-|X|-m\le m\le |U|\le mb\le k^2,
\]
contradicting \eqref{eq:restrictions} for $X'$.

The process therefore ends with a $16$-transitive action. Since $l=k-|X|\ge(1-10^{-5})k$, applying \eqref{eq:restrictions} to any $l$-element subset of $Y$ gives at least $f^{0.9998k}\ge |Y|^{0.9998k}$ distinct restrictions to $Y$.
\end{proof}

We next reduce the number of fixed points when it exceeds the upper bound in \Cref{lem:centralizers}.

\begin{lem}\label{lem:fixed-points}
Suppose $B_U$ supports a law whose transition probabilities on ordered pairs are within relative error $n^{-3}$ of uniform. If $h\in B_U$ fixes $f>n^{0.999}$ points and moves more than $0.51n$ points, then for all sufficiently large $n$ some word in $B_{O(UL)}$ fixes between $n^{0.98}$ and $n^{0.999}$ points.
\end{lem}

\begin{proof}
Put $p=f/n$ and take $q$ least with $p^q\le n^{-0.01}$. Since $n^{-0.001}<p<0.49$, we have $q=O(L)$ and $p^q>n^{-0.011}$. Take independent samples $g_1,\ldots,g_q$ from the given law and set $h_i=g_i h g_i^{-1}$. The inverse law satisfies the same estimate on ordered pairs by transposition, and on single points by taking marginals. Thus the number $Z$ of common fixed points of the $h_i$ satisfies
\[
        \mathbb E Z=(1+o(1))np^q,\qquad
        \mathbb E[Z(Z-1)]=(1+o(1))(n)_2
                \left(\frac{(f)_2}{(n)_2}\right)^q.
\]
Since $q/f=o(1)$, the latter expression is asymptotic to $(\mathbb E Z)^2$. Also $np^q>n^{0.989}$, so $Z=(1+o(1))np^q$ with probability tending to one by Chebyshev's inequality.

For $y\ne x$, summing over the moved points $u$ of $h$ gives
\[
        \Pr(h_i y=x)
        =\sum_{u\in\supp(h)}\Pr(g_i u=y,\ g_i hu=x)
        \le (1+n^{-3})\frac{n-f}{(n)_2}\le\frac2n.
\]
If $h_q\cdots h_1$ fixes $x$ outside the common fixed set, the trajectory starting at $x$ must return from some $y\ne x$. Conditioning on the past at each step bounds this probability by $2q/n$. The expected number of these additional fixed points is at most $2q$, so with probability tending to one there are fewer than $n^{0.1}$ by Markov's inequality. The product then has the required number of fixed points and length at most $3qU$.
\end{proof}

\section{Relative error on ordered tuples}\label{sec:precision}

We now show how to pass from the mixing estimate at degree $\ceil{L^4}$ to a polynomial bound on the diameter. As before, $S=S^{-1}$ generates a $16$-transitive permutation group on $[n]$. Write
\[
        L=\log n,\qquad D=\ceil{L^4},\qquad T(W)=\log_n|B_W|.
\]
We denote the starting radius by $U$ and keep the law at this radius even when we have constructed laws on longer tuples.

\begin{prop}\label{prop:precision}
Suppose that $n$ is sufficiently large, $U\ge1$, $T(U)\ge4D$ and $B_U$ supports a symmetric law accurate at $D$. Then
\[
        A_n\subseteq B_{U n^{C}}
\]
for an absolute constant $C$.
\end{prop}

At a current radius $W$ write $T=T(W)$. We keep track of the length $k$ of the tuples on which we have a relative error estimate. Increasing $k$ is useful even if $T$ hardly changes. Indeed, the quantity
\begin{equation}\label{eq:potential}
        \log k+\log T
\end{equation}
is nondecreasing and at most $2L$. We shall bound the logarithm of each radius multiplier by a constant times the increase in \eqref{eq:potential}. We stop as soon as either $T$ or $k$ reaches $n^{0.0001}$, or a word of small support occurs.

There are two cases, according as a short nonidentity word fixes at least $n^{1-\tau}$ points or all such words fix fewer points, where
\[
        \tau=10^{-160}.
\]
In the first case we average over fixed sets of permutations. In the second case we first produce short lists of possible images and then use them to bound a second moment. We complete the proof of \Cref{prop:precision} in \Cref{sec:iteration}.

\subsection{Precision and the harmonic subspace}

For a law on permutations write $C_j=\mathbb E U_g$ for its transition matrix on $\Omega_j$, $\Pi_j$ for uniform averaging and
\[
        \lambda_j=\|C_j-\Pi_j\|_{2\to2}.
\]
We use real vectors, with counting measure unless otherwise specified. The condition that $C_k=\Pi_k$ is usually called $k$-wise independence of a random permutation. For a discussion of approximate versions see Alon and Lovett~\cite[Section~1]{alon-lovett}. Here we need a pointwise relative error estimate because we shall condition on prescribed images of a tuple. We call the law \emph{precise at $k$} if
\begin{equation}\label{eq:precise}
        \left|\Pr(gX=Y)-\frac1{(n)_k}\right|
        \le \frac{n^{-100k}}{(n)_k}
        \qquad (X,Y\in\Omega_k).
\end{equation}
Summation over completions gives the same relative error at every degree $j\le k$. The inverse law has the same property by transposition. The maximum absolute row sum and column sum of $C_j-\Pi_j$ are both at most $n^{-100k}$. Hence $\lambda_j\le n^{-100k}$ by Cauchy--Schwarz.

A law accurate at $k$ in the sense of \Cref{sec:block-mixing} becomes precise at $k$ after $m=\ceil{20L}$ independent steps. Indeed, by the column sum bound in that section, each entry of $C_k^m-\Pi_k$ has absolute value at most
\[
        (2\e^{-10k})^m\le n^{-101k}\le n^{-100k}/(n)_k.
\]
Conversely, a precise law is accurate. Taking the product of the inverse of one sample and an independent sample gives a symmetric accurate law at twice the radius.

If $B_W$ supports a law precise at $k$, all ordered $k$-tuples occur as images of any one such tuple. In particular, for $k\le n^{0.001}$,
\begin{equation}\label{eq:precision-volume}
        T(W)\ge\log_n(n)_k\ge k-O\!\left(\frac{k^2}{nL}\right).
\end{equation}
Consequently, if either $T(W)$ or $k$ reaches $n^{0.0001}$, we have $T(W)\ge n^{0.00009}$ for large $n$. In the case of $k$ we can always take a marginal of degree $\ceil{n^{0.0001}}$. Thus \Cref{cor:polynomial-criterion} gives $A_n\subseteq B_{Wn^{O(1)}}$.

\begin{lem}\label{lem:harmonic-lift}
Let $\mathcal H_j$ be the space of harmonic vectors on $\Omega_j$. For $j\ge2$,
\[
        \lambda_j\le\max\{\lambda_{j-1},\|C_j|_{\mathcal H_j}\|_{2\to2}\}.
\]
If $v\in\mathcal H_j$ and $P$ is a fixed prefix of length $i<j$, the row $v_P$, defined by $v_P(X)=v(P,X)$, is harmonic on $\Omega_{j-i}([n]\setminus P)$.
\end{lem}

\begin{proof}
The row assertion follows by summing in a suffix coordinate. For each of the $j$ positions, lift a function on $\Omega_{j-1}$ by omitting that position. The adjoint of the lift sums over the omitted coordinate. Consequently the orthogonal complement of the span of the lifted spaces is precisely $\mathcal H_j$.

Every lift intertwines both the transition matrices and their adjoints, since this holds for each permutation and its inverse. In particular both subspaces are invariant under $C_j$ and $C_j^*$. Lift an orthonormal eigenbasis of $C_{j-1}^*C_{j-1}$ containing the constant vector, using all $j$ lifts. These eigenvectors of $C_j^*C_j$ span $\mathcal H_j^\perp$. The lifts of the nonconstant basis vectors have mean zero, and their eigenvalues are at most $\lambda_{j-1}^2$. The assertion follows upon restriction to the orthogonal complement of the constants.
\end{proof}

We shall also need a version of \Cref{lem:harmonic-decay} in which a saving in the fraction of fixed points gives a corresponding saving in the exponent.

\begin{lem}\label{lem:conjugacy-precise}
Let $M=n-o(n)$, $0<b\le1$ with $bL\to\infty$, and $L^2\le s\le n^{0.0001}$. Suppose that $w$ is a permutation of $M$ points with at most $n^{1-b}$ fixed points. If $p$ is uniform on the symmetric group on these points, then $\mathbb E U_{p^{-1}wp}$ has norm at most $n^{-bs/30}$ on harmonic $s$-tuple vectors for all sufficiently large $n$.
\end{lem}

\begin{proof}
Fix an input tuple $X$ and write $Y=p^{-1}wpX$. An overlap of at least $s/2$ entries between $X$ and $Y$ requires that the uniform tuple $pX$ contain either at least $s/4$ fixed points of $w$ or at least $s/4$ nonloop arrows of $w$ with both endpoints in the tuple. The probability of the first event is at most
\[
        2^s(2n^{-b})^{s/4},
\]
by choosing the positions of the fixed points and exposing them first. In the second event we can select $t=\ceil{s/12}$ arrows with pairwise disjoint endpoints. Each selection removes at most three arrows, including the selected one, since each point has at most one incoming and one outgoing arrow. Specify the positions of these $2t$ endpoints and expose all their sources before the targets. The probability of the second event is at most
\[
        s^{2t}(M-2s)^{-t}.
\]

For each remaining overlap pattern, $r>s/2$ entries of $Y$ are outside $X$. Conditional on the pattern, these entries are uniformly distributed over the ordered distinct choices outside $X$, by invariance under permutations fixing $X$ pointwise. As in the proof of \Cref{lem:harmonic-decay}, inclusion--exclusion expresses the sum of a harmonic function over these choices as $(-1)^r$ times the sum over bijections onto the $r$ unused entries of $X$. Indeed, any term with an unrestricted coordinate vanishes upon summing in that coordinate. For a function of supremum norm one the absolute conditional mean is therefore at most $r!/(M-s)_r$.

Adding the two probabilities and the maximum of the last bound gives at most $n^{-bs/30}$, since $bL\to\infty$ and $s\le n^{0.0001}$. The conjugacy average is self-adjoint because $w$ and $w^{-1}$ have the same cycle type. The supremum norm estimate for its adjoint on functions thus applies to every harmonic eigenvector, giving the asserted norm bound.
\end{proof}

\section{A word with many fixed points}\label{sec:many-fixed}

Assume throughout this section that $U$ satisfies the hypotheses of \Cref{prop:precision}. We first deal with the case in which a short word fixes a large set. The radius at which this word is found may be much larger than $U$.

\begin{prop}\label{prop:many-fixed}
If $\id\ne w_0\in B_R$ and $|\Fix(w_0)|\ge n^{1-\tau}$, then
\[
        A_n\subseteq B_{\max\{U,R\}n^{O(1)}}.
\]
\end{prop}

We will maintain a law precise at $k$ in $B_W$, with $W\ge \max\{U,R\}$ and $k\ge D$. We call the step at $W$ \emph{slow} if, with $T=T(W)$,
\begin{equation}\label{eq:fixed-slow}
        T<n^{0.0001},\qquad k<n^{0.0001},\qquad
        |B_{30W}|\le n^{(1+10^{-26})T}
\end{equation}
and $B_{30W}$ contains no word of small support. Here $T\ge4D$ throughout. We first establish two estimates at a slow step. The first gives many conjugates of $w_0$. The second bounds the number of short words with even larger fixed sets.

\subsection{Conjugates and incidences}

\begin{lem}\label{lem:many-conjugates}
At a slow step, with $q=10^5$, we have
\[
        |\{vw_0v^{-1}:v\in B_{2W}\}|\ge n^{T/(2q)}.
\]
\end{lem}

\begin{proof}
Let $\mu$ be the original law in $B_U$ accurate at $D$. Take $q$ independent conjugates $w_i=g_iw_0g_i^{-1}$ with $g_i\sim\mu$. We show that the $g_i$ can be chosen so that $O(L)$ orbits of $\ang{w_1,\ldots,w_q}$ cover at least $0.99n$ points.

Under uniform conjugation the resulting permutation has a conjugation-invariant law and moves more than $0.51n$ points. Thus the invariant-law part of the proof of \Cref{lem:few-orbits} gives \eqref{eq:path-moments} with $N=n$. To pass to the actual law, fix $t\le100L^2$ and $X,Y\in\Omega_t$. The event $gw_0g^{-1}X=Y$ is the disjoint union over $Z\in\Omega_t$ of
\[
        gZ=X,\qquad g w_0Z=Y.
\]
Each consistent pair of prescriptions involves at most $2t\le D$ points. Hence changing $g$ from uniform to $\mu$ changes the probability by at most $n^t\e^{-10D}$. In the expansion of the path moments, with $r=\ceil L$ and $d=\ceil{20L}$, this gives a total error at most
\[
        n^{2r}(d+1)^{2r}q\,n^{100L^2}\e^{-10D}=o(n^{-3}).
\]
The last paragraph of the proof of \Cref{lem:few-orbits} now gives the required orbits.

Choose one point in each covering orbit. At least $n^{T-O(L)}$ elements $v\in B_W$ have the same images on these representatives. On this family the map
\[
        v\longmapsto(vw_iv^{-1})_{1\le i\le q}
\]
is injective. Indeed, if the images of $v$ and $v'$ coincide, $(v')^{-1}v\in B_{2W}$ centralizes all the $w_i$ and fixes the representatives. It fixes the entire covering orbits and hence is the identity. Some coordinate takes at least $n^{T/(2q)}$ values, since $T\ge4D$. Each is a conjugate of $w_0$ by an element $vg_i\in B_{2W}$.
\end{proof}

\begin{lem}\label{lem:fixed-incidences}
At a slow step let $0<a\le\tau$ and $aT\le k/8$. Then
\[
        \mathcal F_a=\{w\in B_{10W}:|\Fix(w)|\ge n^{1-a}\}
        \quad\text{satisfies}\quad
        |\mathcal F_a|\le n^{10^{-6}T}.
\]
\end{lem}

\begin{proof}
Put $j=\floor{(1-10^{-8})T}$. Fix $w\in\mathcal F_a$, put $F=\Fix(w)$ and $f=|F|$, and choose $Y$ uniformly in $\Omega_j(F)$. Independently choose $g$ according to the law precise at $k$. We first show that $gY$ has total variation distance $o(1)$ from uniform on $\Omega_j$, uniformly in $w$.

\textbf{Intersections of two translates.}
For a fixed $f$-set $A$ put $Z=|A\cap gF|$, $\mu=f^2/n$ and $t=\floor{k/2}$. When $g$ is uniform, expose the $f$ images one at a time. Two possible answers to the next query can be coupled by transposing their labels in the remaining sample, so the resulting counts differ by at most one. The conditional means therefore have increments of absolute value at most one. The conditional exponential moment argument in the proof of \Cref{lem:harmonic-decay} gives
\[
        \Pr_{\rm unif}(|Z-\mu|\ge x)\le 2\exp(-x^2/(2n)).
\]
Integration of this bound against $2t x^{2t-1}\,dx$ yields
\[
        \mathbb E_{\rm unif}\left|\frac{Z-\mu}{n}\right|^{2t}
        \le 2t!\left(\frac2n\right)^t\le 2(2t/n)^t.
\]
Each raw moment of $Z/n$ up to order $2t$ is a sum of expectations of products of indicators $\mathbf 1_{\{gx\in A\}}$ on at most $k$ distinct inputs, with nonnegative coefficients of sum at most one. By \eqref{eq:precise} each such moment changes by at most $n^{-100k}$ when $g$ has the given law. The centred moment changes by at most $2^{2t}n^{-100k}$. Since $\mu/n\ge n^{-2a}$ and $k\le n^{0.0001}$, Markov's inequality gives
\[
        \Pr\bigl(Z>(1+n^{-0.01})\mu\bigr)
        \le n^{(0.02+4a)t}\bigl(2(2t/n)^t+2^{2t}n^{-100k}\bigr)
        \le n^{-0.4k}.
\]

Take $A=g'F$ for an independent copy $g'$ of $g$. If $\nu$ is the law of $gY$, two independent samples coincide with probability $\mathbb E(Z)_j/(f)_j^2$, by conditioning on the two translates. Thus
\begin{align*}
        (n)_j\sum_X\nu(X)^2
        &=(n)_j\frac{\mathbb E(Z)_j}{(f)_j^2}\\
        &\le (1+o(1))(1+n^{-0.01})^j+n^{-0.4k+aj+o(1)}
        =1+o(1).
\end{align*}
Indeed $j^2/f=o(1)$, and on the exceptional event we use $(Z)_j\le(f)_j$ and $(n)_j/(f)_j\le(1+o(1))n^{aj}$. Here $aj\le k/8$. Subtracting one and applying Cauchy--Schwarz to the difference from uniform proves the total variation assertion.

\textbf{Counting incidences.}
For a uniform $X\in\Omega_j$ we claim that
\begin{equation}\label{eq:fixed-entropy}
        \mathbb E\log_n|B_W X|\ge (1-10^{-9})j.
\end{equation}
Use the original symmetric accurate law in $B_U\subseteq B_W$. In \Cref{sec:recovery} take $\eta=10^{-8}$ and $\gamma=10^{-25}$. For $0\le i<j$ the slack $1-i/T$ is at least $10^{-8}$ and $\gamma\ge L^{-1/2}$ for sufficiently large $n$. By \eqref{eq:fixed-slow}, $|B_{9W}|<|B_W|^{1+\gamma}$. Hence \Cref{lem:entropy-loss} gives $\Delta_i\le3\cdot10^4\gamma/10^{-8}<10^{-9}$. For $v$ uniform in $B_W$ and independent of $X$, the entropy chain rule gives
\[
        \mathbb E\log_n|B_W X|\ge L^{-1}H(vX\mid X)
        \ge\sum_{i=0}^{j-1}(1-\Delta_i),
\]
as conditioning on the unused entries of the input tuple does not affect the law of $v$ given its prescribed images. This proves \eqref{eq:fixed-entropy}.

The nonnegative deficit $T-\log_n|B_W X|$ is at most $T$. Transferring \eqref{eq:fixed-entropy} to $gY$ therefore gives
\[
        \mathbb E\bigl(T-\log_n|B_W gY|\bigr)
        \le T-(1-10^{-9})j+o(T)<\tfrac12\,10^{-7}T.
\]
By Markov's inequality and $B_WgY\subseteq B_{2W}Y$, at least half the tuples $Y\in\Omega_j(F)$ satisfy
\[
        |B_{2W}Y|\ge n^{(1-10^{-7})T}.
\]
Each such $Y$ is fixed by at most $|B_{12W}|n^{-(1-10^{-7})T}$ members of $\mathcal F_a$. Indeed, left multiplication by representatives of the different images of $Y$ gives disjoint translates of the words fixing $Y$ inside $B_{12W}$. Count the pairs $(w,Y)$, using $(f)_j\ge(1-o(1))n^{(1-a)j}$ for each $w$ and at most $n^j$ choices of $Y$ in total. We obtain
\[
        |\mathcal F_a|\le(2+o(1))n^{aj}|B_{12W}|n^{-(1-10^{-7})T}
        \le n^{10^{-6}T},
\]
by \eqref{eq:fixed-slow} and $a\le\tau$.
\end{proof}

\subsection{Extending precision by averaging over fixed sets}\label{sec:weighted-jump}

Suppose that we have many words with large fixed sets, but that few pairs of words agree on substantially more points. We shall use a random translate of a fixed set to contain a prescribed prefix. The prefix may be longer than the tuples on which our law is precise. We first show that the probability of containment is close to the uniform probability for most prefixes, with a bound on the absolute error independent of the set.

\begin{lem}\label{lem:wt-containment}
Let $n$ be sufficiently large, $L=\log n$, $L^4\le k\le n^{0.0001}$ and $1\le i\le n^{0.0001}$. Suppose that $\sigma$ is precise at $k$. For $H\subseteq[n]$, $P$ uniform in $\Omega_i$ and $g\sim\sigma$ independent of $P$, we have
\begin{equation}\label{eq:wt-containment}
        \left\|\Pr_g(gP\subseteq H)-\frac{(|H|)_i}{(n)_i}\right\|_{L^2(P)}
        \le n^{-0.02k}.
\end{equation}
The same holds for the inverse law. For either law we may first prescribe the images of at most $2\floor{10^{-6}k}$ distinct labels, with distinct prescribed images. In that case $P$ is sampled on the remaining input labels, $H$ is restricted to the remaining output labels and $n$ in the denominator is replaced by the number of remaining labels.
\end{lem}

\begin{proof}
Put $s=\floor{10^{-6}k}$. After the prescriptions, identify the remaining input and output sets with $[m]$, where $m\ge n-2s$. For every tuple of length at most $k-2s$ the conditional probabilities have relative error at most $3n^{-100k}$, by dividing the joint probabilities by the probability of the prescriptions. Transposing the original transition matrix gives the same assertion for the inverse law.

Write $f=|H|$ after restriction. For independent samples $g,g'$ of the conditional law put
\[
        Z=|g^{-1}H\cap(g')^{-1}H|,\qquad \mu=f^2/m.
\]
Averaging over the prefix first gives
\[
        \mathbb E_P\left(\Pr_g(gP\subseteq H)-\frac{(f)_i}{(m)_i}\right)^2
        =\mathbb E_{g,g'}\frac{(Z)_i}{(m)_i}
           -\left(\frac{(f)_i}{(m)_i}\right)^2.
\]
For each fixed $g'$, replacing $g$ by a uniform permutation makes the right side zero. We compare these two laws of $g$ with $g'$ fixed.

Indeed, $Z/m$ is the average over $x\in[m]$ of the indicators of $x\in(g')^{-1}H$ and $gx\in H$ holding together. Every moment of $Z/m$ up to order $k-2s$ changes by at most $3n^{-100k}$, since each product of indicators in its expansion uses at most $k-2s$ distinct images. Thus for $Y=(Z-\mu)/m$ the change in $\mathbb E Y^d$ is at most $3\cdot 2^d n^{-100k}$ for $0\le d\le k-2s$.

Under uniform relabelling, $Z$ is the number of hits on a fixed $f$-set in $f$ draws without replacement and has mean $\mu$. The martingale of conditional means obtained by exposing the draws has increments of absolute value at most one. To compare two possible next draws, interchange their labels in the completion, changing the final count by at most one. For a centred increment in $[-1,1]$, convexity bounds its conditional exponential moment at $u$ by $\cosh u\le\e^{u^2/2}$. Iterating and applying Markov's inequality at $u=\pm x/m$ gives
\[
        \Pr_{\rm unif}(|Z-\mu|\ge x)\le 2\e^{-x^2/(2m)}
        \qquad(x\ge0).
\]
With $t=\floor{k/4}$, integration gives $\mathbb E_{\rm unif}|Y|^{2t}\le 2t!(2/m)^t$. Consequently for either law,
\[
        \Pr(|Y|>n^{-0.1})
        \le n^{0.2t}\bigl(2(2t/m)^t+3\cdot 2^{2t}n^{-100k}\bigr)
        \le n^{-0.18k},
\]
using $2t\le k-2s$ and $k\le n^{0.0001}$.

Consider the polynomial
\[
        \frac{(Z)_i}{(m)_i}=
        \frac{m^i}{(m)_i}\prod_{\ell=0}^{i-1}
             \left(\frac{\mu-\ell}{m}+Y\right).
\]
The coefficient of $Y^d$ has absolute value at most $2\binom id$, since $i^2/m=o(1)$. Truncate at degree $2t$. On $|Y|\le1$ the truncated polynomial has absolute value at most $2\sum_{d=0}^{2t}i^d\le n^{0.002k}$, and the difference of its two expectations is at most $6n^{-100k}\sum_{d=0}^{2t}(2i)^d\le n^{-90k}$. On $|Y|\le n^{-0.1}$ the omitted terms have total absolute value at most $4(in^{-0.1})^{2t+1}$. The full polynomial belongs to $[0,1]$ for every possible $Z$. Thus the difference of the expectations of the full polynomial is at most
\[
        n^{-90k}+8(in^{-0.1})^{2t+1}
                   +2(1+n^{0.002k})n^{-0.18k}\le n^{-0.04k}.
\]
Averaging over $g'$ and taking square roots proves the lemma.
\end{proof}

\begin{lem}\label{lem:weighted-jump}
Put $L=\log n$ and $T=\log_n|B_W|$. Suppose $n$ is sufficiently large, $T<n^{0.0001}$ and $B_W$ supports a law $\sigma$ precise at $k\ge L^4$. Let
\[
        \max\left\{\frac{k}{8T},L^{-1/2}\right\}<a\le10^{-160},
        \qquad b=a^{3/2},\qquad r=a^{-1/8},\qquad J=\floor{rk}.
\]
Suppose a nonempty family $\mathcal D\subseteq B_{10W}$ satisfies, for every $c\in\mathcal D$,
\begin{equation}\label{eq:wt-family}
\begin{aligned}
        |\Fix(c)|&\ge n^{1-a},\\
        \bigl|\{c'\in\mathcal D:|\Fix((c')^{-1}c)|>n^{1-b}\}\bigr|
              &\le n^{-a^{1/4}T}|\mathcal D|.
\end{aligned}
\end{equation}
Then there is a radius $W'\ge W$ with $\log(W'/W)=O(\log(1/a))$ such that either
\[
        \log_n|B_{W'}|\ge T/a
        \qquad\text{or}\qquad
        B_{W'}\text{ supports a law precise at }J.
\]
\end{lem}

\begin{proof}
We have $bL>L^{1/4}$, $r<L^{1/16}$ and $rk<8arT\le0.01T$. First suppose that a radius $V\ge W$ satisfies
\begin{equation}\label{eq:wt-volume}
        K:=\frac{|B_{V+11W}|}{|B_V|}\le n^{aT/4}.
\end{equation}
We will obtain precision at $J$ at radius $O(rV/b)$. At the end we choose $V$.

\textbf{Intersections of fixed sets.}
Put $\varepsilon=10^{-12}b/r$. Start with $F=[n]$ and $\mathcal A=\mathcal D$. At each stage write
\[
        F_c=F\cap\Fix(c),\qquad p_c=|F_c|/|F|
        \qquad(c\in\mathcal A).
\]
For independent uniform $c,c'\in\mathcal A$, consider the event
\begin{equation}\label{eq:wt-intersection}
        |F_c\cap F_{c'}|>n^\varepsilon |F|p_cp_{c'}.
\end{equation}
If it has probability greater than $n^{-aT}$, choose $c$ with at least this fraction of partners. Replace $\mathcal A$ by those partners and $F$ by $F_c$. For each retained $c'$ the new density $|F_c\cap F_{c'}|/|F_c|$ exceeds $n^\varepsilon p_{c'}$. All densities start at least $n^{-a}$ and never exceed one, so there are at most $a/\varepsilon$ replacements. At each replacement we retain at least a fraction $n^{-a}$ of the labels. Hence at termination
\[
        \frac{|\mathcal A|}{|\mathcal D|}\ge n^{-a^2 T/\varepsilon}
           \ge n^{-0.001a^{1/4}T},\qquad
        |F|\ge n^{1-a^2/\varepsilon}\ge n^{1-10^{-6}/r},
        \qquad p_c\ge n^{-a}.
\]
Here $a^2/\varepsilon=10^{12}a^{3/8}\le\min\{0.001a^{1/4},10^{-6}/r\}$. For independent uniform members of the final $\mathcal A$, the probability of \eqref{eq:wt-intersection} is at most $n^{-aT}$. By \eqref{eq:wt-family} the probability of $|\Fix((c')^{-1}c)|>n^{1-b}$ is at most
\[
        n^{-a^{1/4}T}\frac{|\mathcal D|}{|\mathcal A|}
        \le n^{-0.99a^{1/4}T}\le n^{-aT}.
\]

\textbf{Weighting the prefix.}
Take independent $g,\gamma\sim\sigma$ and $d$ uniform on $B_V$, independent of $g,\gamma$. Write $C_j$ for the transition matrix of $\gamma dg$ on $\Omega_j$ and $\lambda_j=\|C_j-\Pi_j\|$. We use this one law for every $j$. For now fix $k<j\le J$ and put
\[
        s=\floor{10^{-6}k},\qquad i=j-s,\qquad
        \rho_H=\frac{(|H|)_i}{(n)_i}\quad(H\subseteq[n]).
\]
In particular $\rho_F,\rho_{F_c}\ge n^{-0.00001k}$. Indeed $|F_c|\ge n^{1-a-10^{-6}/r}$, $i^2/|F_c|=o(1)$ and $(a+10^{-6}/r)i\le(ar+10^{-6})k$.

Take $h\sim\sigma$ and $c\sim\operatorname{Unif}(\mathcal A)$ independently of each other and of the preceding words. For a prefix $Y\in\Omega_i$ define
\[
        \ell(Y)=\mathbb E_{h,c}\frac{\mathbf 1_{\{Y\subseteq hF_c\}}}{\rho_{F_c}}.
\]
For uniform $Y$, \Cref{lem:wt-containment} applied to $h^{-1}$ and the triangle inequality give $\|\ell-1\|_{L^2(Y)}\le n^{-0.019k}$. Since $g$ preserves uniform measure, Markov's inequality shows that, except for a fraction at most $n^{-0.01k}$ of input prefixes $P$,
\begin{equation}\label{eq:wt-good-weight}
        \mathbb E_g|\ell(gP)-1|^2\le n^{-0.01k}.
\end{equation}

Take a harmonic vector $v$ and any vector $u$ on $\Omega_j$, both of counting norm at most one. For $P\in\Omega_i$ let $v_P$ denote the row $X\mapsto v(P,X)$ on $s$-tuples in the complement of $P$, and similarly for $u$. Each $v_P$ is harmonic there. For any collection $\mathcal P$ of prefixes satisfying \eqref{eq:wt-good-weight}, consider
\[
        \sum_{P\in\mathcal P}\mathbb E_{\gamma,g,d}
            \langle u_{\gamma dY},U_{\gamma dg}v_P\rangle,
        \qquad Y=gP.
\]
Inserting the factor $\ell(Y)$ changes this sum by at most $n^{-0.005k}$. In fact, by Cauchy--Schwarz the squared error is at most
\[
        \left(\sum_{P\in\mathcal P}\mathbb E_g|\ell(gP)-1|^2\|v_P\|^2\right)
        \left(\sum_{P\in\mathcal P}\mathbb E_{\gamma,g,d}\|u_{\gamma dgP}\|^2\right)
        \le n^{-0.01k},
\]
as every permutation preserves counting measure.

\textbf{Conditioning on a product.}
Put $z=dhc^{-1}\in B_{V+11W}$, so $d=zch^{-1}$. In the original probability space, given $h,z$, the element $c$ is uniform on the fibre
\[
        \mathcal C_{h,z}=\{c\in\mathcal A:zch^{-1}\in B_V\}.
\]
Indeed each such $c$ determines exactly one allowed $d$. We keep the induced distribution of $z$ given $h$, so $g,\gamma$ remain independent of $(h,z,c)$. On the event $Y\subseteq hF_c$ the permutation $c$ fixes $h^{-1}Y$ pointwise and $dY=zh^{-1}Y$. Define
\[
        B_P=\mathbb E_{c\mid h,z}
             \left[\mathbf 1_{\{Y\subseteq hF_c\}}\,
                  \frac{\rho_F}{\rho_{F_c}}U_{zch^{-1}g}v_P\right].
\]
All nonzero terms are vectors on the same complement, that of $zh^{-1}Y$. Moreover $B_P=0$ unless $Y\subseteq hF$. Thus the weighted sum is exactly
\begin{equation}\label{eq:wt-representation}
        \sum_{P\in\mathcal P}\mathbb E_{\gamma,g,h,z}
             \frac{\mathbf 1_{\{Y\subseteq hF\}}}{\rho_F}
             \langle u_{\gamma zh^{-1}Y},U_\gamma B_P\rangle.
\end{equation}

Apply Cauchy--Schwarz with the displayed weight. In the first squared factor extend the sum to all prefixes and substitute $Q=\gamma zh^{-1}gP$. This bounds the factor by
\[
        \sum_{Q\in\Omega_i}\frac{\Pr_{\gamma,z}(Q\subseteq\gamma zF)}{\rho_F}
                  \|u_Q\|^2.
\]
Applying \Cref{lem:wt-containment} to $\gamma^{-1}$ for fixed $z$ and then averaging over $z$ shows that the coefficient differs from one in $L^2(Q)$ by at most $n^{-0.019k}$. Exclude the output prefixes for which the coefficient exceeds two. Their fraction is at most $n^{-0.01k}$. For now take $u$ to vanish on the excluded rows, so the first squared factor is at most two.

\textbf{The second factor.}
The second squared factor is
\[
        \sum_{P\in\mathcal P}\frac{\mathbb E_{g,h,z}\|B_P\|^2}{\rho_F}
        =\sum_{P\in\mathcal P}\langle v_P,M_Pv_P\rangle.
\]
To identify $M_P$, take $c,c'$ conditionally independent and uniform in $\mathcal C_{h,z}$ and set
\[
        H=h(F_c\cap F_{c'}),\qquad w=h(c')^{-1}ch^{-1}.
\]
Then $w$ fixes $H$ pointwise. Expanding the square gives
\begin{equation}\label{eq:wt-operator}
        M_P=\mathbb E_{h,z,c,c'}
          \frac{\rho_F}{\rho_{F_c}\rho_{F_{c'}}}
          \mathbb E_g\bigl[\mathbf 1_{\{gP\subseteq H\}}U_{g^{-1}wg}\bigr].
\end{equation}
Indeed, on the indicated event both relabellings in the inner product send $P$ to the same prefix, and taking their quotient cancels $z$. The operator in brackets acts on suffixes outside $P$ and is defined to be zero when the event fails.

Let $\widetilde M_P$ be obtained by replacing $g$ in \eqref{eq:wt-operator} by a uniform permutation, leaving the other distributions unchanged. We show that
\begin{equation}\label{eq:wt-comparison}
        \|M_P-\widetilde M_P\|\le n^{-0.005k}
\end{equation}
except for a further fraction at most $n^{-0.01k}$ of the input prefixes. Fix $h,z,c,c'$ and consider an entry from $X$ to $X'$ in the inner expectation. Let $Z$ list the distinct labels of $(X,X')$ once each. The equality $wgX=gX'$ is determined by $gZ$, which prescribes at most $2s$ images. For each prescription, \Cref{lem:wt-containment} bounds the difference of the conditional probabilities of $gP\subseteq H$ by $n^{-0.02k}$ in $L^2$ over prefixes outside $Z$. The uniform comparison probability uses the set $H$ with the prescribed output labels removed. Averaging over the prescriptions and using precision to compare the distributions of $gZ$ costs at most $n^{-0.02k}+n^{-100k}$ in this norm.

Extend each entry by zero on prefixes meeting $Z$. Its $L^2$ error over all prefixes can only decrease. The multiplier in \eqref{eq:wt-operator} is at most $n^{0.00002k}$. Averaging over $h,z,c,c'$ and summing the squared errors over at most $n^{2s}$ entries gives
\[
        \left(\mathbb E_P\|M_P-\widetilde M_P\|_{\mathrm F}^2\right)^{1/2}
        \le 2n^{s+0.00002k-0.02k}\le n^{-0.019k}.
\]
This proves \eqref{eq:wt-comparison} by Markov's inequality. We now take $\mathcal P$ to consist of all inputs satisfying both \eqref{eq:wt-good-weight} and \eqref{eq:wt-comparison}.

\textbf{The cost of conditioning on the fibre.}
Under uniform $g$ the event $gP\subseteq H$ has probability $\rho_H$. Given any image $gP\subseteq H$, the remaining bijection is uniform between the complements. Thus the conditional action of $g^{-1}wg$ there is a uniform conjugate of the restriction of $w$ to the complement of $gP$. If $|\Fix(w)|\le n^{1-b}$, the conditional average on harmonic suffixes has norm at most $n^{-bs/30}$ by \Cref{lem:conjugacy-precise}, since $n-i=n-o(n)$, $s\ge L^2$ and $bL\to\infty$. In all cases the norm is at most one. The coefficient including the probability of containment satisfies
\[
        \frac{\rho_F\rho_H}{\rho_{F_c}\rho_{F_{c'}}}
        \le 2\left(\frac{|F_c\cap F_{c'}|\,|F|}{|F_c|\,|F_{c'}|}\right)^i
        \le 2n^{ai}.
\]
The first inequality uses $i^2/\min_c |F_c|=o(1)$ in the denominator, and the second uses $p_c,p_{c'}\ge n^{-a}$. Outside \eqref{eq:wt-intersection} the upper bound improves to $2n^{\varepsilon i}$.

We need probabilities for pairs sampled in the same fibre. Fix $h$ and let $\mathcal R\subseteq\mathcal A\times\mathcal A$ have relative size $m$. Put $t_z=|\mathcal C_{h,z}|$ and $r_z=|\mathcal R\cap(\mathcal C_{h,z}\times\mathcal C_{h,z})|$. Since $\Pr(z\mid h)=t_z/(|B_V|\,|\mathcal A|)$, we have
\[
        \Pr\bigl((c,c')\in\mathcal R\mid h\bigr)
        =\frac{1}{|B_V|\,|\mathcal A|}\sum_{z:t_z>0}\frac{r_z}{t_z}
        \le\frac{\sqrt{|B_{V+11W}|\sum_z r_z}}{|B_V|\,|\mathcal A|}
        \le\sqrt{Km}.
\]
Indeed $r_z\le t_z^2$, and each pair occurs in at most $|B_V|$ fibres, since $zch^{-1}\in B_V$ already restricts $z$ to this many choices. Both \eqref{eq:wt-intersection} and $|\Fix(w)|>n^{1-b}$ have relative size at most $n^{-aT}$ in $\mathcal A\times\mathcal A$. By \eqref{eq:wt-volume} each therefore has probability at most $n^{-3aT/8}$ under the conditional sampling.

For $P\in\mathcal P$, harmonicity of $v_P$ and \eqref{eq:wt-comparison} now give
\begin{align*}
        \langle v_P,M_Pv_P\rangle
          &\le \bigl(n^{-0.005k}+4n^{ai-3aT/8}
                       +2n^{\varepsilon i-bs/30}\bigr)\|v_P\|^2\\
          &\le n^{-10^{-8}bk}\|v_P\|^2 .
\end{align*}
Here $i\le0.01T$, $aT>k/8$, $\varepsilon i\le10^{-12}bk$ and $s\ge0.99\cdot10^{-6}k$. Summing over $P$, taking square roots in the two factors of \eqref{eq:wt-representation} and including the error of inserting $\ell$ bounds the original bilinear form on the retained rows by
\[
        \sqrt{2}\,n^{-10^{-8}bk/2}+n^{-0.005k}\le n^{-10^{-9}bk}.
\]

\textbf{Restoring the excluded rows.}
For arbitrary vectors of norm at most one write $u^*(Q)=\|u_Q\|$ and $v^*(P)=\|v_P\|$. Since each suffix map is an isometry between the corresponding complements,
\[
        |\langle u,C_jv\rangle|\le\langle u^*,C_i v^*\rangle.
\]
If one vector is supported on a fraction $p$ of the prefix rows, then Cauchy--Schwarz gives
\[
        \langle u^*,\Pi_i v^*\rangle
        =\frac{\|u^*\|_1\|v^*\|_1}{(n)_i}\le\sqrt p.
\]
The remainder is at most $\lambda_i$. Apply this first to the excluded inputs and then to the excluded outputs with the input restricted to the retained rows. In both applications $p\le 2n^{-0.01k}$. The retained suffix rows of the harmonic input have not changed. Hence, by \Cref{lem:harmonic-lift},
\[
        \lambda_j\le\max\{\lambda_{j-1},\,2\lambda_{j-s}+2n^{-10^{-9}bk}\}
        \qquad(k<j\le J).
\]
For $1\le j\le k$ we have $\lambda_j\le n^{-100k}$, by precision of $g$ and independence of the other factors, which act by contractions preserving constants.

Set $m=\ceil{(J-k)/s}$. On each successive block of $s$ degrees the running maximum of the $\lambda_j$ is at most twice the preceding maximum plus $2n^{-10^{-9}bk}$, by induction within the block. Thus
\[
        \lambda_J\le 2^m n^{-100k}+2(2^m-1)n^{-10^{-9}bk}
                     \le n^{-10^{-10}bk},
\]
since $m=O(r)$, $r\le L^{1/16}$, $k\ge L^4$ and $bL>L^{1/4}$. Taking $\ceil{10^{13}r/b}$ independent copies of $\gamma dg$ gives absolute entry error at most $n^{-1000rk}$. As $(n)_J\le n^J$, the resulting law is precise at $J$. Each copy has length at most $V+2W$, as required.

\textbf{Choosing the radius.}
Start with $V=W$. Whenever \eqref{eq:wt-volume} fails, increase $V$ by $11W$, keeping $T=\log_n|B_W|$ fixed. Each increase adds more than $aT/4$ to $\log_n|B_V|$. Within $\ceil{4/a^2}$ increases either this exponent reaches $T/a$ or \eqref{eq:wt-volume} holds with $V=O(W/a^2)$. In the first case take $W'=V$. In the second the law just constructed has radius $W'=O(Wr/(a^2b))$. In either case $\log(W'/W)=O(\log(1/a))$.
\end{proof}

\subsection{Selection of a family of fixed sets}

\begin{proof}[Proof of \Cref{prop:many-fixed}]
Start with $k=D$ and $W=\max\{R,\ceil{20L}U\}$. By \Cref{sec:precision} we have a law precise at $k$ in $B_W$. At the beginning of each step, if $T=T(W)$ or $k$ is at least $n^{0.0001}$, use \eqref{eq:precision-volume} and \Cref{cor:polynomial-criterion} to finish. If $B_{30W}$ contains a word of small support, use \Cref{prop:small-support}. If $|B_{30W}|>n^{(1+10^{-26})T}$, replace $W$ by $30W$, retaining the law. This increases $\log T$ by at least $\log(1+10^{-26})$.

It remains to consider a slow step. Suppose first that $T/k>L^{1/3}$. Symmetrizing the precise law gives a symmetric law accurate at $k$ in $B_{2W}$. Since $B_{4W}$ contains no word of small support and
\[
        k<\floor{L^{1/3}k/2}\le\min\{Lk,(1-10^{-12})T,n^{0.001}\},
\]
\Cref{prop:block-extension} gives accuracy at $\floor{L^{1/3}k/2}$ at radius $WL^{O(1)}$. Taking $\ceil{20L}$ independent steps restores precision at this degree. The logarithm of the radius multiplier is $O(\log L)$ and the increase in $\log k$ is at least $(\log L)/4$ for large $n$.

Suppose now that $T/k\le L^{1/3}$. By \Cref{lem:many-conjugates}, the set
\[
        \mathcal B_0=\{vw_0v^{-1}:v\in B_{2W}\}\subseteq B_{5W}
\]
has size at least $n^{T/(2q)}$, with $q=10^5$. We construct nested subsets of $\mathcal B_0$ by repeatedly changing the permutation with which we compare their members.

Put $a_0=\tau$, $a_{j+1}=a_j^{3/2}$ and $c_0=\id$. At stage $j$ every member of $\mathcal B_j$ agrees with $c_j$ on at least $n^{1-a_j}$ points. This holds initially by the hypothesis on $w_0$. If some $c_{j+1}\in\mathcal B_j$ agrees on more than $n^{1-a_{j+1}}$ points with each member of a proportion greater than $n^{-a_j^{1/4}T}$ of $\mathcal B_j$, retain exactly these partners as $\mathcal B_{j+1}$. Otherwise stop. Throughout the selection,
\[
        \mathcal D_j=c_j^{-1}\mathcal B_j\subseteq B_{10W},\qquad
        |\mathcal D_j|\ge n^{T/(2q)-T\sum_{u<j}a_u^{1/4}}\ge n^{T/(3q)}.
\]
Indeed $a_{u+1}^{1/4}/a_u^{1/4}=a_u^{1/8}\le10^{-20}$, so $\sum_{u\ge0}a_u^{1/4}<1/(6q)$. The radius does not increase during the selection, since each new centre is in $\mathcal B_0$.

If $a_j\le k/(8T)$, then $\mathcal D_j\subseteq\mathcal F_{a_j}$, contrary to \Cref{lem:fixed-incidences} since $1/(3q)>10^{-6}$. As $a_j\to0$, we must therefore stop at some $j$ with
\[
        a=a_j>k/(8T)\ge 1/(8L^{1/3})>L^{-1/2}.
\]
Left multiplication preserves all agreements between members of the family. Hence the stopping condition and the choice of the centre give precisely \eqref{eq:wt-family} for $\mathcal D_j$. By \Cref{lem:weighted-jump}, at logarithmic radius cost $O(\log(1/a))$ we can multiply $T$ by at least $1/a$ or replace $k$ by $\floor{a^{-1/8}k}$ and obtain precision there. In the first case we keep the old law. In the second, the increase in $\log k$ is at least $\tfrac18\log(1/a)-\log 2$.

Thus every update increases \eqref{eq:potential} by at least an absolute positive constant, and the logarithm of its radius multiplier is bounded by an absolute constant times this increase. Since \eqref{eq:potential} is at most $2L$, the updates terminate at total logarithmic cost $O(L)$. The initial enlargement and either stopping rule also cost $O(L)$. This proves \Cref{prop:many-fixed}.
\end{proof}

\section{A product bound from a tree of prescribed images}\label{sec:tree}

We next prove a product bound that will allow us to estimate the number of short words commuting with a given permutation. The two outer factors of the product commute with the permutation, and the middle factor has many fixed points. We insert two independent random permutations between the factors. Each fixed point of the middle factor then gives a pair consisting of an input and its image under the product. We shall use a tree of such pairs to bound the probability that a second choice of the factors gives the same product.

In this section put $L=\log n$, $s=\ceil{4L}$ and $K=10^{18}$. For $h\in S_n$, let $\ell(x)$ be the length of the cycle of $h$ containing $x$, and write
\[
        d_j=|\{x\in[n]:\ell(x)=j\}|.
\]
Thus $d_j$ counts all points on cycles of length $j$. Choose a positive integer $t$ satisfying
\begin{equation}\label{eq:tree-threshold}
        \sum_{j:d_j>t}d_j\le10^{-3}n,\qquad
        \sum_{j:d_j\ge t}d_j\ge10^{-3}n.
\end{equation}
For instance, take the largest integer satisfying the second inequality. Since $d_j>0$ implies $j\le d_j$, there are at most $t$ indices with $0<d_j\le t$. The first inequality therefore gives $t^2\ge0.999n$.

\begin{lem}\label{lem:tree-product}
Suppose that $n$ is sufficiently large, $h\in S_n$ and $t$ satisfies \eqref{eq:tree-threshold} with $Kt\le n$. Let $A,B$ be nonempty subsets of $S_n$. Suppose every member of $A$ commutes with $h$, any two distinct members of $A$ agree on fewer than $0.49n$ points, and each member of $B$ fixes at least $Kt$ points.

Let $\mu$ be a probability law on $S_n$. Suppose that for $1\le k\le 2s$ and $X,Y\in\Omega_k$ we have
\begin{equation}\label{eq:tree-relative}
        \frac{1}{2(n)_k}\le\Pr_{g\sim\mu}(gX=Y)\le\frac{3}{2(n)_k},
\end{equation}
and that for $k=1,2$ we also have
\begin{equation}\label{eq:tree-absolute}
        \left|\Pr_{g\sim\mu}(gX=Y)-\frac1{(n)_k}\right|\le n^{-10}.
\end{equation}
Then there exist $g_1,g_2\in\supp(\mu)$ such that
\begin{equation}\label{eq:tree-product}
        |Ag_2Bg_1A|\ge\tfrac12|A|^2|B|.
\end{equation}
\end{lem}

In particular we may take any law accurate at $D=\ceil{L^4}$. Indeed, taking marginals gives absolute error at most $\e^{-10D}=o(n^{-2s})$ for each prescribed image of a tuple of length at most $2s$.

\begin{proof}
\textbf{Intervals on the cycles of $h$.}
Put $m=\floor{10^{-4}n/t}$. The assumption $Kt\le n$ gives
\[
        \tfrac12\,10^{-4}n/t\le m\le10^{-4}n/t.
\]
Let $D_0$ consist of all points in classes with $d_j>t$ and all points on cycles shorter than $m$. The short cycles in classes of size at most $t$ account for at most $mt$ points, so
\[
        |D_0|\le10^{-3}n+mt\le0.0011n.
\]
Divide each remaining cycle into consecutive intervals of length $m$, appending any remaining points to the last complete interval. Write $\mathcal I$ for the resulting family. Each interval has between $m$ and $2m-1$ points and $|\mathcal I|\le n/m\le2\cdot10^4t$.

A permutation $a$ commuting with $h$ preserves $\ell$, and its value at any one point of an interval determines its restriction to that interval. Indeed $a(h^i x)=h^i(ax)$ for every integer $i$. The same holds for $a^{-1}$. Also, the set on which two permutations commuting with $h$ agree is a union of cycles of $h$.

\textbf{The graph of a representation.}
For each $b\in B$, choose a set $F_b\subseteq\Fix(b)$ of size $f=Kt$. Now draw $g_1,g_2$ independently with law $\mu$. For $a,c\in A$ and $b\in B$ write $P=cg_2bg_1a$. Mark the $f$ pairs
\[
        x_z=a^{-1}g_1^{-1}z,\qquad y_z=cg_2z=Px_z
        \qquad(z\in F_b).
\]
The inputs are distinct, as are the outputs. Form a bipartite multigraph on two copies of $\mathcal I$. Each pair with both entries outside $D_0$ gives an edge joining the interval containing $x_z$ on the input side to that containing $y_z$ on the output side. We count two parallel edges as a cycle of length two.

Put $H=\ceil{\log_2(s+1)}$ and $\mathcal P=\mathcal I\cup\{D_0\}$, omitting $D_0$ if it is empty. Call a representation \emph{good} if the following two conditions hold.
\begin{enumerate}
\item On each side the empirical distribution of all $f$ marked points on $\mathcal P$ is within total variation distance $10^{-3}$ of the distribution assigning mass $|I|/n$ to $I\in\mathcal P$.
\item The graph has at most $n^{1/4}$ cycles of length at most $2H+2$.
\end{enumerate}

We show that for every fixed triple $(a,b,c)$ the probability of a good representation is at least $0.99$. On either side, for any choice of at most $2s$ distinct indices $z$, the probability of any event on their marked points is at most $3/2$ times the corresponding probability for a uniform ordered sample without replacement. This follows by summing \eqref{eq:tree-relative}, since any prescription for an inverse permutation is an equivalent forward prescription with the two tuples interchanged. The two sides are independent.

Fix one side. For $I\in\mathcal P$ let $N_I$ count its marked points and put $p_I=|I|/n$. Under uniform sampling without replacement the mean is $fp_I$ and the variance is at most $fp_I$, since the indicators of membership in $I$ for distinct draws have nonpositive covariance. Under $\mu$ we still have
\[
        \mathbb E(N_I-fp_I)^2\le fp_I+O(n^{-6}).
\]
Indeed, by \eqref{eq:tree-absolute} the first moment changes by at most $fn\cdot n^{-10}$ and the second factorial moment by at most $f^2n^2\cdot n^{-10}$. By Cauchy--Schwarz,
\[
        \mathbb E\sum_{I\in\mathcal P}|N_I/f-p_I|
        \le\frac{\sqrt{|\mathcal P|}}{f}
              \left(\sum_{I\in\mathcal P}\mathbb E(N_I-fp_I)^2\right)^{1/2}
        \le(1+o(1))\sqrt{\frac{|\mathcal I|+1}{f}}<10^{-6}.
\]
Here we used $|\mathcal I|\le2\cdot10^4t$ and $f=10^{18}t$. By Markov's inequality the probability of failure of the first condition on either side is less than $0.002$.

For an even $k$ with $2\le k\le2H+2$, list the distinct edge indices of a cycle in cyclic order and specify on which side the first two edges meet. There are at most $2f^k$ choices. On each side $k/2$ disjoint pairs of marked points must lie in common intervals. Under uniform sampling without replacement, exposing one pair at a time gives probability at most $(2m/(n-k))^{k/2}$ on that side. Since $2H+2\le2s$, the expected number of cycles of length $k$ is at most
\[
        2f^k(3/2)^2\left(\frac{2m}{n-k}\right)^k
        \le5\left(\frac{2mf}{n-k}\right)^k.
\]
We have $mf/n\le10^{-4}K$ and $H=O(\log L)$, so the sum over $k$ is $n^{o(1)}$. Markov's inequality bounds the probability of failure of the second condition by $o(1)$. This proves the claimed probability of goodness.

\textbf{Consequences of a second representation.}
Fix a triple $(a,b,c)$. Suppose for the moment that the same product has a distinct good representation
\[
        P=cg_2bg_1a=c'g_2b'g_1a'.
\]
At least one of $a'\ne a$ and $c'\ne c$ holds, since otherwise cancellation gives $b'=b$. Every marked pair $(x,y)$ of the second representation satisfies
\begin{equation}\label{eq:tree-pair}
        y=Px,\qquad g_2g_1a'x=(c')^{-1}y,
\end{equation}
because $g_1a'x$ is fixed by $b'$.

Discard the pairs having either point in $D_0$. If $a'\ne a$, discard those with $a'x=ax$, and if $c'\ne c$, discard those with $(c')^{-1}y=c^{-1}y$. On each side the excluded set is a union of parts of $\mathcal P$ of total uniform mass at most $0.49+0.0011$. Indeed the agreement set is a union of cycles, and two inverse permutations agree on as many points as the original permutations. By the first condition of goodness at least $(1-2\cdot0.4921)f=0.0158f$ pairs remain.

Delete vertices whose degree in the original graph of the second representation exceeds $10K$, together with their incident edges. On one side let $p$ be the fraction of all $f$ marked points in these intervals. There are at most $pf/(10K)$ such intervals, of total uniform mass at most $2mpf/(10Kn)\le0.00002p$. Thus $p\le0.001+0.00002p$ by goodness, giving $p<0.0011$. Next delete all remaining vertices that belonged to a cycle of length at most $2H+2$ in the original graph. As the current maximum degree is at most $10K$, this costs at most $10K(2H+2)n^{1/4}=o(f)$ further edges.

We can thin the remaining pairs so that their set $X$ of inputs satisfies
\begin{equation}\label{eq:tree-disjoint}
\begin{aligned}
        a'X\cap aX&=\varnothing &&\text{if }a'\ne a,\\
        (c')^{-1}PX\cap c^{-1}PX&=\varnothing &&\text{if }c'\ne c.
\end{aligned}
\end{equation}
Indeed, select pairs greedily. A chosen pair precludes at most two other pairs on each side by injectivity, and coincidences within a pair were already excluded. We retain at least
\[
        \tfrac15(0.0158-2\cdot0.0011-o(1))f\ge0.002f
\]
edges. Finally, successively remove vertices of current degree less than $100$. There are at most $4\cdot10^4t$ vertices, so this removes fewer than $4\cdot10^6t$ edges. Since $f=10^{18}t$, we have a nonempty simple bipartite graph of minimum degree at least $100$ with no cycle of length at most $2H+2$.

\textbf{Exposing the two random permutations.}
We now estimate, for fixed $(a,b,c)$, the probability of the existence of the configurations just obtained. We do not condition on goodness or on the existence of a second representation.

We may query either $g_i$ or $g_i^{-1}$, choosing each query as a function of earlier answers. Each answer specifies an arrow of $g_i$. For a fixed deterministic procedure, the event of any given history of queries and answers is exactly the event that the two permutations satisfy their respective lists of arrows. Thus they remain independent conditional on this history. If $k<2s$ distinct arrows of one permutation have been exposed, the conditional probability of any specified answer to a fresh query of that permutation in either direction is at most
\begin{equation}\label{eq:tree-query}
        \frac{3}{n-k}.
\end{equation}
Here a forward query is fresh if its source is new, and an inverse query if its target is new. An inconsistent answer has probability zero. For a consistent extension, divide the upper bound in \eqref{eq:tree-relative} at $k+1$ by the lower bound at $k$, using probability one for the empty list.

\textbf{One outer factor changes.}
Suppose $a'\ne a$ and $c'=c$. Choose an input interval of the remaining graph, a possible restriction of $a'$ to it and ten distinct incident input points $x$. There are at most $n^2(2m)^{10}$ choices, since the image of one specified point determines the restriction. For each of these inputs \eqref{eq:tree-pair} requires
\[
        g_1a'x=bg_1ax.
\]
Expose first the values of $g_1$ at the ten points $ax$. By \eqref{eq:tree-disjoint} the ten points $a'x$ are distinct fresh sources, with their images now prescribed. By \eqref{eq:tree-query} and the union bound the probability of such a configuration is at most
\[
        n^2(2m)^{10}\left(\frac{3}{n-20}\right)^{10}=o(1),
\]
since $m/n\le10^{-4}/t=O(n^{-1/2})$. If $a'=a$ and $c'\ne c$, choose instead an output interval, a restriction of $(c')^{-1}$ and ten distinct incident output points $y$. This time we require
\[
        g_2^{-1}(c')^{-1}y=b^{-1}g_2^{-1}c^{-1}y.
\]
Exposing first the values of $g_2^{-1}$ at the ten points $c^{-1}y$ gives the same bound by the second part of \eqref{eq:tree-disjoint}.

\textbf{Both outer factors change.}
Consider the rooted ordered binary tree with $s$ edges obtained by filling successive levels from left to right. Its height is at most $H$. It embeds in the remaining graph with the root on the input side. Indeed, starting from any input vertex, add one child at a time, avoiding the edge to the parent and any edge to a child already chosen there. There are at least $98$ choices. Meeting any other previously chosen vertex would create a cycle of length at most $2H+1$, since the tree distance between two vertices is at most $2H$. Each embedded edge carries its marked pair $(x,y)$.

We bound the probability of such a tree by specifying how to recover its pairs. Choose the root interval and a restriction of $a'$ to it in at most $n^2$ ways. Order the points of each interval in advance. Process the edges in a fixed order with parents preceding children. On reaching an input vertex we shall know the restriction of $a'$ to its interval, and at an output vertex that of $(c')^{-1}$. At each edge choose an index from $1$ to $2m$ for the point in the parent interval. Reject an index exceeding the length of that interval. The fixed triple and the queries below determine the point at the other end of the edge, its interval and the restriction there. Reject points in $D_0$, repeated vertices, repetitions among inputs or among outputs, and any violation of \eqref{eq:tree-disjoint}. We need only enforce the necessary conditions for a representation.

For an edge from an input to an output, we know $x$ and $a'x$. Evaluate the first representation at $x$ by exposing
\[
        u=g_1ax,\qquad w=g_2bu,\qquad y=cw.
\]
Next expose $u'=g_1a'x$ and $w'=g_2u'$. By \eqref{eq:tree-pair} we need $w'=(c')^{-1}y$, and hence $\ell(w')=\ell(y)$. Since $y\notin D_0$, there are at most $t$ possible answers to the last query. Each admissible answer determines $(c')^{-1}$ on the child interval by commutation with $h$.

For an edge from an output to an input, we know $y$ and $(c')^{-1}y$. Evaluate the inverse of the first representation by exposing
\[
        v=g_2^{-1}c^{-1}y,\qquad u=g_1^{-1}b^{-1}v,\qquad x=a^{-1}u.
\]
Next expose $v'=g_2^{-1}(c')^{-1}y$ and $u'=g_1^{-1}v'$. Now we need $u'=a'x$, so $\ell(u')=\ell(x)$. Again at most $t$ answers are possible, and each determines $a'$ on the child interval.

For any tree arising from a second representation, all the sources $ax,a'x$ of the $g_1$ arrows are distinct by \eqref{eq:tree-disjoint} and injectivity. Likewise all the targets $c^{-1}y,(c')^{-1}y$ of the $g_2$ arrows are distinct. As both maps are bijective, the opposite ends of the arrows of each map are distinct as well. Thus the procedure can reject any query that reuses a previously exposed arrow, including one exposed earlier at the same edge. In particular the last query for each edge is fresh. At most two arrows per permutation are exposed for each edge. Immediately before the last query at most $2s-1$ arrows of the relevant permutation are known, so \eqref{eq:tree-query} bounds the conditional probability of passing the cycle length test by $3t/(n-2s)$.

A root choice, a restriction there and the $s$ indices determine a procedure before $g_1,g_2$ are drawn. For any given answers there is no further choice to make. By multiplying the conditional bounds and summing over these procedures, the probability of a tree as above is at most
\[
        n^2(2m)^s\left(\frac{3t}{n-2s}\right)^s
        =n^2\left(\frac{6mt}{n-2s}\right)^s
        \le n^2(0.001)^s=o(1).
\]
Here we used $mt\le10^{-4}n$ and $s\ge4\log n$.

Thus for each fixed triple the probability that its representation is good and that no distinct good representation gives the same product is at least $0.99-o(1)$, uniformly in the triple. Summing over the triples gives a choice of $g_1,g_2\in\supp(\mu)$ for which at least $\tfrac12|A|^2|B|$ triples have this property. Their products are distinct, proving \eqref{eq:tree-product}.
\end{proof}

\section{Short lists of possible images}\label{sec:lists}

Suppose that the ball grows slowly and that no short nonidentity word fixes as many as $n^{1-\tau}$ points. We shall find a large family of words for which many points have very few possible images. The first step gives a bound in the opposite direction. It limits the number of possible \emph{preimages} of a prescribed tuple within a single class of cycles. We then pass from preimages to images by taking powers of the permutation defining that class.

Recall that $\tau=10^{-160}$ and put $\delta=10^{-180}$. Throughout this section put
\[
        L=\log n,\qquad D=\ceil{L^4},\qquad K=10^{18},\qquad
        \kappa=\frac{\delta}{100},\qquad b=\ceil{\frac{10}{\kappa}},
\]
and set
\begin{equation}\label{eq:list-constants}
        \theta=\frac{\delta}{100(b+1)},\qquad
        \zeta=\frac{\kappa^2\theta}{400},\qquad
        \rho=\frac{\zeta}{8},\qquad
        r=\ceil{\log_2(4/\zeta)},\qquad b_0=Kr+5.
\end{equation}

\begin{lem}\label{lem:short-lists}
Let $S=S^{-1}$ generate a $16$-transitive subgroup of $S_n$, with $n$ sufficiently large. Suppose that $U\ge1$, that $\log_n|B_U|\ge4D$ and that $B_U$ supports a symmetric law accurate at $D$. Write $T=\log_n|B_W|$ and suppose that
\begin{equation}\label{eq:list-hypotheses}
        W\ge U n^{b_0+3},\qquad
        |B_{30W}|\le n^{(1+\rho)T},\qquad
        |\Fix(v)|<n^{1-\tau}\quad(\id\ne v\in B_{30W}).
\end{equation}
There are sets $A\subseteq B_W$ and $E\subseteq[n]$ such that
\[
        |A|\ge n^{0.99T},\qquad |E|\ge n^{0.49},\qquad
        |Ay|\le n^\delta\quad(y\in E),
\]
where $Ay=\{ay:a\in A\}$.
\end{lem}

\subsection{Centralizers of powers}

We prescribe cycles on a set on which we can realize every permutation, as in the arguments of Babai and Seress~\cite[Lemma~1]{bs88} and Helfgott and Seress~\cite[Lemma~3.19]{helf-seress}. We need a single permutation $h_*$ for which all the powers $h_*^a$, $1\le a\le n$, have few short words in their centralizers.

\begin{lem}\label{lem:list-centralizers}
Under the hypotheses of \Cref{lem:short-lists} there exists $h_*\in B_{2U}$ such that
\[
        \id\ne h_*^a\in B_W\quad(1\le a\le n^{b_0}),\qquad
        |B_{8W}\cap C_{S_n}(h_*^a)|\le n^{\zeta T}\quad(1\le a\le n).
\]
Here $C_{S_n}(h)$ is the group of permutations commuting with $h$.
\end{lem}

\begin{proof}
Put $M=\ceil{10b_0 L}$. For any two ordered $D$-tuples $X,Y$, the distributions of their images under the accurate law have total variation distance at most $2\e^{-10D}<1$. Thus there are $u,v\in B_U$ with $uX=vY$, so $v^{-1}u$ sends $X$ to $Y$. Since $M(M+1)/2\le D$ for large $n$, we may prescribe disjoint cycles of lengths $1,\ldots,M$ and fix the remaining entries of such a tuple. The permutation $h_*\in B_{2U}$ so obtained satisfies
\[
        \operatorname{ord}(h_*)\ge \operatorname{lcm}(1,\ldots,M)
        \ge \max_{0\le j\le M}\binom Mj\ge \frac{2^M}{M+1}>n^{b_0}.
\]
Indeed, for each prime $p$, counting multiples of $p^m$ in the three factorials gives the exponent of $p$ in $\binom Mj$ as
\[
        \sum_{m\ge1}\left(\floor{\frac M{p^m}}-\floor{\frac j{p^m}}
                          -\floor{\frac{M-j}{p^m}}\right).
\]
Each summand is zero or one and vanishes for $p^m>M$, so $\binom Mj$ divides the least common multiple. We have $2U n^{b_0}\le W$, proving the first assertion.

Fix $1\le a\le n$ and set $h_0=h_*^a$. We successively choose $h_i=h_*^{a_i}$ with $1\le a_i\le n^{1+Ki}$ for $0\le i\le r$. Suppose that $i<r$. Let $d_j$ be the number of points on cycles of length $j$ of $h_i$, and take a threshold $t_i$ as in \eqref{eq:tree-threshold}, so that
\[
        \sum_{j:d_j>t_i}d_j\le10^{-3}n,\qquad
        \sum_{j:d_j\ge t_i}d_j\ge10^{-3}n.
\]
For each $1\le j\le n$ we have $a_i j\le n^{2+Ki}\le n^{b_0}$. Thus $h_i^j$ is a nonidentity member of $B_W$ and
\[
        d_j\le|\Fix(h_i^j)|<n^{1-\tau}<10^{-4}n/K
\]
for large $n$. There are at least $K$ distinct lengths with $d_j\ge t_i$, so $Kt_i\le n$. Choose $K$ such lengths and raise $h_i$ to their product to obtain $h_{i+1}$. This fixes at least $Kt_i$ points and gives $a_{i+1}\le n^{1+K(i+1)}$.

Write
\[
        C_i=B_{8W}\cap C_{S_n}(h_i)\quad(0\le i\le r),\qquad
        \mathcal B_i=\{v h_{i+1}v^{-1}:v\in B_W\}\quad(0\le i<r).
\]
Each element of $\mathcal B_i$ has at most $|C_{i+1}|$ representatives, since the quotient of two representatives lies in $B_{2W}$ and commutes with $h_{i+1}$. Moreover, distinct members of $C_i$ agree on fewer than $n^{1-\tau}<0.49n$ points, by \eqref{eq:list-hypotheses} applied to their quotient. We may therefore apply \Cref{lem:tree-product} to $h_i$ with $C_i$ at both ends and $\mathcal B_i$ in the middle. The accurate law supplies $g_1,g_2\in B_U$ for which
\[
        \frac{|C_i|^2 n^T}{2|C_{i+1}|}
        \le \frac12|C_i|^2|\mathcal B_i|
        \le |C_i g_2\mathcal B_i g_1 C_i|
        \le |B_{21W}|\le n^{(1+\rho)T}.
\]
The radius bound uses $\mathcal B_i\subseteq B_{3W}$. Hence, with $c_i=\log_n|C_i|$,
\[
        c_i\le \tfrac12(c_{i+1}+\rho T+\log_n2).
\]
Starting from $c_r\le(1+\rho)T$ gives $c_0\le(2^{-r}+\rho)T+\log_n2\le\zeta T$, since $T\ge4D$ and $2^{-r}\le\zeta/4$. The construction of $h_*$ was independent of $a$.
\end{proof}

\subsection{Preimages of an ordered tuple}

For $F\subseteq[n]$ and $X\in\Omega_j$ put
\[
        \mathcal P_F(X)=\{Z\in\Omega_j(F):vZ=X\text{ for some }v\in B_W\}.
\]
Let $F_\ell$ be the set of points on cycles of length $\ell$ of $h_*$ from \Cref{lem:list-centralizers}. We claim that for $F=F_\ell$,
\begin{equation}\label{eq:list-preimages}
        |\mathcal P_F(X)|\le n^{(\zeta+\rho)T}
        \qquad(1\le j\le n,\ X\in\Omega_j).
\end{equation}

Indeed, put $h=h_*^\ell$ and $Q=|B_W X|$. Choose $v_Z\in B_W$ carrying $Z$ to $X$ for every $Z\in\mathcal P_F(X)$. Taking quotients in a largest fibre of $v\mapsto vX$ on $B_W$ gives
\[
        |\mathcal D|\ge n^T/Q,\qquad
        \mathcal D=\{u\in B_{2W}:uX=X\}.
\]
All products $p=uv_Z$, $u\in\mathcal D$, are distinct, since $p^{-1}X=Z$ determines $v_Z$ and hence $u$. Each conjugate $php^{-1}$ lies in $B_{7W}$ and fixes $X$ pointwise, because $F\subseteq\Fix(h)$. Equal conjugates give quotients in $B_{6W}\cap C_{S_n}(h)$, so each conjugate occurs at most $n^{\zeta T}$ times. Multiplying the set of conjugates on the left by one representative in $B_W$ for each image of $X$ gives $Q$ disjoint translates in $B_{8W}$. We obtain
\[
        n^{(1+\rho)T}\ge |B_{8W}|
        \ge Q|\mathcal D|\,|\mathcal P_F(X)|\,n^{-\zeta T}
        \ge n^{(1-\zeta)T}|\mathcal P_F(X)|,
\]
as claimed.

\subsection{Restricting the possible preimages of every point}

The bound \eqref{eq:list-preimages} holds for each fixed tuple of outputs. To restrict the possible preimages we shall query outputs successively. Since each query may depend on all preceding answers, the queries themselves may disclose information about those answers. We control this effect by retaining a random subset of the queries.

\begin{lem}\label{lem:list-thinning}
Suppose $F\subseteq[n]$ satisfies \eqref{eq:list-preimages}. There exists $\mathcal A\subseteq B_W$ such that, on putting $L_y=\mathcal A y$ for $y\in F$, we have
\[
        |\mathcal A|\ge n^{(1-\theta)T},\qquad
        |\{y\in F:x\in L_y\}|\le n^\kappa\quad(x\in[n]).
\]
\end{lem}

\begin{proof}
We use only $0<\kappa,\theta\le1$ and $\zeta+\rho\le\kappa^2\theta/100$. If $\theta T<1$, the case $j=1$ of \eqref{eq:list-preimages} suffices with $\mathcal A=B_W$. Otherwise let $m=\ceil{\theta T/4}$.

Start with $\mathcal D=B_W$. Call $y\in F$ a frequent preimage of $x$ if at least $n^{-3}|\mathcal D|$ members of $\mathcal D$ send $y$ to $x$. Stop if every $x$ has at most $n^\kappa$ frequent preimages. Otherwise choose the least $x$ with more than $n^\kappa$ frequent preimages. For each of the first $\ceil{n^\kappa}$ of these preimages $y$, form a branch on which we replace $\mathcal D$ by $\{v\in\mathcal D:vy=x\}$. Every resulting family is nonempty. The same $x$ cannot be queried again, as its preimage has been fixed.

Suppose that every branch reaches depth $m$. Choose one branch uniformly at each step. Let $X_i$ denote the output queried and $Y_i$ the preimage chosen at step $i$. Then $X_i$ is determined by $Y_{<i}=(Y_1,\ldots,Y_{i-1})$. By the entropy chain rule from \Cref{sec:recovery},
\[
        H(Y_1,\ldots,Y_m)=\sum_{i=1}^m H(Y_i\mid Y_{<i})
        =m\log\ceil{n^\kappa}\ge\kappa mL.
\]
All the pairs $(X_i,Y_i)$ on a path are realized by one permutation in its final family. In particular the $Y_i$ are distinct. For each fixed subset $I\subseteq[m]$, write $Y_I$ and $X_I$ for the corresponding subsequences in increasing order. The support bound for entropy and \eqref{eq:list-preimages} give
\begin{equation}\label{eq:list-entropy}
        H(Y_I\mid X_I)\le(\zeta+\rho)TL.
\end{equation}

For $1\le i\le m$ put
\[
        d_i(I)=H(Y_i\mid Y_{<i})-H(Y_i\mid Y_{<i},X_I).
\]
By expanding the joint conditional entropy of $Y_i,X_I$ in both orders we have
\[
        d_i(I)=H(X_I\mid Y_{<i})-H(X_I\mid Y_1,\ldots,Y_i).
\]
Consequently $\sum_i d_i(I)=H(X_I)$, since the answers determine all the queries. Moreover, $d_i(I)$ depends on $I$ only through $I\cap\{i+1,\ldots,m\}$, as $Y_{<i}$ determines the first $i$ queries.

Now choose $I$ independently of the path, retaining each index independently with probability $p=\kappa/2$. For fixed $I$ the chain rule gives
\[
        H(Y_I\mid X_I)\ge\sum_{i\in I}H(Y_i\mid Y_{<i},X_I).
\]
Here conditioning on additional variables cannot increase the mean entropy, by concavity of $-t\log t$ and averaging the conditional laws. The event $i\in I$ is independent of $d_i(I)$. Taking expectations in the preceding inequality thus gives
\begin{align*}
        \mathbb E_I H(Y_I\mid X_I)
        &\ge pH(Y_1,\ldots,Y_m)-p\,\mathbb E_I H(X_I)\\
        &\ge (p\kappa-p^2)mL
         \ge \kappa^2\theta TL/16,
\end{align*}
where $H(X_I)\le |I|L$. This contradicts \eqref{eq:list-entropy}.

Some branch therefore stops at depth $j<m$, so $j<\theta T/4$. Its final family has size at least $n^{T-3j}$. Discard every member mapping any $y\in F$ to an $x$ for which $y$ is an infrequent preimage. There are at most $n^2$ pairs, so the remaining family $\mathcal A$ has size at least
\[
        (1-1/n)n^{T-3j}\ge n^{(1-\theta)T},
\]
using $\theta T\ge1$. The stopping condition gives the asserted bound on the number of lists containing any $x$.
\end{proof}

\subsection{From preimages to images}

\begin{proof}[Proof of \Cref{lem:short-lists}]
For each length $\ell$ put
\[
        f_\ell=|F_\ell|,\qquad
        \mathcal S_\ell=\bigcup_{q:\,\ell/\gcd(\ell,q)\le n^{2\kappa}} F_q.
\]
We first choose $\ell$ with
\begin{equation}\label{eq:list-class}
        f_\ell\ge n^{1/2-\kappa},\qquad
        |\mathcal S_\ell|\le f_\ell n^{4\kappa}.
\end{equation}
For fixed $q$ every eligible $\ell$ is a divisor of $q$ times a positive integer at most $n^{2\kappa}$. Uniformly for $q\le n$, the number of divisors of $q$ is at most $n^\kappa$ for all large $n$. Indeed, for large primes $p$ and all $e\ge1$ we have $e+1\le 2^e\le p^{\kappa e/2}$. For each of the finitely many smaller primes the ratios $(e+1)/p^{\kappa e/2}$ are bounded. Multiplying gives the bound $O_\kappa(q^{\kappa/2})$. Hence
\[
        \sum_{\ell=1}^n|\mathcal S_\ell|\le n^{1+3\kappa}.
\]
The classes failing the second inequality in \eqref{eq:list-class} have total size at most $n^{1-\kappa}$. There are at most $\sqrt{2n}$ nonempty classes since their distinct lengths sum to at most $n$, so the classes failing the first inequality cover at most $2n^{1-\kappa}$ points. This proves the existence of $\ell$.

Fix such a length and write $F=F_\ell$, $f=|F|$ and $\mathcal S=\mathcal S_\ell$. By \eqref{eq:list-preimages} we may apply \Cref{lem:list-thinning} to $F$. Take the family $\mathcal A$ and lists $L_y$ supplied there.

\textbf{Testing a possible image.}
Fix $c_0,\ldots,c_b\in\mathcal A$. Choose independent exponents $j_1,\ldots,j_b$ uniformly in $\{1,\ldots,n^4\}$ and record the permutations
\[
        z_i=c_0 h_*^{j_i}c_i^{-1}\in B_{3W}\qquad(1\le i\le b),
\]
using \Cref{lem:list-centralizers}. If another tuple $c'_0,\ldots,c'_b\in\mathcal A$ gives the same records with these exponents, then for every $y\in F$,
\[
        z_i^{-1}c'_0y=c'_i h_*^{-j_i}y\in L_{h_*^{-j_i}y}.
\]
Writing $c'_0y=c_0x$, we see that $x$ must satisfy all $b$ conditions
\begin{equation}\label{eq:list-tests}
        c_i h_*^{-j_i}x\in L_{h_*^{-j_i}y}\qquad(1\le i\le b).
\end{equation}

Let $p_i(x,y)$ be the probability of the $i$th condition, with the original tuple fixed. For $x\in F_q$, first suppose that $j_i$ is uniform modulo $\operatorname{lcm}(q,\ell)$. Given $h_*^{-j_i}x$, the residue of $j_i$ modulo $q$ is determined. The point $h_*^{-j_i}y$ is then uniform on $\ell/\gcd(q,\ell)$ possibilities, since the remaining exponents advance by $q$ modulo $\ell$. At most $n^\kappa$ of the corresponding lists contain $c_i h_*^{-j_i}x$. For the actual law of $j_i$, the probabilities of the residue classes differ from uniform by at most $1/n^4$ each, giving total variation error at most $n^{-2}$. It follows that
\[
        p_i(x,y)\le n^\kappa\frac{\gcd(q,\ell)}{\ell}+n^{-2}
                   <2n^{-\kappa}\qquad(x\in F_q\setminus\mathcal S).
\]

\textbf{Counting the possible images.}
For each $y\in F$ put
\[
        R_y=\left\{x\in[n]:\sum_{i=1}^b p_i(x,y)\ge 2b n^{-\kappa}\right\}.
\]
Then $R_y\subseteq\mathcal S$. For each $x$ and $i$ we have $\sum_{y\in F}p_i(x,y)\le n^\kappa$, since for each exponent $h_*^{-j_i}$ permutes $F$ and each label occurs in at most $n^\kappa$ lists. Thus
\begin{equation}\label{eq:list-sum}
        \sum_{y\in F}|R_y|
        \le\frac{b|\mathcal S|n^\kappa}{2b n^{-\kappa}}
        \le f n^{6\kappa}.
\end{equation}
For $x\notin R_y$, independence and the arithmetic--geometric mean inequality give
\[
        \Pr\bigl(\text{all conditions in \eqref{eq:list-tests} hold}\bigr)
        =\prod_{i=1}^b p_i(x,y)\le (2n^{-\kappa})^b.
\]
As $b\kappa\ge10$, summing over at most $n^2$ pairs gives $o(1)$. Hence with probability $1-o(1)$ every competing tuple satisfies $c'_0y\in c_0R_y$ simultaneously for all $y\in F$.

\textbf{Choosing one fibre.}
By averaging, fix the exponents so that at least half the tuples in $\mathcal A^{b+1}$ have the preceding property, where the power denotes the Cartesian product. There are at most $|B_{3W}|^b$ records. One fibre therefore contains at least $|\mathcal A|^{b+1}/(2|B_{3W}|^b)$ such tuples. Choose one of them as the original tuple defining the sets $R_y$. In the whole fibre the first factor determines every other factor by $c_i=z_i^{-1}c_0h_*^{j_i}$. Let $A$ be the family of first factors in this fibre. We have
\[
        |A|\ge\frac{|\mathcal A|^{b+1}}{2|B_{3W}|^b}
        \ge\tfrac12 n^{(1-(b+1)\theta-b\rho)T}\ge n^{0.99T},
\]
since $(b+1)\theta=\delta/100$, $b\rho\le b\theta<\delta/100$ and $n$ is sufficiently large. Also $Ay\subseteq c_0R_y$ for all $y\in F$. In particular $cF\subseteq c_0\mathcal S$ for every $c\in A$ and $\sum_{y\in F}|Ay|\le f n^{6\kappa}$ by \eqref{eq:list-sum}. Taking $E=\{y\in F:|Ay|\le n^{7\kappa}\}$ gives
\[
        |E|\ge(1-n^{-\kappa})f\ge (1-n^{-\kappa})n^{1/2-\kappa}\ge n^{0.49}.
\]
Since $7\kappa<\delta$, this proves the lemma.
\end{proof}

\section{A second moment for a randomly relabelled partial injection}\label{sec:tensor}

We shall compare two permutations on the complement of a prescribed tuple. Their quotient can send some points of the complement into the tuple. We therefore allow a map to be undefined at some points.

For an injection $w$ from a subset of $[N]$ into $[N]$, define an operator on the real functions on $\Omega_s([N])$ by
\[
        U_w e_X=
        \begin{cases}
           e_{wX} & \text{if every entry of $X$ belongs to the domain of $w$},\\
           0 & \text{otherwise}.
        \end{cases}
\]
The nonzero images of the basis vectors are orthonormal in counting measure. Thus $U_w$ is a contraction and $U_w^*=U_{w^{-1}}$, where the inverse is defined on the image of $w$.

\begin{lem}\label{lem:tensor}
Suppose that $N=n-o(n)$, $s\to\infty$, $s\le n^{0.0001}$ and $0<\tau\le1$ with $\tau\log n\to\infty$. Let $w$ be a partial injection on $[N]$ with at most $n^{1-\tau}$ fixed points. If $p$ is uniform on $S_N$, then for all sufficiently large $n$ and every real unit harmonic vector $u$ on $\Omega_s([N])$,
\[
        \mathbb E_p\bigl|\langle u,U_{p^{-1}wp}u\rangle\bigr|^2
        \le n^{-\tau s/1000}.
\]
\end{lem}

\begin{proof}
Put $\mathcal X=\Omega_s([N])$. For a partial injection $v$ write $R_v=U_v\otimes U_v$ on $\mathbb R^{\mathcal X\times\mathcal X}$. Define
\[
        f(X,Y)=u(X)u(Y),\qquad M=\mathbb E_p R_{p^{-1}wp}.
\]
Then $\|f\|=1$ and the mean in the lemma equals $\langle f,Mf\rangle$. The operator $M$ is a contraction and commutes with every $R_g$ for $g\in S_N$. It is also self-adjoint. Indeed, the arrows of $w$ form disjoint directed paths and cycles, allowing isolated vertices and loops. Reversing the order of the vertices on each component conjugates $w$ to $w^{-1}$.

\textbf{The decomposition by coincidences.}
Partition $\mathcal X\times\mathcal X$ according to the set of pairs $(i,j)$ for which $X_i=Y_j$. For a fixed pattern, list the distinct entries of $(X,Y)$ in order of first appearance. This identifies the part with $\Omega_d([N])$ for some $s\le d\le 2s$. Every $R_v$ preserves the space supported on this part, acting there as $U_v$ on $d$-tuples, since a defined image preserves all coincidences.

Put $t=\floor{s/4}$. On each part take the span of functions depending on at most $t$ of the $d$ positions. Let $\mathcal L$ be the direct sum of these spaces and $P$ the orthogonal projection onto $\mathcal L$. Since permutations of the labels preserve $\mathcal L$, the projection $P$ commutes with every $R_g$ for $g\in S_N$.

We also have $M\mathcal L\subseteq\mathcal L$. To see this, take an indicator on one part prescribing distinct values at $r\le t$ positions. Its image under $M$ is invariant under every permutation fixing these $r$ values. Two $d$-tuples lie in the same orbit of this stabilizer precisely when each prescribed value occupies the same position in both tuples or is absent from both. The indicator of any such orbit is a product of $r$ factors, one for each prescribed value $y$. The factor is either $\mathbf 1_{\{Z_i=y\}}$ or
\[
        1-\sum_{i=1}^d\mathbf 1_{\{Z_i=y\}}
\]
according as $y$ occurs at position $i$ of the tuple $Z$ or is absent. Expanding the product proves the assertion. By self-adjointness, $M$ preserves $\mathcal L^\perp$ as well.

\textbf{The operator on $\mathcal L^\perp$.}
Fix a part and let $F$ be a function supported on it, orthogonal to $\mathcal L$ and with $\|F\|_\infty=1$. At an input $Z\in\Omega_d([N])$, the value $(M^*F)(Z)$ is the mean of $F(Z')$ for $Z'=p^{-1}wpZ$, with undefined images contributing zero. We estimate this mean by separating the possible overlaps of $Z$ and $Z'$.

The probability that $Z'$ is defined and shares at least $t/2$ labels with $Z$ is at most
\begin{equation}\label{eq:tens-overlap}
        2^d(2n^{-\tau})^{\ceil{t/4}}
        +\left(\frac{d^2}{N-2d}\right)^{\ceil{t/12}}.
\end{equation}
Indeed, among the arrows of $w$ with both endpoints in $pZ$ there must then be at least $t/4$ loops or at least $t/4$ nonloop arrows. For any specified $\ceil{t/4}$ positions, sampling without replacement bounds the probability that all their images under $p$ are fixed points by $(2n^{-\tau})^{\ceil{t/4}}$. There are at most $2^d$ choices. In the second case we can select $m=\ceil{t/12}$ arrows with pairwise disjoint endpoints, since choosing one arrow removes at most three including itself. There are at most $d^{2m}$ choices of the source and target positions. Expose the images under $p$ of the sources first. The images of all the targets are then prescribed, and the probability of satisfying the prescriptions is at most $(N-2d)^{-m}$.

For a smaller overlap fix the exact pattern of the $a<t/2$ matches between $Z'$ and $Z$, conditioning also on $Z'$ being defined. The other $d-a$ output entries are uniform distinct labels outside $Z$, by invariance under the pointwise stabilizer of $Z$. To compute the conditional mean of $F$, first choose these entries uniformly without replacement from the $N-a$ labels other than the prescribed ones. The probability of avoiding the other $d-a$ labels of $Z$ is at least $1-(d-a)^2/(N-a)\ge1/2$.

Use inclusion--exclusion for this avoidance event. A consistent choice of $r$ further equalities between output positions and labels of $Z$ is a matching. There are at most $d^{2r}$ such choices, each with probability $1/(N-a)_r$. Given these equalities, the tuple is uniform subject to $a+r$ prescriptions. Its mean value of $F$ vanishes if $a+r\le t$, by orthogonality to the indicator of the prescriptions. In every surviving term $r>t/2$, so the absolute conditional mean for the exact pattern is at most
\[
        2\sum_{r>t/2}\left(\frac{d^2}{N-2d}\right)^r .
\]
This bound is uniform in the pattern and hence also bounds the contribution from all smaller overlaps.

For large $n$ we have $t\ge s/5$ and $d^2/(N-2d)\le n^{-0.99}$. The first term of \eqref{eq:tens-overlap} is at most $2^{3s}n^{-\tau s/20}\le n^{-\tau s/30}$ since $\tau\log n\to\infty$. The second term is at most $n^{-0.99s/60}$, and the last geometric sum, including its factor two, is at most $4n^{-0.99s/10}$. Applying these bounds to an eigenvector on each part, scaled to have supremum norm one, gives
\begin{equation}\label{eq:tens-high}
        \bigl\|M|_{\mathcal L^\perp}\bigr\|_{2\to2}\le n^{-\tau s/500}.
\end{equation}

\textbf{The projection of $u\otimes u$ onto $\mathcal L$.}
To estimate $\|Pf\|$ we average the rank-one operator $ff^*$ over all relabellings. Put
\[
        D=\mathbb E_p (R_p f)(R_p f)^*,\qquad Q=\mathbb E_p R_p.
\]
The group average $Q$ is the orthogonal projection onto functions constant on each coincidence pattern, since these parts are precisely the orbits of simultaneous relabelling. With $p,p'$ independent and uniform, the Frobenius norm satisfies
\begin{align*}
        \|D\|_{\mathrm F}^2
        &=\operatorname{tr}(D^2)
          =\mathbb E_{p,p'}|\langle R_p f,R_{p'}f\rangle|^2
          =\mathbb E_p|\langle u,U_pu\rangle|^4\\
        &\le\mathbb E_p|\langle u,U_pu\rangle|^2
          =\langle f,Qf\rangle=\|Qf\|^2.
\end{align*}
Here we used uniformity of $p^{-1}p'$ and $|\langle u,U_pu\rangle|\le1$.

Fix a part with $d$ distinct labels. For each fixed $Y$, the pattern prescribes $2s-d$ positions of $X$ and requires the other $d-s$ positions to avoid $Y$. Sum $u(X)$ over the possible $X$. By inclusion--exclusion this sum equals $(-1)^{d-s}$ times the sum over all bijections of the $d-s$ free positions onto the $d-s$ unused entries of $Y$. Indeed, in each term with a position left unrestricted, summing over that position last gives zero by harmonicity. For each bijection the resulting $X$ is a fixed permutation of the coordinates of $Y$. Thus Cauchy--Schwarz and $\|u\|=1$ bound the absolute sum of $u(X)u(Y)$ over $Y$ by one for that bijection. The absolute sum of $f$ over the whole part is at most $(d-s)!\le s!$.

There are at most $(s+1)^s$ patterns, since each entry of $X$ either matches one of $s$ positions of $Y$ or has no match. A part has size $(N)_d\ge(N)_s$. The squared norm of the constant projection on a part is the square of the sum divided by the size of the part. Hence
\[
        \|D\|_{\mathrm F}^2\le\|Qf\|^2
        \le \frac{(s+1)^s(s!)^2}{(N)_s}.
\]
On each part, prescribing at most $t$ positions gives a spanning family for its contribution to $\mathcal L$ with at most $2^{2s}N^t$ members. As $P$ commutes with $R_p$, we obtain
\begin{align*}
        \|Pf\|^2
        &=\operatorname{tr}(PD)
          \le\sqrt{\operatorname{rank}P}\,\|D\|_{\mathrm F}\\
        &\le (s+1)^s 2^s s!\left(\frac{N^t}{(N)_s}\right)^{1/2}
          \le \bigl(8s^2n^{-3/8}\bigr)^s
          \le n^{-s/3}.
\end{align*}
We used $(N)_s\ge(N/2)^s$, $N\ge n/2$, $t\le s/4$ and $s\le n^{0.0001}$.

Finally $M$ is a contraction on $\mathcal L$, and the two spaces are orthogonal and invariant. By \eqref{eq:tens-high},
\[
        \langle f,Mf\rangle
        \le \|Pf\|^2+n^{-\tau s/500}\|(\id-P)f\|^2
        \le n^{-s/3}+n^{-\tau s/500}\le n^{-\tau s/1000}.
\]
\end{proof}

\section{Extending precision by means of short lists}\label{sec:suffix}

Suppose that a law is precise at $k$. We shall increase the number of coordinates by a fixed proportion at the cost of a constant factor in the radius. To estimate the action on the last few coordinates, we first reveal only part of the image of the prefix. The short lists of \Cref{lem:short-lists} bound the number of possibilities for the rest. A second moment then allows us to work with a uniform relabelling on the complement of the prefix.

Throughout this section, $n$ is sufficiently large, $L=\log n$ and
\[
        \ceil{L^4}\le k\le n^{0.0001},\qquad
        b=\floor{k/4},\qquad s=\floor{k/10^5}.
\]
The parameter $b$ here is local to this section.

\subsection{Conditioning on a set of possible images}

We compare two ways to arrange that the image of a $b$-tuple lies in a random translate of a set $E$. The comparison will allow us to test the images of up to $k-b+4s$ other points, even though together with the $b$ points this can exceed the degree of precision.

\begin{lem}\label{lem:suff-comparison}
Let $\sigma$ be a law on $S_n$ precise at $k$, let $E\subseteq[n]$ have size $e\ge n^{0.49}$, and fix $R\in\Omega_b$. Consider the following two laws of $(g,h)$.
\begin{enumerate}
\item Draw $g\sim\sigma$ and then draw $h$ from $\sigma$ conditional on $gR\subseteq hE$.
\item Draw $h\sim\sigma$ and then draw $g$ uniformly from $S_n$ conditional on $gR\subseteq hE$.
\end{enumerate}
Write $\mathbb E$ and $\mathbb E_{\rm ref}$ for the corresponding expectations. If $B$ is an ordered $m$-tuple of distinct points outside $R$, with $m\le k-b+4s$, then every real function $\psi$ of absolute value at most one satisfies
\[
        \bigl|\mathbb E\psi(h,gB)-\mathbb E_{\rm ref}\psi(h,gB)\bigr|
        \le n^{-0.02k}.
\]
\end{lem}

\begin{proof}
Put $\varepsilon=n^{-100k}$ and $\omega=(e)_b/(n)_b$. For every fixed $g$ the probability
\[
        q(g)=\Pr_{h\sim\sigma}(h^{-1}gR\subseteq E)
\]
lies between $(1-\varepsilon)\omega$ and $(1+\varepsilon)\omega$, by precision of the inverse law. In particular the first conditioning is well defined. Relative to independent samples $g,h\sim\sigma$, the first law has density $\mathbf 1_{\{gR\subseteq hE\}}/q(g)$. Replacing $q(g)$ by $\omega$ in the denominator changes the expectation of $\psi$ by at most $\varepsilon$, as is seen by averaging first over $h$ for each $g$. The second law has density $\mathbf 1_{\{gR\subseteq hE\}}/\omega$ relative to independent $h\sim\sigma$ and uniform $g\in S_n$.

For $Z\in\Omega_m$ and $U\in\Omega_b([n]\setminus Z)$ let
\[
        f(Z,U)=(n)_{m+b}\Pr_{g\sim\sigma}\bigl(g(B,R)=(Z,U)\bigr).
\]
Thus $f$ is the density relative to uniform distinct images. We have $f\le 2n^{4s}$. Indeed, if $m+b>k$, prescribe only the first $k$ images to bound the probability by $(1+\varepsilon)/(n)_k$, and use $m+b-k\le4s$. If $m+b\le k$, the bound follows directly from precision. Put
\[
        F_Z(U)=
        \begin{cases}
           f(Z,U)-1,& U\in\Omega_b([n]\setminus Z),\\
           0,& U\in[n]^b\setminus\Omega_b([n]\setminus Z).
        \end{cases}
\]
In particular $|F_Z|\le 3n^{4s}$.

For fixed $h$ and uniform $g$, the tuple $Z=gB$ is uniform on $\Omega_m$ and then $gR$ is uniform on $\Omega_b([n]\setminus Z)$. Subtracting the two weighted expectations just described and writing
\[
        M_Z(h)=\frac{1}{(e)_b}\sum_{U\in\Omega_b(hE)}F_Z(U),
\]
we obtain
\begin{equation}\label{eq:suff-weighted-test}
        \bigl|\mathbb E\psi(h,gB)-\mathbb E_{\rm ref}\psi(h,gB)\bigr|
        \le \varepsilon+\frac{(n)_b}{(n-m)_b}\mathbb E_{Z,h}|M_Z(h)|,
\end{equation}
where $Z$ is uniform and independent of $h\sim\sigma$. Indeed the coefficient of the sum over $U$ is $1/(\omega(n-m)_b)$. The ratio of falling factorials is at most two, since $mb/n=o(1)$.

\textbf{Conditional means.}
Fix $Z$. Suppose the $b$ entries of $U$ are sampled independently and uniformly from $[n]$. If we prescribe the values of any $a\le b-4s$ entries, then
\begin{equation}\label{eq:suff-small-mean}
        \bigl|\mathbb E[F_Z(U)\mid\text{prescribed entries}]\bigr|
        \le \varepsilon .
\end{equation}
Indeed, repetitions among the prescribed entries or intersections with $Z$ make the mean zero. Otherwise, conditional also on $U\in\Omega_b([n]\setminus Z)$, the remaining entries are a uniform injective completion. The mean of $f(Z,U)$ over these completions is the density of the marginal on $B$ and the $a$ prescribed positions of $R$. This differs from one by at most $\varepsilon$ since $m+a\le k$. The invalid completions contribute zero to the mean of $F_Z$.

\textbf{The second moment.}
Let $R_1,R_2$ be independent uniform elements of $\Omega_b(E)$, independent of $h$. Then
\[
        \mathbb E_{h\sim\sigma} M_Z(h)^2
        =\mathbb E_{R_1,R_2,h} F_Z(hR_1)F_Z(hR_2).
\]
For each pair of tuples this product uses at most $2b\le k$ images under $h$. Hence replacing $h$ by a uniform permutation changes the expectation by at most $9n^{8s}\varepsilon$.

Put $t=|R_1\cap R_2|$ and $a_0=\ceil{b/2}$. The event $t>b/2$ requires at least $a_0$ matches between the tuples. There are at most $b^{2a_0}$ ways to prescribe these matches and each compatible choice has probability $1/(e)_{a_0}$. Thus
\[
        \Pr(t>b/2)\le(2b^2/e)^{a_0}\le n^{-0.23b}.
\]
On this event we bound the absolute product by $9n^{8s}$.

Now fix $R_1,R_2$ with $t\le b/2$. Assign an independent uniform image in $[n]$ to each of their $2b-t$ distinct labels, using the same image in both tuples for each shared label. Denote the resulting tuples by $U_1,U_2$. Conditioning all the assigned images to be distinct gives the law under uniform relabelling. The probability of this conditioning event is at least $1/2$ since $b^2/n=o(1)$.

In the numerator of the conditional expectation of $F_Z(U_1)F_Z(U_2)$ any repetition within a tuple already gives zero. It therefore suffices to exclude coincidences between the images of labels private to the first tuple and those private to the second. Expand the indicator of no such coincidences by inclusion--exclusion. Only matchings of private positions can contribute, since two equalities with a common endpoint force a repetition within one tuple. There are at most $b^{2r}$ matchings of size $r$, each imposing equalities of probability $n^{-r}$.

Given these equalities, fix also the images of the $t$ shared labels and the $r$ matched pairs. The remaining entries in both tuples are still independent and uniform. When $t+r\le b-4s$, \eqref{eq:suff-small-mean} bounds the absolute expectation of the product by $\varepsilon^2$. Otherwise $r>b/2-4s$, and we use the bound $9n^{8s}$. Including the factor of two for conditioning on distinct images yields
\begin{align*}
        \mathbb E_{h\sim\sigma}M_Z(h)^2
        &\le 9n^{8s}\varepsilon+9n^{8s-0.23b}
               +2\varepsilon^2\sum_{r\ge0}(b^2/n)^r\\
        &\qquad{}+18n^{8s}\sum_{r>b/2-4s}(b^2/n)^r
         \le n^{-0.05k}.
\end{align*}
For the last inequality, $b^2/n\le n^{-0.9998}$, $b\ge k/4-1$ and $s\le10^{-5}k$. The estimate is uniform in $Z$. Cauchy--Schwarz now gives $\mathbb E_{Z,h}|M_Z(h)|\le n^{-0.025k}$, so \eqref{eq:suff-weighted-test} proves the assertion.
\end{proof}

\subsection{The gain in the number of coordinates}

\begin{lem}\label{lem:precision-increment}
Let $S=S^{-1}$ generate a $16$-transitive group on $[n]$. Put $D=\ceil{L^4}$ and suppose $T(U)\ge4D$ and $B_U$ supports a symmetric law accurate at $D$. With the constants of \Cref{lem:short-lists}, suppose that
\[
        W\ge U n^{b_0+3},\qquad T=T(W)=\log_n|B_W|,\qquad
        |B_{30W}|\le n^{(1+\rho)T}
\]
and that every nonidentity member of $B_{30W}$ fixes fewer than $n^{1-\tau}$ points. If $B_W$ supports a law $\sigma$ precise at $k$, where $D\le k\le n^{0.0001}$, then $B_{CW}$ supports a law precise at $k+\floor{k/10^5}$ for an absolute constant $C$.
\end{lem}

\begin{proof}
By \Cref{lem:short-lists} we can choose $\mathcal A\subseteq B_W$ and $E\subseteq[n]$ with
\[
        |\mathcal A|\ge n^{0.99T},\qquad |E|\ge n^{0.49},\qquad
        |\mathcal A y|\le n^\delta\quad(y\in E).
\]
We first show that $T\ge10k$. For a fixed $k$-tuple in $E$ there are at most $n^{\delta k}$ possible images under $\mathcal A$. Thus at least $n^{0.99T-\delta k}$ members have the same image. Precision at $k$ implies that $B_W$ sends this common image to every member of $\Omega_k$. Left multiplication by one representative for each of these images gives disjoint translates in $B_{2W}$, so
\[
        (n)_k n^{0.99T-\delta k}\le |B_{2W}|\le n^{(1+\rho)T}.
\]
It follows that $(0.01+\rho)T\ge (1-\delta)k-o(1)$, since $\log_n(n)_k=k-o(1)$. This gives the claim.

The word we shall iterate is $dg$, where $d$ is uniform on $B_W$ and $g\sim\sigma$ independently. We use this same law at every degree $k<j\le k+s$. For such a $j$ put $i=j-s\le k$ and fix a prefix $P=(P_0,R)\in\Omega_i$ with $R$ of length $b$. Let $u$ be a real harmonic vector of norm one on $\Omega_s([n]\setminus P)$ in counting measure. Extend it by zero to $\Omega_s$.

\textbf{Revealing part of the prefix.}
Given $g$, draw $h$ from $\sigma$ conditional on $gR\subseteq hE$, independently of $d$. Take $a$ uniform on $\mathcal A$ independently of these variables. Put
\[
        c=hah^{-1},\qquad z=dc^{-1},\qquad
        \mathcal O=(g,h,z,d(gP_0)).
\]
Conditional on $\mathcal O$, the permutation $d$ is uniform on the set
\[
        \mathcal D
        =\{d'\in B_W:d'(gP_0)=d(gP_0),\ z^{-1}d'\in h\mathcal A h^{-1}\}.
\]
Indeed, given $g,h$, all pairs $(d,a)$ are equiprobable, and each eligible $d'$ has the unique partner $h^{-1}z^{-1}d'h$. Apart from the recorded $h,z,d(gP_0)$ the definition of $\mathcal D$ uses only $gP_0$. The remaining output $Y=dgR=zc(gR)$ has at most $n^{\delta b}$ possible values given $\mathcal O$, since $h^{-1}gR\subseteq E$.

Take a conditionally independent copy $d'$ of $d$ given $\mathcal O$ and write
\[
        Y'=d'gR,\qquad p_y=\Pr(Y=y\mid\mathcal O),\qquad
        V=U_{dg}u,\qquad V'=U_{d'g}u.
\]
Since $\mathcal O,Y$ determine $dgP$, Jensen's inequality for conditional expectations and Cauchy--Schwarz give
\begin{align}
        \mathbb E\bigl\|\mathbb E[V\mid dgP]\bigr\|^2
        &\le \mathbb E\bigl\|\mathbb E[V\mid\mathcal O,Y]\bigr\|^2
         =\mathbb E\left[\frac{\mathbf 1_{\{Y=Y'\}}}{p_Y}
                           \langle V,V'\rangle\right]\notag\\
        &\le n^{\delta b/2}\bigl(\mathbb E|\langle V,V'\rangle|^2\bigr)^{1/2}.
        \label{eq:suff-reveal}
\end{align}
For the equality, condition on $\mathcal O$ and sum over $y$ with $p_y>0$. Each summand is $p_y\|\mathbb E[V\mid\mathcal O,Y=y]\|^2$. The conditional second moment of the multiplier $\mathbf 1_{\{Y=Y'\}}/p_Y$ is $\sum_{y:p_y>0}p_y^2/p_y^2\le n^{\delta b}$. The last expression in \eqref{eq:suff-reveal} no longer requires the equality $dgR=d'gR$.

\textbf{Comparison with a uniform relabelling.}
In the reference experiment use the second law of $(g,h)$ in \Cref{lem:suff-comparison}, with all other conditional laws unchanged. We claim that
\begin{equation}\label{eq:suff-reference}
        \left|\mathbb E|\langle V,V'\rangle|^2-
               \mathbb E_{\rm ref}|\langle V,V'\rangle|^2\right|
        \le n^{-0.01k}.
\end{equation}
Expand the square using four tuples $X_1,\ldots,X_4\in\Omega_s([n]\setminus P)$. The term with coefficient $\prod_{\ell=1}^4 u(X_\ell)$ tests the two equalities
\[
        dgX_1=d'gX_2,\qquad dgX_3=d'gX_4.
\]
List the distinct entries of the four tuples once each in a tuple $Q$, and put $B=(P_0,Q)$. It is disjoint from $R$ and has length at most $i-b+4s\le k-b+4s$. Averaging the test over $d,a,d'$ conditional on $g,h$ gives a function of $h,gB$ with values in $[0,1]$. Indeed $gP_0$ suffices for sampling $d'$ once $h,d,a$ are known, and $gQ$ then suffices for the test. By \Cref{lem:suff-comparison} each expectation changes by at most $n^{-0.02k}$. The sum of the absolute coefficients is $\|u\|_1^4\le n^{2s}\|u\|^4=n^{2s}$, which proves \eqref{eq:suff-reference}.

\textbf{A partial injection on the complement.}
In the reference experiment, condition on $h,gP,d,a,d'$. The restriction of $g$ outside $P$ remains a uniform bijection onto the complement of $gP$. Indeed the condition $gR\subseteq hE$ is determined by $h,gP$, and the subsequent sampling uses no further values of $g$. Set $w=(d')^{-1}d$. This permutation fixes $gP_0$ pointwise, but it may move entries of $gR$. Keep only arrows of $w$ with both endpoints outside $gP$. The resulting partial injection on $[n]\setminus gP$ is undefined at no more than $b$ points, since every arrow from outside $gP$ into $gP$ ends in $gR$.

Identify the complements of $P$ and of $gP$ with $[N]$, $N=n-i$, by fixed bijections depending only on the two prefixes. Denote the partial injection in these coordinates by $w_*$ and the uniform bijection induced by $g$ by $p$. Relabelling $u$ on its own complement in the same way, we have
\[
        \langle V,V'\rangle=\langle u,U_{p^{-1}w_*p}u\rangle .
\]
Indeed, in $\langle U_{d'g}u,U_{dg}u\rangle$ an arrow of $w$ taking any suffix entry into $gP$ contributes zero by the extension of $u$. If $d'\ne d$, the element $w\in B_{2W}$ fixes fewer than $n^{1-\tau}$ points, and the same bound holds for $w_*$. Since $N=n-o(n)$, \Cref{lem:tensor} bounds the conditional second moment by $n^{-\tau s/1000}$ in this case.

To control $d'=d$, fix $g,h$ in the reference experiment. The pair $(d,a)$ is uniform on $B_W\times\mathcal A$. The map
\[
        (d,a)\longmapsto (z,d(gP_0))
\]
takes at most $|B_{5W}|n^{i-b}$ values, since $h,a,d\in B_W$. In a fibre of size $m$ the probability of $d'=d$ is $1/m$, as $z,d,h$ determine $a$. Summing over the fibres gives
\[
        \Pr_{\rm ref}(d'=d\mid g,h)
        \le \frac{|B_{5W}|n^{i-b}}{|B_W|\,|\mathcal A|}
        \le n^{(-0.99+\rho)T+k}
        \le n^{-0.8T},
\]
using $T\ge10k$. Thus \eqref{eq:suff-reveal} and \eqref{eq:suff-reference} give
\begin{equation}\label{eq:suff-contraction}
        \mathbb E\bigl\|\mathbb E[U_{dg}u\mid dgP]\bigr\|^2
        \le n^{\delta b/2}
           \left(n^{-0.01k}+n^{-0.8T}+n^{-\tau s/1000}\right)^{1/2}
        \le n^{-\tau s/4000}.
\end{equation}
Here $s\ge k/(2\cdot10^5)$, $b\le k/4$, $\delta=10^{-180}$ and $\tau=10^{-160}$.

\textbf{A single law for all inputs.}
Write $C_j$ for the transition matrix of $dg$ on $\Omega_j$. For $C_i(Q,P)>0$, let $A_{Q,P}$ be the mean suffix operator conditional on $dgP=Q$, mapping tuples outside $P$ to tuples outside $Q$. For zero entries put $A_{Q,P}=0$. If $v$ is harmonic on $\Omega_j$, each row $v_P$ obtained by fixing its prefix is harmonic on the corresponding complement. By Jensen's inequality, since the row sums of $C_i$ are one,
\begin{align*}
        \|C_jv\|^2
        &=\sum_Q\left\|\sum_P C_i(Q,P) A_{Q,P}v_P\right\|^2\\
        &\le\sum_{P,Q}C_i(Q,P)\|A_{Q,P}v_P\|^2
         \le n^{-\tau s/4000}\sum_P\|v_P\|^2.
\end{align*}
The last step is \eqref{eq:suff-contraction} applied separately to each nonzero row after normalization.

At degree $k$ the norm of $C_k-\Pi_k$ is at most $n^{-100k}$, since $\sigma$ is precise and multiplication by the independent $d$ is a contraction preserving constants. The preceding estimate holds for every $k<j\le k+s$, so \Cref{lem:harmonic-lift} gives
\[
        \|C_{k+s}-\Pi_{k+s}\|\le n^{-\tau s/8000}.
\]
Take $m=\ceil{10^6(k+s)/(\tau s)}$ independent copies of $dg$ in succession. Since $C_{k+s}^m-\Pi_{k+s}=(C_{k+s}-\Pi_{k+s})^m$, every entry differs from $1/(n)_{k+s}$ by at most $n^{-125(k+s)}$. Multiplication by $(n)_{k+s}\le n^{k+s}$ gives the required relative precision. The product belongs to $B_{2mW}$, and $m$ is bounded by an absolute constant since $k/s\le 2\cdot10^5$.
\end{proof}

\section{Iteration and induction on the degree}\label{sec:iteration}

\subsection{From precision on tuples to a polynomial radius}

\begin{proof}[Proof of \Cref{prop:precision}]
Keep the original symmetric law accurate at $D=\ceil{L^4}$ in $B_U$. Take $\rho$ and $b_0$ from \eqref{eq:list-constants}, and start with
\[
        k=D,\qquad W=\ceil{U n^{b_0+3}}.
\]
We have $T(W)\ge4D$ and $W\ge \ceil{20L}U$, so $B_W$ supports a law precise at $k$. We maintain this property and write $T=T(W)$ at each step.

If $\max\{k,T\}\ge n^{0.0001}$, the argument following \eqref{eq:precision-volume} gives $A_n\subseteq B_{Wn^{O(1)}}$. If a nonidentity member of $B_{30W}$ fixes at least $n^{1-\tau}$ points, \Cref{prop:many-fixed} with the original $U$ and $R=30W$ gives the same conclusion.

In all other cases we make one of two changes.
\begin{enumerate}
\item If $|B_{30W}|>n^{(1+\rho)T}$, replace $W$ by $30W$ and keep the law at $k$. This increases $\log T$ by at least $\log(1+\rho)$.
\item If $|B_{30W}|\le n^{(1+\rho)T}$, all the hypotheses of \Cref{lem:precision-increment} hold. Increase the radius by at most an absolute factor and replace $k$ by $k+\floor{k/10^5}$, keeping the resulting precise law. This increases $\log k$ by at least $\log(1+1/(2\cdot10^5))$.
\end{enumerate}
Neither parameter decreases. Each update therefore adds at least a fixed positive constant to \eqref{eq:potential}, which is bounded by $2L$. There are $O(L)$ updates, each at bounded logarithmic radius cost. The initial enlargement and the final stopping rule each cost $O(L)$. Thus the final radius is at most $U\exp(O(L))$, as required.
\end{proof}

\subsection{Induction from the initial volume}\label{sec:induction}

Put $L=\log n$, $A=\log L$ and $T_0=4\ceil{L^4}$. We use the constants $\eta=10^{-12}$ and $K$ of \Cref{sec:block-mixing}. We shall increase $T=\log_n|B_W|$ from a large multiple of $L$ to $T_0$. This may require one application of induction on a smaller set. Once $T\ge T_0$, the preceding argument completes the proof at the original degree without any further use of induction.

\begin{prop}\label{prop:volume-to-diameter}
There are absolute constants $H,C>0$ with the following property. Let $n\ge16$, let $S$ generate a $16$-transitive permutation group on $[n]$, and suppose that $R\ge1$ satisfies $\log_n|B_R|\ge HL$. Then
\[
        A_n\subseteq B_{R\exp(CL)}.
\]
\end{prop}

\begin{proof}
Choose $H$ sufficiently large in terms of $K$, the constant $H_0(K)$ in \Cref{prop:initial-mixing} and the constants in \Cref{lem:extra-coordinate,lem:centralizers}. In particular $0.9999H$ must be at least the constant in \Cref{lem:centralizers}. We argue by strong induction on $n$. All the estimates below hold above an absolute threshold for $n$ and require only absolute lower bounds on $H$. Once this threshold is fixed, we may increase $H$ to make the hypothesis impossible below it, since $\log_n|B_R|\le n$.

We increase the radius $W$ from $R$, measuring the cost of each increase by the logarithm of the ratio of the two radii. Throughout, $T=\log_n|B_W|$. If a ball we consider contains a word of small support, \Cref{prop:small-support} finishes the proof at an additional cost of $O(L)$. Thus whenever we consider $B_{2W}$ we may assume that restriction to any $\ceil{0.49n}$ points is injective on $B_W$, giving $T\le\ceil{0.49n}$.

\textbf{Increasing the degree of accuracy.}
By \Cref{prop:initial-mixing,lem:tuple-walk} we may include in $B_W$ a symmetric law accurate at $D_0=\ceil{KL}$ and a law on ordered pairs as in \Cref{lem:fixed-points}, at cost $O(L)$. We retain the pair law and a symmetric accurate law of the largest degree obtained so far. The latter serves for every smaller degree by taking marginals.

At any stage we can obtain accuracy at any desired degree up to
\[
        \min\{\floor{(1-\eta)T},\floor{n^{0.001}}\}.
\]
Keep this value of $T$ fixed while enlarging the ball. Repeatedly apply \Cref{prop:block-extension} to increase the current degree $D$ to $\floor{LD}$, shortening the last increment if necessary. This is permissible since the volume can only increase. Each full increment costs $O(A)$ and multiplies the degree by at least $L/2$. As the degree never decreases and is at most $n$, there are $O(L/A)$ full increments in the whole proof at degree $n$, of total cost $O(L)$. We charge at most $O(A)$ for the last, shorter increment each time we ask for accuracy. A law accurate on $k$ points gives all ordered $k$-tuple images from every input at twice its radius, since the output distributions from any two inputs have intersecting supports.

\textbf{Using the centralizer.}
Fix the current $W,T$, and let $V\ge W$ include any enlargement needed for accuracy. Suppose that at a radius $U=VL^{O(1)}$ we can send each ordered $k$-tuple to every other and have a word fixing exactly $f$ points, where
\begin{equation}\label{eq:centralizer-test}
    \begin{gathered}
        L^{20}\le f\le n^{0.999},\qquad 0.9999T\le k\le f^{1/3},\\
        (T-k)L\le 10^{-8}k\log f.
    \end{gathered}
\end{equation}
If $\log|B_{4U}|>kL+10^{-7}k\log f$, then \eqref{eq:centralizer-test} gives
\begin{equation}\label{eq:centralizer-growth}
        \log|B_{4U}|\ge TL+cT\log f
\end{equation}
for an absolute $c>0$. We then replace $W$ by $4U$.

Otherwise \Cref{lem:centralizers} gives a set $Y$ of size $N$ with
\[
        L^{19}\le f^{0.9999}\le N\le n^{0.999}.
\]
The set $S_Y=\{w|_Y:w\in C_X\}$ obtained there is symmetric and generates a $16$-transitive action on $Y$. Writing $l=\log N$, we have
\[
        \log_N|S_Y|\ge0.9998k\ge0.9998\cdot0.9999HL\ge Hl,
\]
since $l\le0.999L$. Apply the induction hypothesis on $Y$ at initial radius one. Each letter of $S_Y$ lifts to a word of length at most $2U$ preserving $Y$, and different restrictions give different lifts. Thus
\[
        \bigl|B_{2U\exp(Cl)}\bigr|\ge |A_Y|=N!/2.
\]
Increase $W$ to this radius and keep the laws on $[n]$. The bound
\[
        \log(N!/2)\ge (N/2)\log(N/2)-\log 2\ge LT_0
\]
gives $T\ge T_0$ since $N\ge L^{19}$. Thus an application of induction always ends this range.

\textbf{The first range, $HL\le T<T_0$.}
Put $F_*=\exp(A^2)$. At the start of each step let $F$ be the maximum number of fixed points of a nonidentity element of $B_{WL^{20}}$, and denote the largest retained degree of accuracy by $D$. Use the values of $W,T,D$ at the start of the step in the following three cases.

\emph{Case 1.} Suppose $F>F_*$. Obtain accuracy at $D'=\floor{(1-\eta)T}$ at radius $V\ge W$. If $F>n^{0.999}$, apply \Cref{lem:fixed-points} at radius $\max\{V,WL^{20}\}$ to obtain a word fixing $n^{0.98}\le f\le n^{0.999}$ points. Use $k=D'$ in \eqref{eq:centralizer-test}. Indeed, $T-k\le\eta T+1$ and $\log f\ge0.98L$.

If $F\le n^{0.999}$, set $f=F$. Apply \Cref{lem:extra-coordinate} to the original ball $B_W$ and the law at radius $V$ to obtain all images on
\[
        k=\floor{T-1}-\ceil{10^4\log f}
\]
points. Here $T-k\le3+10^4\log f$. Since $T\ge HL$ and $\log f\le L$, taking $H$ sufficiently large ensures both $k\ge0.9999T$ and $(T-k)L\le10^{-8}k\log f$.

In both cases $f\ge F_*\ge L^{20}$ and $k\le T_0\le f^{1/3}$ for large $n$. Thus \eqref{eq:centralizer-test} holds at a radius $U=VL^{O(1)}$. Either induction ends this range or \eqref{eq:centralizer-growth} increases $T$ by a factor at least $1+cA^2/L$.

\emph{Case 2.} Suppose $F\le F_*$ and $D<(1-L^{-1/2})T$. Obtain accuracy at $D'$ as above. Apply \Cref{lem:extra-coordinate} with the bound $F_*$ and the original ball $B_W$. This gives a mixing law on
\[
        k=\floor{T-1}-\ceil{10^4 A^2}
\]
points. Its transition matrix has the form $(J+Q)/2$, where $J$ is uniform averaging and $Q$ is doubly stochastic. Since $JQ=QJ=J$, its $b$th power is $(1-2^{-b})J+2^{-b}Q^b$. Taking $b=\ceil{10k/\log 2}$ independent steps and symmetrizing therefore gives accuracy at $k$. The additional multiplier in radius is $L^{O(1)}$ since $k\le T_0$. Increase $W$ to include this law and retain the highest degree achieved. As $T\ge HL$,
\[
        k\ge (1-\tfrac12 L^{-1/2})T\ge (1+\tfrac12 L^{-1/2})D
\]
for large $n$.

\emph{Case 3.} Suppose $F\le F_*$ and $D\ge(1-L^{-1/2})T$. In this case we use only a constant factor increase in radius. Put
\[
        m=\floor{T-1},\qquad j=m-\ceil{10^4\log L},
        \qquad \mu=\operatorname{Unif}(B_W),\qquad \nu=\mu*\sigma,
\]
where $\sigma$ is the retained law at degree $D$. For $i<j$, apply \eqref{eq:conditional-averaging} with $s=1$, $d=D-1$ and $M=M_{\mu,m}$. Since $(1-d/m)_+\le2L^{-1/2}$ and $m\le T-1$, \eqref{eq:collision} gives
\[
        \|E_i\|_2\le\sqrt{F_*+1}
        \left(2\e^{-10D}+(2L^{-1/2})^{5000\log L}\right)
        \le F_*^{-500}.
\]
The bound in \eqref{eq:invariant-norm} is $O(F_*/n)=o(F_*^{-90})$. Markov's inequality applied to the squared matrix norm therefore gives \eqref{eq:contraction} with $\theta=F_*^{-90}$ outside a proportion at most $F_*^{-800}$ of the prefixes.

Take two independent steps of $\nu$. Start with a uniform ordered $i$-tuple and a uniform extra point outside it, remembering this input when conditioning on the prefix images. With $v_1$ as in \eqref{eq:good-prefixes} and $P$ the underlying set of the initial prefix, we claim that
\[
        \mathbb E\bigl(\|v_1\|^2\mid P\bigr)
        \le\frac{\operatorname{tr}M_{\nu,i}(P)}{n-i}
        \le\frac{F_*+1}{n-i}.
\]
Indeed, before projection the extra image law is a column of the conditional transition matrix. Averaging the squared column norms over outside inputs gives at most the sum over all columns divided by $n-i$, and the orthogonal projection can only decrease the norm. For the trace bound, use $M_{\nu,i}\le K_\sigma D_{m,i}M$ from the proof of \Cref{lem:conditional-averaging}. By \eqref{eq:collision}, $\operatorname{tr}M(Q)\le F_*+n^{1+m-T}\le F_*+1$ for every $m$-set $Q$, and the averaging preserves this upper bound.

The prefix before step two is uniform. If it is good, the conditional expected squared norm after this step is at most $\theta\|v_1\|^2$. The total variation distance on the $n-i$ outside points is at most $\tfrac12\sqrt{n-i}\,\|v_2\|$. Using the trivial bound one for a bad prefix, applying Cauchy--Schwarz on the remaining histories and forgetting the intermediate images, we obtain
\[
        e_i(\nu^{*2})\le F_*^{-800}
               +\tfrac12\sqrt{\theta(F_*+1)}
        \le F_*^{-40}.
\]
Telescoping as in \Cref{sec:extra-coordinate}, the mean total variation error on $j$-tuples is at most $jF_*^{-40}=o(1)$. Since $\nu^{*2}$ is supported on $B_U$ with $U=4W$, some ordered $j$-tuple has more than $(n)_j/2$ images in $B_U$. Write $P$ for its set of entries.

We pass from ordered images to the setwise stabilizer as in Helfgott and Seress~\cite[Lemma~3.7 and the proof of Lemma~3.18]{helf-seress}. Group these images by their underlying sets. Some set receives more than $j!/2$ distinct bijections from $P$. For every permutation $\pi$ of $P$ this family meets its right translate by $\pi$, since both contain more than half of all bijections to the given set. Taking quotients, we can therefore realize every permutation of $P$ by a word in $B_{2U}$ preserving $P$.

Take $Q\subseteq P$ of size $a=\ceil{L}$. Choose $h_1,h_2\in B_{2U}$ inducing on $Q$ an $a$-cycle and a transposition of two consecutive points of the cycle, and fixing $P\setminus Q$ pointwise. Every adjacent transposition on $Q$ is a conjugate of the second permutation by a power of the first of exponent at most $a$. Sorting a list uses at most $\binom a2$ adjacent swaps, so every permutation of $Q$ lifts to an element of $\ang{h_1,h_2}$ of length $O(UL^3)$.

Choose $M_0=\floor{F_*}+1<a!$ distinct permutations of $Q$ and one such lift of each. The factorial inequality follows from $\log(a!)\ge(a/2)\log(a/2)>A^2+1$ for large $n$. Two different lifts agree on at most $F_*$ points, since their quotient is nonidentity and has length less than $WL^{20}$. As $j+M_0^2F_*=o(n)$, there is a point $z\notin P$ having distinct images under all these lifts. In particular its orbit under $\ang{h_1,h_2}$ has size greater than $F_*$.

For each permutation of $P\setminus Q$ choose a lift $v\in B_{2U}$ fixing $Q$ pointwise. Retain at least $(j-a)!/n$ of these lifts with the same image of $z$. On this family the map
\[
        v\longmapsto\bigl(vh_i v^{-1}h_i^{-1}\bigr)_{i=1,2}
\]
is injective. Indeed, equality for $v,v'$ implies that $(v')^{-1}v$ centralizes both $h_i$ and fixes $z$. It then fixes the entire orbit of $z$ and has length at most $4U\le WL^{20}$, so it is the identity by the definition of $F$.

Both coordinates of the map fix $P$ pointwise, as the restrictions of $v$ and $h_i$ to $P$ have disjoint supports. At least one coordinate takes at least $((j-a)!/n)^{1/2}$ distinct values in $B_{8U}$. Multiplying these values on the left by representatives of the distinct tuple images gives distinct products. Hence
\[
        |B_{9U}|\ge\frac{(n)_j}{2}\left(\frac{(j-a)!}{n}\right)^{1/2}.
\]
For large $H$ we have $j-a\ge T/2$, so $\log((j-a)!)\ge (T/4)\log(T/4)$. On the other hand $\log(n)_j=jL-O(j^2/n)$ and $(T-j)L=O(L\log L)$. Since $T\ge HL$, taking $H$ sufficiently large yields
\[
        \log|B_{9U}|\ge TL+c'T\log L
\]
for an absolute $c'>0$. We replace $W$ by $9U=36W$.

\textbf{Cost of the first range.}
Before the last step in this range, $\log T$ can increase by only $O(A)$. Thus Case~1 occurs $O(L/A)$ times and Case~3 occurs $O(L)$ times, by their respective growth factors $1+cA^2/L$ and $1+c'A/L$. Case~2 occurs $O(\sqrt L\,A)$ times, since each occurrence increases the retained degree by a factor at least $1+\tfrac12 L^{-1/2}$ and these degrees are at most $T_0$. Apart from the full increments already counted and the cost of induction, Cases~1 and~2 cost $O(A)$ each and Case~3 costs $O(1)$ each time. Their total cost is therefore $O(L)$.

\textbf{Completion of the induction.}
As soon as $T\ge T_0$, use the degree increases above to obtain a symmetric law accurate at $D_*=\ceil{L^4}$. This is permissible since $D_*\le (1-\eta)T$ and $D_*\le n^{0.001}$. The logarithmic radius cost is $O(L)$. If a word of small support occurs we use \Cref{prop:small-support}. Otherwise, at the resulting radius $U$, both $T(U)\ge4D_*$ and the accuracy hypothesis of \Cref{prop:precision} hold. That proposition gives $A_n$ at a further logarithmic cost of $O(L)$.

The only possible application of induction ends the range $HL\le T<T_0$ and has cost $C\log N\le0.999CL$. All other costs sum to at most $C_3L$ for an absolute constant $C_3$ independent of $C$. Thus the logarithm of the total radius multiplier is at most
\[
        (C_3+0.999C)L\le CL
\]
on taking $C\ge2000C_3$. This completes the induction.
\end{proof}

\section{Moving ordered tuples using an element of large order}\label{sec:large-order}

We now return to a symmetric generating set $S$ of $A_n$. Put $L=\log n$ and, for $0\le j\le n-2$, write
\[
        D(j)=\max_{X,Y\in\Omega_j}\min\{\ell_S(g):gX=Y\}.
\]
A prescribed map of one tuple to another extends to an even permutation, since we can correct the parity on two unused points. Thus $D(j)$ is finite. It is nondecreasing in $j$, as we can extend both tuples by one point.

\begin{prop}\label{prop:large-order}
Fix $C'>0$ and put $K=\ceil{C'L}$. Suppose $n$ is sufficiently large in terms of $C'$ and some $h\in B_R$ has order greater than $n^2$. Then either there is a word of small support in a ball of radius $Rn^{O_{C'}(1)}$ or
\[
        D(K)\le Rn^{O_{C'}(1)}.
\]
\end{prop}

To match the last entry of a tuple, we shall move all but at most four of the entries already matched to fixed points of a power of $h$. We need two estimates. The first lets us move the remaining entries away from a small exceptional set. The second gives a power of $h$ with enough fixed points for this construction.

\begin{lem}\label{lem:avoidance}
Let $\mathcal D\subseteq\Sym(X)$ contain $\id$, where $|X|=N$. Suppose that for each $x,y\in X$ there is some $a\in\mathcal D$ with $ax=y$. Let $U,V\subseteq X$ with $|U|=u$ and $0<u|V|<N$. There is a product $g$ of at most
\[
        1+\ceil{\frac{u\log N}{\log\bigl(N/(u|V|)\bigr)}}
\]
members of $\mathcal D$ such that $gU\cap V=\varnothing$.
\end{lem}

\begin{proof}
Put $\mathcal H_i=\{aU:a\in\mathcal D^i\}$, with $\mathcal D^0=\{\id\}$, and let $\Delta_i$ be the maximum number of members of $\mathcal H_i$ containing any one point. Each point lies in at least $\Delta_i$ members of $\mathcal H_{i+1}$. Indeed, a member of $\mathcal D$ taking a point of maximum degree to the given point takes the sets through the former to distinct sets through the latter. If $V$ meets every member of $\mathcal H_{i+1}$, counting incidences gives
\[
        N\Delta_i\le u|\mathcal H_{i+1}|\le u|V|\Delta_{i+1}.
\]
Since $\Delta_0=1$ and $\Delta_i\le\binom{N-1}{u-1}\le N^{u-1}$, this increase cannot persist for the stated number of steps.
\end{proof}

\begin{lem}\label{lem:many-fixed-points}
For each $C\ge1$ there is a constant $B=B(C)\ge1$ such that, for all sufficiently large $n$, every $h\in S_n$ has a power $h^Q$ satisfying
\[
        1\le Q\le n^B,\qquad |\Fix(h^Q)|\ge C\sqrt{n\log n}.
\]
\end{lem}

\begin{proof}
We first prove the special case of Selberg's upper-bound sieve~\cite{selberg} that we need. For the general form of the quadratic weights below see Friedlander and Iwaniec~\cite[Section~1, (1.6)--(1.8)]{friedlander-iwaniec}. For $y,z\ge2$ and $X\ge y^8$ we have
\begin{equation}\label{eq:sieve}
        \bigl|\{1\le m\le X:\text{no prime in }[z,y]\text{ divides }m\}\bigr|
        \ll X\frac{\log(2z)}{\log y},
\end{equation}
where $m$ runs over integers and the implied constant is absolute. We can assume $z\le y$.

Let $\mathcal D$ be the set of squarefree integers at most $y$ with all prime factors in $[z,y]$, including $1$. For a squarefree integer $d$ with $k$ prime factors put $\mu(d)=(-1)^k$ and $\varphi(d)=\prod_{p\mid d}(p-1)$, where $p$ runs over primes. Set
\[
        J=\sum_{l\in\mathcal D}\frac1{\varphi(l)},\qquad
        a_l=\frac{\mu(l)}{J\varphi(l)},\qquad
        \lambda_d=d\sum_{\substack{l\in\mathcal D\\d\mid l}}\mu(l/d)a_l.
\]
Then $\lambda_1=1$ and $|\lambda_d|\le d$, since $\sum_l|a_l|=1$. Also
\[
        \sum_{\substack{d\in\mathcal D\\l\mid d}}\frac{\lambda_d}{d}
        =\sum_{\substack{k\in\mathcal D\\l\mid k}}a_k
          \sum_{l\mid d\mid k}\mu(k/d)=a_l.
\]
The inner sum vanishes for $k\ne l$ by expanding $\prod_{p\mid k/l}(1-1)$.

For every $m$ counted in \eqref{eq:sieve}, the only member of $\mathcal D$ dividing $m$ is $1$. The count is therefore at most
\begin{align*}
        \sum_{m\le X}\left(\sum_{\substack{d\in\mathcal D\\d\mid m}}\lambda_d\right)^2
        &=X\sum_{d,e\in\mathcal D}\frac{\lambda_d\lambda_e}{\operatorname{lcm}(d,e)}
          +O(y^4)\\
        &=X\sum_{l\in\mathcal D}\varphi(l)a_l^2+O(y^4)
          =\frac XJ+O(y^4).
\end{align*}
Indeed, the rounding error is at most $(\sum_d|\lambda_d|)^2\le y^4$. For the second equality we used
\[
        \frac1{\operatorname{lcm}(d,e)}
        =\frac{\gcd(d,e)}{de}
        =\frac1{de}\sum_{l\mid\gcd(d,e)}\varphi(l),
\]
which follows by expanding $\prod_{p\mid\gcd(d,e)}(1+(p-1))$.

The sum of $1/m$ over all positive integers whose distinct prime factors have product $l$ is $\prod_{p\mid l}\sum_{i\ge1}p^{-i}=1/\varphi(l)$. Splitting each $m\le y$ into the part supported on primes below $z$ and the remaining part, we obtain
\[
        \log y\le\sum_{m\le y}\frac1m
        \le J\prod_{p<z}(1-p^{-1})^{-1}.
\]
To bound the product, put $s=1+1/\log z$. Expanding geometric series and comparing the resulting sum with an integral gives
\[
        \prod_{p<z}(1-p^{-s})^{-1}\le\sum_{m\ge1}m^{-s}\le1+\log z.
\]
Moreover,
\[
        \sum_{p<z}\log\frac{1-p^{-s}}{1-p^{-1}}
        \le\sum_{p<z}\frac{\log p}{(p-1)\log z}
        \le\frac4{z\log z}\sum_{p<z}\floor{\frac zp}\log p
        \le4.
\]
Here $1-p^{1-s}\le(s-1)\log p$, $1/(p-1)\le4\floor{z/p}/z$, and the last sum is at most $\log(\floor{z}!)$ by counting the multiples of each prime. Thus $J\gg\log y/\log(2z)$. Since $X\ge y^8$, this proves \eqref{eq:sieve}.

We now apply the estimate to the cycle lengths of $h$. Put $W=C\sqrt{nL}$ and let $w_d$ count the points in cycles of length $d$. Fix a large integer $R_0\ge2$ depending only on $C$. Suppose that $|\Fix(h^Q)|<W$ for every $1\le Q\le n^{2R_0}$. Taking $Q=d$ gives $d\le w_d<W$ for every occurring length. Group these lengths according to
\[
        \frac W{2r}\le w_d<\frac Wr,\qquad r=1,2,4,\ldots.
\]
For $r\le R_0$ there are fewer than $2r$ lengths in the group. Otherwise the product of any $2r$ of them is at most $n^{2R_0}$ and the corresponding power fixes at least $W$ points. These groups account for $O_{R_0}(W)$ points. For $r>L$ each group accounts for at most $(W/r)^2$ points, since $d<W/r$. Their total contribution is $O(W^2/L^2)$.

Fix $R_0<r\le L$ and put $y=\exp(L/(100r))$. If $y<2$, then $r\gg L$, so $(W/r)^2\ll W^2/(rL)$. Otherwise, by \eqref{eq:sieve}, at most
\[
        O\left(\frac Wr\frac{\log(2r^4)}{\log y}\right)
        =O\left(\frac{W\log(2r)}L\right)
\]
of the lengths in this group have no prime factor in $[r^4,y]$. For each remaining $d$ write $d=ap$, where $p$ is its largest prime factor in this interval. A given $a$ occurs fewer than $2r$ times. Indeed, if $ap_1,\ldots,ap_{2r}$ were distinct lengths in the group, then
\[
        Q=a\prod_{i=1}^{2r}p_i\le ny^{2r}\le n^2
\]
would be divisible by all of them, so $h^Q$ would fix at least $W$ points.

Group the primes $p$ into intervals $[P,2P)$ with $P=2^i r^4\le y$ and $i\ge0$. In each such interval we have $a\le W/(rP)$, and $a$ has no prime factor in $[2P,y]$ by the choice of $p$. Both applications of \eqref{eq:sieve} are valid since $W/r\ge\sqrt{n/L}\ge y^9$ for large $n$. Thus the number of remaining lengths is
\[
        \ll 2r\sum_P\frac{W}{rP}\frac{\log(4P)}{\log y}
        \ll \frac{rW}{L}\frac{\log(2r)}{r^4}.
\]
Multiplying the two bounds for the number of lengths by $W/r$ and summing over the powers of two gives
\[
        n=\sum_d w_d
        \le O_{R_0}(W)+O\left(\frac{W^2}{L^2}\right)
           +O\left(\frac{W^2}{L}\frac{\log(2R_0)}{R_0}\right).
\]
The last implied constant is absolute. Since $W^2/L=C^2n$, we may choose $R_0$ so that the last term is at most $n/2$. The first two terms are then $o(n)$, a contradiction. This proves the lemma with $B=2R_0$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:large-order}]
Put $C_0=2\sqrt{C'+1}$ and $M=C_0\sqrt{nL}$. By \Cref{lem:many-fixed-points} we can choose $1\le Q_0\le n^E$ with $|\Fix(h^{Q_0})|\ge M$, where $E$ depends only on $C'$. Throughout the proof the constants in the word lengths may depend on $C'$.

Write $m=\operatorname{ord}(h)$. For each prime $p\mid m$, let $p^{a_p}$ be the exact power of $p$ dividing $m$ and put
\[
        V_p=\{x\in[n]:p^{a_p}\text{ divides the length of the cycle of }h
                       \text{ containing }x\}.
\]
We use the order argument of Babai and Seress~\cite[Lemma~3]{bs87} in the form given in~\cite[Section~1, (1)--(2)]{babai-seress}. A cycle length divides $m/p$ precisely when it is not divisible by $p^{a_p}$, so $\supp(h^{m/p})=V_p$. At each point $x$ the product of the prime powers $p^{a_p}$ for which $x\in V_p$ divides its cycle length. Taking logarithms and summing over $x$ gives
\begin{equation}\label{eq:prime-powers}
        \sum_{p\mid m}|V_p|\log(p^{a_p})\le nL.
\end{equation}
Since $\log m>2L$, some $V_p$ has size less than $n/2$. If $m\le n^{E+100}$, then $h^{m/p}$ is a nonidentity word of length at most $Rn^{E+100}$ with this support. We can therefore assume that $m>n^{E+100}$ and that $B_{Rn^{E+1}}$ contains no word of small support.

The exponent $m/p$ can now be too large for our length bound. Instead, we shall choose one cycle on which to move a point, and arrange that the points we have to fix lie on cycles whose lengths have a small least common multiple. This will allow us to obtain both actions by a single short power of $h$.

\textbf{Step 1. Choosing a power of $h$.}
We need many fixed points and an upper bound on the total number of cycles. Write
\[
        \rho(Q)=|\Fix(h^Q)|/n.
\]
Start with $Q=Q_0$ and put $\rho=\rho(Q)$. While $\rho<2^{-100}$ and there is a positive integer $j\le\rho^{-1/4}$ with $\rho(Qj)>\sqrt\rho$, replace $Q$ by $Qj$ and update $\rho$. At each replacement $\log(1/\rho)$ decreases by a factor greater than two and $\log j\le\frac14\log(1/\rho)$. Thus the process stops and the sum of all the $\log j$ is at most $\frac12\log(n/M)\le L/4$. In particular $Q\le n^{E+1}$ throughout. As $m>Q$, the power $h^Q$ is nonidentity, and the assumption on $B_{Rn^{E+1}}$ gives $\rho<0.49$.

For the final value of $Q$ put $a=h^Q$, $F=\Fix(a)$ and $q=\log(1/\rho)$. Let $n\alpha$ be the number of cycles of $a$, including its fixed points. Then $\alpha\le(1+\rho)/2<3/4$. If $\rho<2^{-100}$, the stopping rule gives
\[
        \alpha\le \rho^{1/4}+\sum_{j\le\rho^{-1/4}}\frac{\rho(Qj)}j
        \le \rho^{1/4}+(1+q)\sqrt\rho
        \le \rho^{1/5}.
\]
Indeed, cycles longer than $\rho^{-1/4}$ contribute at most $\rho^{1/4}$ to $\alpha$, and all points in cycles of length $j$ are fixed by $a^j$.

Take $t=\ceil{L/(10q)}$. We have $t=O(L)$ and, for an absolute $c_1>0$,
\begin{equation}\label{eq:cycles}
        n\rho^{t+1}\ge C_0^2 L,\qquad \alpha^t\le n^{-c_1}.
\end{equation}
For the first inequality, if $q\ge L/10$, then $t=1$ and $n\rho^2\ge M^2/n$. Otherwise $(t+1)q\le3L/10$. For the second inequality, if $\rho<2^{-100}$, then $\alpha^t\le\exp(-qt/5)\le n^{-1/50}$. In the other case $q\le100\log 2$, and we use $\alpha<3/4$.

The prime powers $p^{a_p}$ dividing $Q$ contribute at most $\log Q\le(E+1)L$ to $\log m$. The others contribute more than $99L$. By \eqref{eq:prime-powers} we may therefore choose $p$ with $p^{a_p}\nmid Q$ and $|V_p|\le n/98$. In particular $F\cap V_p=\varnothing$. Choose a cycle of $h$ of length $J$ divisible by $p^{a_p}$, choose $x_0$ on this cycle and put $y_0=h^{J/p}x_0$. Then $x_0$ and $y_0$ are distinct members of $V_p$.

\textbf{Step 2. Averaging over cycles.}
Put $Y=[n]\setminus\{x_0,y_0\}$ and $N=|Y|=n-2$. We shall find sets $C\subseteq F$ and $\mathcal B\subseteq Y$ with
\[
        |C|\ge K,\qquad |\mathcal B|\le n^{1-c_1/2}
\]
such that any set of at most four points of $Y\setminus\mathcal B$ can be sent disjointly from $V_p$ by a word of length $Rn^{O(1)}$ fixing $C\cup\{x_0,y_0\}$ pointwise.

Fix distinct $u,v\in F$. Independently choose $w_1,\ldots,w_t$ according to the law of \Cref{lem:tuple-walk} for $k=4$, conditioned on $w_i u=x_0$ and $w_i v=y_0$. For $b=1,2$, the probability of any $b$ further prescribed distinct images on the remaining points is $(1+O(n^{-3}))/(N)_b$, by dividing the estimate for $b+2$ points by that for two. Put
\[
        a_i=w_i a w_i^{-1},\qquad C=F\cap\bigcap_{i=1}^t w_i F.
\]
Each $a_i$ fixes $x_0,y_0$ and $C$ pointwise. Write $f=|F|$. Since $F\subseteq Y$, the probability that $b$ given distinct points of $F$ lie in $w_iF$ is $(1+O(n^{-3}))(f-2)_b/(N)_b$. Independence gives
\[
        \mathbb E (|C|)_b
        =(f)_b\left((1+O(n^{-3}))\frac{(f-2)_b}{(N)_b}\right)^t
        =(1+o(1))(n\rho^{t+1})^b
        \qquad(b=1,2),
\]
where we used $t=O(L)$ and $f\ge M$. By \eqref{eq:cycles}, $n\rho^{t+1}\ge C_0^2L\ge2K$ for large $n$. Thus $\operatorname{Var}(|C|)=o((\mathbb E|C|)^2)$ and $|C|\ge K$ with probability $1-o(1)$.

On real functions on $Y$ with the counting inner product let $P_i$ average over each cycle of $a_i$. This is the orthogonal projection onto functions constant on these cycles. First consider a uniform permutation $w_i$ subject to the same two image conditions. By symmetry on $Y$ the expected projection has constant diagonal and constant off-diagonal entries. It fixes the constants and has trace $n\alpha-2$, since the two omitted points are fixed. Its eigenvalue on the mean-zero subspace is therefore
\[
        \frac{n\alpha-3}{N-1}\le\alpha.
\]
For $x,y\in Y$ the entry $P_i(x,y)$ is zero unless $w_i^{-1}x$ and $w_i^{-1}y$ lie on a common cycle of $a$, in which case it is the reciprocal of the length of that cycle. Thus this nonnegative entry depends on at most two preimages. Under our actual law its expectation differs from the uniform conditional expectation by a relative error $O(n^{-3})$. The difference of the expected matrices is symmetric with absolute row sums $O(n^{-3})$, so its operator norm is $O(n^{-3})$. For every mean-zero vector $z$ we obtain
\[
        \mathbb E\|P_i z\|^2
        =\langle z,(\mathbb E P_i)z\rangle
        \le(\alpha+O(n^{-3}))\|z\|^2.
\]

Put $V=V_p\cap Y$, $\eta=|V|/N$ and $P=P_t\cdots P_1$. The projections preserve means. Applying the last estimate successively, using independence and \eqref{eq:cycles}, gives
\[
        \mathbb E\|P\mathbf 1_V-\eta\mathbf 1\|^2
        \le(\alpha+O(n^{-3}))^t|V|
        \le 2n^{1-c_1},
\]
since $\alpha\ge\rho\ge M/n$ and $t=O(L)$. Define
\[
        \mathcal B=\{z\in Y:(P\mathbf 1_V)(z)>1/5\}.
\]
As $\eta<1/50$, each point of $\mathcal B$ contributes at least $(1/5-1/50)^2$ to the squared norm. Hence $\mathbb E|\mathcal B|=O(n^{1-c_1})$. By Markov's inequality we can fix a choice of the $w_i$ for which $|\mathcal B|\le n^{1-c_1/2}$ and $|C|\ge K$.

Choose $j_i$ independently and uniformly modulo the order of $a_i$. Since each such power sends a point uniformly around its cycle,
\[
        (P\mathbf 1_V)(z)=\Pr\bigl(a_1^{j_1}\cdots a_t^{j_t}z\in V\bigr).
\]
For any given set of at most four points of $Y\setminus\mathcal B$, a union bound gives probability at most $4/5$ that one of them lands in $V$. Fix exponents avoiding $V$ on the whole set. Starting from the right, reduce each $j_i$ modulo the least common multiple of the lengths of the cycles of $a_i$ through the current positions of the given points. Each new exponent is at most $n^4$ and the images of the given points are unchanged. All powers still fix $C\cup\{x_0,y_0\}$ pointwise. As $\ell_S(a_i)\le 2\ell_S(w_i)+QR$, the resulting word has length $Rn^{O(1)}$. Its images lie in $Y\setminus V$, as required.

\textbf{Step 3. Matching one more entry.}
Let $4\le j\le K$, let $Z$ be a set of $j-1$ points and let $x,y$ be distinct points outside $Z$. We seek a short word fixing $Z$ pointwise and taking $x$ to $y$. Choose $s=\max\{0,j-5\}$ points of $Z$. A word of length at most $D(s+2)$ sends these points to distinct members of $C$ and sends $x,y$ to $x_0,y_0$, respectively.

Let $X$ be the complement of the $s+2$ prescribed images. The restrictions to $X$ of words of length at most $D(s+3)$ fixing the prescribed images pointwise satisfy the hypothesis on $\mathcal D$ in \Cref{lem:avoidance}. Indeed, we can prescribe one additional image in $X$. Apply the lemma to the set $U$ of images of the remaining at most four points of $Z$ and to $\mathcal B\cap X$. If the latter set is empty there is nothing to do. Otherwise
\[
        \log\frac{|X|}{|U|\,|\mathcal B\cap X|}
        \ge\log\frac{n-O(L)}{4n^{1-c_1/2}}\gg L,
\]
so a bounded number of words suffice to move $U$ off $\mathcal B$. Step~2 now moves its images off $V_p$ while fixing the prescribed images. The product $v_0$ of all these words satisfies
\[
        v_0x=x_0,\qquad v_0y=y_0,\qquad v_0Z\cap V_p=\varnothing,\qquad
        \ell_S(v_0)\le O(1)D(s+3)+Rn^{O(1)}.
\]

Let $d$ be the least common multiple of the cycle lengths of $h$ through $v_0Z$. All but at most four of these lengths divide $Q$, since the selected images lie in $C\subseteq F$. Thus $d\le Qn^4$. Also $p^{a_p}\nmid d$ while $p^{a_p}$ is the exact power of $p$ in $J$. It follows that $\gcd(d,J)$ divides $J/p$. Hence we can solve
\[
        r\equiv0\pmod d,\qquad r\equiv J/p\pmod J,\qquad 1\le r\le dJ.
\]
Indeed, writing $r=dk$ and dividing the second congruence by $\gcd(d,J)$ gives an invertible coefficient of $k$ modulo $J/\gcd(d,J)$. Now $v_0^{-1}h^rv_0$ fixes $Z$ pointwise and sends $x$ to $y$. Its length is at most $2\ell_S(v_0)+RdJ$.

Given two $j$-tuples, first match their initial $j-1$ entries, then correct the last entry if necessary. We have proved
\[
        D(j)\le D(j-1)+O(1)D(\max\{3,j-2\})+Rn^{O(1)}.
\]
The connected graph on ordered triples gives $D(3)\le(n)_3-1\le n^3$. By monotonicity each further step costs at most a constant factor and an additive $Rn^{O(1)}$. Iterating for $K=O_{C'}(\log n)$ steps gives $D(K)\le Rn^{O_{C'}(1)}$.
\end{proof}

\section{Removing small rotations}\label{sec:small-rotations}

We now treat the case in which all elements of a ball of polynomial radius have bounded order. The argument applies to arbitrary finite groups.

\begin{prop}\label{prop:bounded-order}
For every $H>0$ there is a constant $C>0$ such that the following holds for all sufficiently large $n$. Let $T=n^C$ and let $G$ be a group of order at most $n!$ with a symmetric generating set $S$ of size at most $n^3$. If $\diam(G,S)\ge T^{40}$ and every element of $B_T$ has order at most $n^2$, then
\[
        \log |B_T|\ge H(\log n)^2.
\]
\end{prop}

We prove \Cref{prop:bounded-order} at the end of \Cref{sec:dimension}. A large diameter gives an almost invariant vector in the regular representation. We use this vector to construct a random affine isometry. Either a product of independent copies has small probability of returning close to the origin, or we can pass to a space of smaller dimension. To repeat the argument in the smaller space we need a corresponding decrease in the bound on the orders. We first show how to achieve this by controlling words whose linear parts are close to the identity.

Let $V$ be a finite-dimensional real Euclidean space. To each letter $a$ of a finite alphabet we associate an affine isometry
\[
        F_a(x)=U_a x+\beta_a,
\]
where $U_a$ is orthogonal. We give the alphabet a probability distribution of full support and an involution $a\mapsto a^{-1}$ preserving this distribution, with $F_{a^{-1}}=F_a^{-1}$. We call this a \emph{symmetric affine law}. For words $u,v$ we take $F_{uv}=F_u F_v$, so that
\[
        U_{uv}=U_u U_v,\qquad
        \beta_{uv}=\beta_u+U_u\beta_v.
\]
We write $|w|$ for the number of letters in $w$. The \emph{energy} and \emph{drift} of the law are $\mathbb E\|\beta_a\|^2$ and $\|\mathbb E\beta_a\|$, respectively. We use $\|\cdot\|$ for the operator norm of a matrix and $\|X\|_{\mathrm F}^2=\operatorname{tr}(XX^*)$ for the square of its Frobenius norm. We call the orthogonal parts $U_w$ rotations.

\subsection{Compression to a subspace}

Let $P$ be an orthogonal projection such that $\|PU_a-U_aP\|\le\varepsilon<1/2$ for every letter $a$, and suppose that $\|\beta_a\|\le B$. On $PV$ put $R_a=PU_aP|_{PV}$ and define
\[
        U'_a=R_a(R_a^*R_a)^{-1/2},\qquad
        \beta'_a=\tfrac12\bigl(P\beta_a-U'_aP\beta_{a^{-1}}\bigr).
\]
To see that this is well defined, observe that for $x\in PV$ we have $\|R_ax\|^2=\|x\|^2-\|(\id-P)U_ax\|^2$, so the singular values of $R_a$ lie in $[\sqrt{1-\varepsilon^2},1]$. Thus $U'_a$ is orthogonal and $\|U'_a-R_a\|\le\varepsilon^2$. The orthogonal factor of $R_a^*$ is $(U'_a)^*$, as is seen by taking a singular value decomposition. Hence the new maps satisfy the inverse rule. We also have
\[
        \|\beta'_a\|\le B,\qquad
        \|U'_aP-PU_a\|\le 2\varepsilon,\qquad
        \|\beta'_a-P\beta_a\|\le\varepsilon B,
\]
where the last estimate follows from $\beta_a=-U_a\beta_{a^{-1}}$.

For a word $w$ of length $\ell\ge1$ we claim that
\begin{equation}\label{eq:compression}
        \|U'_w-PU_wP\|\le 2\ell^2\varepsilon^2,\qquad
        \|\beta'_w-P\beta_w\|\le 3\ell^2\varepsilon B.
\end{equation}
The first norm is taken on $PV$. For a prefix $u$ of length $i$, telescoping gives $\|PU_u-U_uP\|\le i\varepsilon$. Thus replacing $PU_uU_aP$ by $(PU_uP)(PU_aP)$ costs at most $i\varepsilon^2$, and replacing the last factor by $U'_a$ costs at most $\varepsilon^2$. Summing gives the first estimate. For the second, telescope the one-letter estimate to obtain $\|U'_uP-PU_u\|\le2i\varepsilon$. In the sum for $\beta_w$ the term $U_u\beta_a$ then contributes an error of at most $(2i+1)\varepsilon B$. This proves \eqref{eq:compression}.

\subsection{Words with small rotations}

\begin{lem}\label{lem:small-rotations}
Let $M$ be sufficiently large and $1\le d\le\log M$. Suppose a symmetric affine law in dimension $d$ has energy two, drift at most $M^{-200}$ and $\|\beta_a\|\le B$ for all letters, where $2\le B\le M$. Suppose that for each word $w$ of length at most $M^{30}$ there is an integer $1\le m\le M$ such that
\begin{equation}\label{eq:approximate-order}
        \|U_{w^m}-\id\|\le M^{-500},\qquad
        \|\beta_{w^m}\|\le M^{-200}.
\end{equation}
Then there is a symmetric affine law in some dimension $1\le d_*\le d$ with energy two, drift at most $M^{-150}$ and translations bounded by $2B$, such that
\begin{equation}\label{eq:small-rotation}
        |w|\le M^{10},\quad \|U_w-\id\|\le 1/10
        \quad\Longrightarrow\quad
        \|U_w-\id\|+\|\beta_w\|\le M^{-150}.
\end{equation}
\end{lem}

\begin{proof}
We apply \eqref{eq:compression} repeatedly, writing $d$ for the current dimension. We allow a factor of two in the bounds on the drift and in \eqref{eq:approximate-order} during this procedure. We verify these bounds at the end. The bound $B$ on the translations is preserved at every step.

If $|w|\le M^{30}$ and $m$ is as in \eqref{eq:approximate-order}, every eigenvalue of $U_w$ lies within $4M^{-500}/m$ of an $m$th root of unity. Indeed, writing the eigenvalue as $\exp(\mathrm{i}\theta)$, we use $|\exp(\mathrm{i}t)-1|\ge 2|t|/\pi$ for $|t|\le\pi$ on the representative of $m\theta$ modulo $2\pi$ in this interval. Every nontrivial $m$th root has distance at least $4/m$ from one. Consequently
\begin{equation}\label{eq:near-identity}
        \|U_w-\id\|< M^{-1}
        \quad\Longrightarrow\quad
        \|U_w-\id\|\le4M^{-500},\quad
        \|\beta_w\|\le4M^{-200}.
\end{equation}
For the translation bound, the operator $m^{-1}\sum_{i=0}^{m-1}U_w^i$ is within $4mM^{-500}$ of the identity and sends $\beta_w$ to $\beta_{w^m}/m$.

\textbf{Commutators of small rotations.}
The contraction of commutators near the identity also occurs in the proof of Shalom and Tao~\cite[Section~9, Lemma~9.1]{shalom-tao}. Here we combine this contraction with \eqref{eq:near-identity} and a trace identity to bound the first commutator.

Let $X,Z$ be the rotations of two words of length at most $2M^{10}$, both within $1/10$ of the identity. Put $Z_0=Z$ and $Z_{i+1}=XZ_iX^*Z_i^*$. Since
\[
        \|Z_{i+1}-\id\|=\|XZ_i-Z_iX\|
        \le2\|X-\id\|\|Z_i-\id\|,
\]
we have $\|Z_j-\id\|<M^{-1}$ for $j=\ceil{4\log M}$. The words representing $Z_0,\ldots,Z_j$ have length at most $6M^{10}2^j<M^{15}$. By \eqref{eq:near-identity}, $\|Z_j-\id\|\le4M^{-500}$.

We propagate this last bound backwards to $Z_1$. Put $Y=Z_iXZ_i^*$ and $D=Z_iX-XZ_i$. Expanding both products and using cyclicity of the trace gives
\[
        \operatorname{tr}\bigl(Z_i(X^*Y-YX^*)\bigr)
        =\operatorname{tr}(Z_iDD^*)
        =\operatorname{tr}Z_i-\operatorname{tr}(Z_i^2XZ_i^*X^*).
\]
As $\|Z_i-\id\|\le1/10$, the real part of the middle expression is at least $0.9\|D\|_{\mathrm F}^2$. The absolute value of the first is at most $d\|XY-YX\|=d\|Z_{i+2}-\id\|$, since $Z_{i+1}=XY^*$. If $\|Z_{i+2}-\id\|\le4M^{-500}$, then $\|Z_{i+1}-\id\|=\|D\|<M^{-1}$, so \eqref{eq:near-identity} applies again. We conclude that
\[
        \|XZ-ZX\|\le4M^{-500}.
\]

\textbf{An approximately invariant subspace.}
We stop if no word $w$ of length at most $M^{10}$ satisfies
\[
        M^{-1}\le\|U_w-\id\|\le 1/10.
\]
Otherwise fix such a word and an exponent $m$ as in \eqref{eq:approximate-order}. For each word $s$ of length at most $d$ put
\[
        A_s=F_sF_wF_s^{-1},\qquad
        B_s=\frac1m\sum_{i=0}^{m-1} A_s^i,\qquad B_s(x)=L_sx+b_s.
\]
Let $P_s$ be the orthogonal projection onto the sum of the eigenspaces of the linear part of $A_s$ with eigenvalues at distance less than $M^{-1}$ from one. We take eigenspaces over $\mathbb C$. As conjugate eigenvalues occur in pairs, $P_s$ is real. It has rank less than $d$ by the choice of $w$.

For all $s,t$ under consideration we have
\begin{align}
        \|L_s-P_s\|&\le M^{-497},&
        \|P_sP_t-P_tP_s\|&\le M^{-495},\label{eq:projection-estimates}\\
        \|b_s\|&\le M^{13},&
        \|P_sb_s\|+\|B_sB_t(0)-B_tB_s(0)\|&\le M^{-194}.\label{eq:translation-estimates}
\end{align}
Indeed, on the range of $P_s$ the eigenvalues of the rotation are within $4M^{-500}/m$ of one. On its orthogonal complement the geometric sum for an eigenvalue $z$ is bounded in absolute value by $|1-z^m|/(m|1-z|)\le2M^{-499}$. This proves the first estimate of \eqref{eq:projection-estimates}. The rotations of $A_s,A_t$ are within $1/10$ of the identity and have word length at most $2M^{10}$. By the commutator estimate, interchanging their powers in the averages costs at most $4m^2M^{-500}$. Replacing $L_s,L_t$ by $P_s,P_t$ gives the second estimate.

The word lengths give $\|b_s\|\le M^{13}$. Since $A_s^m=F_sF_{w^m}F_s^{-1}$,
\[
        \|A_s^m(0)\|\le\|\beta_{w^m}\|+\|U_{w^m}-\id\|\|\beta_s\|
        \le3M^{-200}.
\]
Now $A_s^m(0)=mL_sA_s(0)$ and $L_s$ commutes with $P_s$, so $\|P_sA_s(0)\|\le4M^{-200}$ and $\|P_sb_s\|\le4mM^{-200}$. The rotation of $A_sA_tA_s^{-1}A_t^{-1}$ is within $4M^{-500}$ of the identity, so its translation has norm at most $4M^{-200}$ by \eqref{eq:near-identity}. Thus interchanging $A_s$ and $A_t$ in a product of their powers at zero costs at most $5M^{-200}$ per interchange, since all intermediate points have norm at most $M^{14}$. Averaging over the powers gives \eqref{eq:translation-estimates}.

For an ordered list $I$ of at most $d+1$ indices let $P_I$ be the corresponding ordered product of the projections $P_s$. There is an orthogonal projection $Q_I$ with $\|P_I-Q_I\|\le M^{-490}$. In fact, \eqref{eq:projection-estimates} shows that reordering even a doubled list costs at most $4(d+1)^2M^{-495}$. This bounds both $\|P_I-P_I^*\|$ and $\|P_I^2-P_I\|$. Symmetrizing $P_I$ and rounding each eigenvalue to the nearer of zero and one gives the assertion, since $\min(|u|,|u-1|)\le2|u^2-u|$ for real $u$.

If we prepend $s$ to $I$, placing $P_s$ last or first in the product gives
\[
        \|(\id-Q_I)Q_{sI}\|,\
        \|(\id-P_s)Q_{sI}\|\le3M^{-490}.
\]
Projection from the range of $Q_{sI}$ onto the range of $Q_I$ is therefore injective, so the rank cannot increase. If the ranks agree, this map is invertible with inverse norm at most two. Each unit vector in the old range is then within $6M^{-490}$ of a vector of norm at most two in the new range. In particular,
\[
        \|(\id-P_s)Q_I\|\le M^{-488}.
\]

Start $I$ with the empty word as its only index. For $j=1,\ldots,d$, prepend indices of length at most $j$ as long as they strictly lower the rank. Stop at the first $j$ at which no index is added. Such a $j$ exists since the initial rank is at most $d-1$. At this point all indices in $I$ have length at most $j-1$, and $P=Q_I$ satisfies
\[
        \|(\id-P_s)P\|\le M^{-488}\qquad (|s|\le j).
\]
For each letter $a$ and each $s$ in $I$ we have $P_sU_a=U_aP_{a^{-1}s}$. Hence $\|(\id-P_s)U_aP\|\le M^{-488}$. Telescoping over the factors of $P_I$ and using $\|P_I-P\|\le M^{-490}$ yields $\|(\id-P)U_aP\|\le M^{-480}$. Applying this also to $a^{-1}$ gives
\[
        \|PU_a-U_aP\|\le M^{-470}.
\]

\textbf{Energy on the orthogonal complement.}
Let $F$ be the ordered product of the $B_s$ over $I$ and write $F(x)=L_Ix+c$. Each $B_s$ has Lipschitz constant at most one. By \eqref{eq:projection-estimates} and \eqref{eq:translation-estimates}, $\|L_I-P\|\le M^{-488}$ and $\|c\|\le M^{14}$. We claim that
\[
        \|B_s(c)-c\|\le M^{-185}\qquad (|s|\le j).
\]
Indeed, in $B_sF(0)$ we can move $B_s$ past every factor of $F$ at total cost at most $M^{-190}$. For each interchange the difference at zero is bounded by \eqref{eq:translation-estimates}, and the linear parts commute up to $O(M^{-495})$ by \eqref{eq:projection-estimates}. Each suffix sends zero to a point of norm at most $M^{14}$. The remaining difference $F(b_s)-F(0)=L_I b_s$ is bounded using
\[
        \|L_I b_s\|\le
        \bigl(\|L_I-P\|+\|P(\id-P_s)\|\bigr)\|b_s\|+\|P_s b_s\|.
\]
This proves the claim.

Since $B_sF_a=F_aB_{a^{-1}s}$, every factor of $F$ moves $F_a(c)$ by at most $M^{-185}$ as well. Thus $F$ moves each of $c,F_a(c)$ by at most $M^{-182}$. Subtracting and replacing $L_I$ by $P$ gives
\[
        \|(\id-P)(F_a(c)-c)\|\le M^{-180}.
\]
Put $c'=(\id-P)c$. By the commutator bound for $P$ and $U_a$,
\[
        \|(\id-P)\beta_a-(c'-U_ac')\|\le M^{-175}.
\]
Taking expectations and using the drift bound gives $\|\mathbb E(c'-U_ac')\|\le 2M^{-200}+M^{-175}$. Since $\|c'-U_ac'\|^2=2\langle c',c'-U_ac'\rangle$ and $\|c'\|\le M^{14}$, it follows that
\[
        \mathbb E\|(\id-P)\beta_a\|^2\le M^{-150}.
\]

Compress now to $PV$ using \eqref{eq:compression} with $\varepsilon=M^{-470}$. The energy changes by at most $2M^{-150}$ and the drift increases by at most $M^{-460}$. For $w^m$ in \eqref{eq:approximate-order} we have $\ell\le M^{31}$, so the two errors in \eqref{eq:approximate-order} increase by at most $M^{-800}$ and $M^{-390}$, respectively. The dimension decreases strictly, so there are at most $\log M$ such compressions. This verifies the bounds allowed at the start of the proof. In particular, the energy remains above one and the dimension stays positive. At termination \eqref{eq:near-identity} applies to every word in the hypothesis of \eqref{eq:small-rotation}. Multiplying all translations by a common factor $1+O(M^{-140})$ restores energy two and gives the required bounds.
\end{proof}

\section{Growth by reduction of dimension}\label{sec:dimension}

We first bound the probability that a sum of random vectors returns close to the origin when its increments have small second moment in every fixed direction.

Lee, Peres and Smart~\cite[Theorem~1.1]{lee-peres-smart} give a related small-ball estimate for Hilbert space martingales with bounded increments and prescribed conditional second moments. Here we allow a small drift and use the bound in each direction to obtain the exponent $p$.

\begin{lem}\label{lem:return-probability}
Let $X_0=0$ in a Euclidean space. Suppose that, conditionally on the past, $X_{j+1}-X_j$ has the distribution of an orthogonal image of a fixed random vector $Y$, where the orthogonal map is determined by the past. Let $p,B\ge1$ and let $m\ge1$ be an integer. If
\[
        \|Y\|\le B,\qquad
        mB\|\mathbb E Y\|\le1/10,\qquad
        \mathbb E\|Y\|^2\ge3/2,\qquad
        \|\mathbb E YY^*\|\le1/(50p),
\]
then, with $u=(100Bp)^4$,
\[
        \Pr(\|X_m\|\le1)\le\left(\frac{u+1}{u+m/2}\right)^p.
\]
\end{lem}

\begin{proof}
Put $Z_j=\|X_j\|^2+u+(m-j)/2$. Condition on the past through time $j$ and write $x=X_j$, $Z=Z_j$ and $W=X_{j+1}-X_j$. The increment of $Z_j$ is
\[
        \Delta=2\langle x,W\rangle+\|W\|^2-1/2.
\]
Since $\|x\|\le mB$, the conditional moments satisfy
\[
        \mathbb E\Delta\ge4/5,\qquad
        \mathbb E\Delta^2\le\frac{8\|x\|^2}{50p}+2(B^2+1)^2\le\frac{Z}{5p}.
\]
Also $p|\Delta|/Z\le p(2B/\sqrt u+(B^2+1)/u)\le1/100$. Taylor's formula gives $(1+z)^{-p}\le1-pz+2p^2z^2$ for $p|z|\le1/100$. It follows that
\[
        \mathbb E(Z+\Delta)^{-p}
        \le Z^{-p}\left(1-\frac{4p}{5Z}+\frac{2p}{5Z}\right)
        \le Z^{-p}.
\]
Iterating and using $Z_m\le u+1$ on $\{\|X_m\|\le1\}$ proves the assertion.
\end{proof}

Fix a sufficiently large absolute constant $A_0\ge10^{30}$. Let $D\ge1$ be a real parameter with $\log M\ge A_0D$. For now the ambient dimension may be arbitrary. Consider a symmetric affine law such that
\begin{equation}\label{eq:energy}
        \mathbb E\|\beta_a\|^2=2,\qquad
        \|\beta_a\|\le M,\qquad
        \|\mathbb E\beta_a\|\le M^{-100000}.
\end{equation}
Assume that for every word $w$ of length at most $M^{100}$ there is an integer $1\le m\le M$ such that
\begin{equation}\label{eq:short-powers}
        \|U_{w^m}-\id\|+\|\beta_{w^m}\|\le M^{-100000}.
\end{equation}
We will also consider the condition
\begin{equation}\label{eq:rotation-gap}
        |w|\le M^{30000},\quad \|U_w-\id\|\le1/10
        \quad\Longrightarrow\quad
        \|U_w-\id\|+\|\beta_w\|\le M^{-100000}.
\end{equation}
In dimension $D$, condition \eqref{eq:rotation-gap} implies \eqref{eq:short-powers}. Indeed, in a fixed complex eigenbasis of $U_w$ partition each of the $D$ eigenvalue circles into $100$ equal arcs. Among the powers with exponents $0,\ldots,100^D$, two have eigenvalues in matching arcs in every coordinate. Their exponent difference $m$ satisfies $1\le m\le100^D\le M$ and $\|U_{w^m}-\id\|\le 2\pi/100$. Since $|w^m|\le M^{101}$, \eqref{eq:rotation-gap} applies.

\subsection{The reduction step}

\begin{lem}\label{lem:dimension-reduction}
Suppose $D>10^{14}$, $\log M\ge A_0D$, and a symmetric affine law satisfies \eqref{eq:energy} and \eqref{eq:short-powers}. Then at least one of the following holds.
\begin{enumerate}
    \item For some positive even integer $\ell\le M^{22000}$, a word $w$ consisting of $\ell$ independent letters satisfies
    \[
        \Pr(\|\beta_w\|\le1)\le M^{-D/10^{13}}.
    \]
    \item With $M'=M^{1/10^8}$, there is a symmetric affine law in some positive integer dimension $D'\le D/10^9$ satisfying \eqref{eq:energy} and \eqref{eq:rotation-gap} with $M',D'$ in place of $M,D$.
\end{enumerate}
\end{lem}

\begin{proof}
Let $t=\floor{M^{2000}}$, $s=\floor{M^8}$ and put
\[
        K=\mathbb E\beta_a\beta_a^*,\qquad
        \mathcal T(X)=\mathbb E U_aXU_a^*,\qquad
        H_t=\frac1t\sum_{i\ge0}(1-1/t)^i\mathcal T^i(K),\qquad
        h=\|H_t\|.
\]
Both $K$ and $H_t$ are positive semidefinite with trace two.

Erschler and Ozawa~\cite[proof of Theorem~A, p.~564]{erschler-ozawa} average the second moment operator of a harmonic cocycle under conjugation and use spectral projections of the limit to obtain invariant subspaces. Here the geometric average $H_t$ lets us find an approximately invariant subspace at a prescribed scale.

Let $g_i=a_1\cdots a_i$ for independent letters $a_j$, with $g_0$ the empty word, and set $Y_i=\beta_{g_i}/\sqrt i$ for $i\ge1$. For $1\le i\le t$ we have
\begin{equation}\label{eq:block-covariance}
        \|\mathbb E Y_i\|\le\sqrt i\,M^{-100000},\qquad
        \mathbb E Y_iY_i^*=\frac1i\sum_{j=0}^{i-1}\mathcal T^j(K)+O(M^{-98000}),
\end{equation}
where the error is in trace norm, the sum of the singular values. To see this, put $b=\mathbb E\beta_a$ and
\[
        Z_i=\sum_{j=0}^{i-1}U_{g_j}(\beta_{a_{j+1}}-b).
\]
The summands have conditional mean zero given the preceding letters. Thus all cross terms have mean zero, and
\[
        \mathbb E Z_iZ_i^*=\sum_{j=0}^{i-1}\mathcal T^j(K-bb^*),\qquad
        \mathbb E\|Z_i\|^2\le2i.
\]
Since $\|Y_i-Z_i/\sqrt i\|\le\sqrt i\,M^{-100000}$ and the trace norm of $xy^*$ is $\|x\|\|y\|$, Cauchy--Schwarz gives \eqref{eq:block-covariance}. In particular $\mathbb E\|Y_t\|^2=2+o(1)$. As $(1-1/t)^{t-1}\ge\e^{-1}$ and all the matrices $\mathcal T^j(K)$ are positive semidefinite,
\[
        \|\mathbb E Y_tY_t^*\|\le3h+O(M^{-98000}).
\]

\textbf{The case $h\le10^{10}/D$.}
Let $w_1,w_2,\ldots$ be independent blocks of $t$ letters and let $m$ be the largest even integer at most $t^{10}$. Apply \Cref{lem:return-probability} to
\[
        X_j=\beta_{w_1\cdots w_j}/\sqrt t,\qquad
        Y=Y_t,\qquad p=D/10^{13},\qquad B=M\sqrt t.
\]
The product rule for translations gives the required conditional distribution. By \eqref{eq:block-covariance} we have $mB\|\mathbb E Y\|\le1/10$ and $\|\mathbb E YY^*\|\le 4\cdot10^{10}/D\le1/(50p)$. Since $D\le\log M$, we have $(100Bp)^4\le t^3$. Hence
\[
        \Pr(\|\beta_{w_1\cdots w_m}\|\le1)
        \le\Pr(\|X_m\|\le1)\le t^{-p}\le M^{-p}.
\]
This gives the first alternative with $\ell=mt\le M^{22000}$.

\textbf{The case $h>10^{10}/D$.}
Choose a point of $[h/2,9h/10]$ at distance at least $h^2/100$ from every eigenvalue of $H_t$. This is possible since $h\le2$ and at most $6/h$ eigenvalues exceed $h/3$. The excluded intervals have total length at most $12h/100$. Let $P$ project onto the eigenspaces above the chosen point. Its rank $d$ satisfies
\[
        1\le d\le4/h<D/10^9.
\]
For every rank $d$ orthogonal projection $Q$, $\operatorname{tr}(QH_t)\le\operatorname{tr}(PH_t)$. In an eigenbasis of $H_t$ the diagonal entries of $Q$ lie in $[0,1]$ and sum to $d$, so the maximum is attained by choosing the $d$ largest eigenvalues. Taking $Q=U_a^*PU_a$ and averaging yields $\operatorname{tr}(P\mathcal T(H_t))\le\operatorname{tr}(PH_t)$. As $H_t=K/t+(1-1/t)\mathcal T(H_t)$, we get
\[
        \operatorname{tr}(PK)\ge\operatorname{tr}(PH_t)\ge dh/2,\qquad
        \|H_t-\mathcal T(H_t)\|_{\mathrm F}\le4/t.
\]

By symmetry $\mathcal T$ is a self-adjoint contraction on the space of matrices with inner product $\langle X,Y\rangle=\operatorname{tr}(XY^*)$. Thus $\id-\mathcal T^i\le i(\id-\mathcal T)$ as quadratic forms, by $1-z^i\le i(1-z)$ on $[-1,1]$. It follows that
\begin{align*}
        \mathbb E\|H_t-U_{g_i}H_tU_{g_i}^*\|_{\mathrm F}^2
        &=2\langle H_t,(\id-\mathcal T^i)H_t\rangle\\
        &\le2i\|H_t\|_{\mathrm F}\|H_t-\mathcal T(H_t)\|_{\mathrm F}
        \le16i/t.
\end{align*}
In an eigenbasis of $H_t$, each entry of $H_tU_{g_i}-U_{g_i}H_t$ is the corresponding entry of $U_{g_i}$ times a difference of eigenvalues. For indices on opposite sides of the cut the difference has absolute value at least $h^2/100$. Consequently, for $i\le s$,
\[
        \mathbb E\|PU_{g_i}-U_{g_i}P\|_{\mathrm F}^2
        \le16\cdot10^4h^{-4}i/t\le M^{-1980}.
\]
Since $\operatorname{tr}K=2$, Cauchy--Schwarz now gives
\[
        \bigl|\operatorname{tr}(P\mathcal T^i(K))-\operatorname{tr}(PK)\bigr|
        \le2\mathbb E\|U_{g_i}^*PU_{g_i}-P\|\le2M^{-990}.
\]
By \eqref{eq:block-covariance},
\[
        \mathbb E\|PY_s\|^2\ge dh/2-3M^{-990}.
\]

\textbf{The new letters.}
We take blocks of $s$ letters to bound the translations after decreasing $M$. For every fixed positive integer $p$ there is a constant $C_p$ depending only on $p$ such that
\begin{equation}\label{eq:block-moments}
        \mathbb E\|Y_s\|^{2p}\le C_p.
\end{equation}
In fact, condition on the past through step $i$ and put $x=Z_i$, $W=Z_{i+1}-Z_i$. Then $\|W\|\le2M$ and $\mathbb E\|W\|^2\le2$ conditionally. In the expansion of $\|x+W\|^{2p}$ the linear term in $W$ has conditional mean zero. The terms of degree at least two in $W$ are bounded in absolute value by
\[
        O_p\bigl(\|W\|^2(\|x\|^{2p-2}+\|W\|^{2p-2})\bigr).
\]
Thus the conditional mean of $\|x+W\|^{2p}$ is at most $\|x\|^{2p}+C'_p(\|x\|^{2p-2}+M^{2p-2})$. Summing over the steps and inducting on $p$, starting with $\mathbb E\|Z_i\|^2\le2i$, gives $\mathbb E\|Z_i\|^{2p}\le C''_p i(i+M^2)^{p-1}$. Since $s\ge M^2$, the bound on $\|Y_s-Z_s/\sqrt s\|$ proves \eqref{eq:block-moments}.

Put $M'=M^{1/10^8}$ and condition the block $g=g_s$ on the event
\[
        \|PU_g-U_gP\|\le M^{-800},\qquad
        \|Y_s\|\le (M')^{1/4}.
\]
Both conditions are invariant under inversion. On the excluded event the integral of $1+\|Y_s\|^2$ is at most $M^{-350}$. Indeed, the first condition fails with probability at most $M^{-380}$ and $\|Y_s\|\le M\sqrt s\le M^5$. For the second, \eqref{eq:block-moments} with $p=10^{12}$ bounds the excluded integral by $2C_p(M')^{-(2p-2)/4}$. We choose $A_0$ sufficiently large to absorb this fixed constant.

Take the conditioned blocks as new letters, with affine maps $(U_g,Y_s)$, scaling all translations by $1/\sqrt s$. Compress to $PV$ as in \eqref{eq:compression}. Conditioning changes the first moment and the projected second moment by $O(M^{-350})$, and compression changes each translation from $PY_s$ by at most $M^{-800}(M')^{1/4}$. Thus the resulting law has energy at least $dh/3$, drift at most $M^{-340}$ and translations bounded by $(M')^{1/4}$. Rescale all translations to restore energy two. The scaling factor is at most $\sqrt{6/(dh)}\le(M')^{1/4}$, since $h>10^{10}/D$ and $D\le\log M$.

Each word in at most $M^{30}$ new letters lifts to a word in at most $M^{38}$ old letters. Apply \eqref{eq:short-powers} to the latter and use \eqref{eq:compression} for the corresponding $m$th power in the new letters, with $\ell\le M^{31}$, $\varepsilon=M^{-800}$ and $B=(M')^{1/4}$. The errors before rescaling are at most $2M^{62-1600}$ and $3M^{62-800}(M')^{1/4}$, respectively. Thus \eqref{eq:approximate-order} holds even after rescaling. We may apply \Cref{lem:small-rotations} with parameter $M$ and translation bound $(M')^{1/2}$. Its conclusion gives the second alternative in dimension $1\le D'\le d$, since
\[
        2(M')^{1/2}\le M',\qquad (M')^{30000}<M^{10},\qquad
        M^{-150}<(M')^{-100000}.
\]
\end{proof}

\subsection{Excluding the lower-dimensional case}

\begin{lem}\label{lem:no-small-rotations}
For $\log M\ge A_0D$ there is no symmetric affine law in positive integer dimension $D$ satisfying both \eqref{eq:energy} and \eqref{eq:rotation-gap}.
\end{lem}

\begin{proof}
Suppose such a law exists, and choose one with $D$ minimal over all admissible $M$. For words $v,w$ of length at most $M^{23000}$ write $v\sim w$ if $\|U_v-U_w\|\le1/10$. Applying \eqref{eq:rotation-gap} to $v^{-1}w$ gives
\[
        \|U_v-U_w\|+\|\beta_v-\beta_w\|\le M^{-100000}
        \qquad(v\sim w),
\]
since $\beta_{v^{-1}w}=U_v^*(\beta_w-\beta_v)$. In particular the relation is transitive. Choosing one rotation from each class gives disjoint operator norm balls of radius $1/20$ in the $D^2$-dimensional real matrix space, all contained in the ball of radius $21/20$ about zero. Comparing volumes bounds the number of classes by $21^{D^2}$.

If $D\le10^{14}$, this number is less than $M$. A shortest representative of a class has no two equivalent prefixes. Otherwise we could delete the intervening letters, since right multiplication by the rotation of the remaining suffix preserves the distance. Thus each class has a representative of length less than $M$, and every word of length at most $M^{23000}$ has translation of norm at most $2M^2$. For a product $g_i$ of independent letters the conditional expected increase in $\|\beta_{g_i}\|^2$ in one step is
\[
        2+2\langle\beta_{g_i},U_{g_i}\mathbb E\beta_a\rangle
        \ge2-4M^2M^{-100000}>1.
\]
After $\floor{M^6}$ steps this contradicts the bound $4M^4$ on the squared norm.

Now suppose $D>10^{14}$. As observed above, \eqref{eq:rotation-gap} implies \eqref{eq:short-powers} in dimension $D$. For any positive even $\ell\le M^{22000}$ write a random word of length $\ell$ as $uv^{-1}$, where $u,v$ are independent and identically distributed by symmetry. Their classes coincide with probability at least $21^{-D^2}>M^{-D/10^{13}}$ by Cauchy--Schwarz and $\log M\ge A_0D$. On coincidence $\|U_{uv^{-1}}-\id\|\le1/10$, so \eqref{eq:rotation-gap} gives $\|\beta_{uv^{-1}}\|\le1$. This excludes the first alternative in \Cref{lem:dimension-reduction}. The second contradicts minimality, since $\log M'=(\log M)/10^8\ge A_0D'$ and $D'<D$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:bounded-order}]
Take
\[
        D=\log n,\qquad M=n^{A_0+10^{13}H},\qquad T=M^{30000}.
\]
For sufficiently large $n$ we have $D>10^{14}$. Let $\mu=(\delta_{\id}+\operatorname{Unif}(S))/2$ and let $U_g f(x)=f(g^{-1}x)$ on the real functions on $G$, with counting measure. The operator $\mathbb E_\mu U_a$ is self-adjoint with spectrum in $[0,1]$, since it is the average of the identity and a self-adjoint contraction. Its fixed functions are constant, since a fixed function $f$ satisfies $\mathbb E_\mu\|U_af-f\|^2=0$ and hence is invariant under every generator. On the orthogonal complement of the constants take a unit eigenvector $v$ for the largest eigenvalue $1-\lambda$, where $0<\lambda\le1$.

At time $r=\ceil{T^{40}}-1$ some transition probability is zero by the diameter assumption. The difference between the walk operator at time $r$ and uniform averaging has an entry of absolute value $1/|G|$, so its operator norm satisfies $(1-\lambda)^r\ge1/|G|$. Thus
\[
        \lambda\le\frac{\log|G|}{r}\le M^{-1000000},
\]
using $|G|\le n!$.

Lee and Peres~\cite[Theorem~2.1 and Corollary~2.2]{lee-peres} use translates of an eigenfunction for the second largest eigenvalue to estimate mean square displacement. Here we normalize the differences of translates to obtain energy two. Set $\beta_g=(U_gv-v)/\sqrt\lambda$ for $g\in G$. This satisfies the affine product rule, and
\[
        \mathbb E_\mu\|\beta_a\|^2
        =\frac{2-2\langle v,\mathbb E_\mu U_a v\rangle}{\lambda}=2,\qquad
        \mathbb E_\mu\beta_a=-\sqrt\lambda\,v.
\]
Each atom has mass at least $1/(2n^3)$, so $\|\beta_a\|\le2n^{3/2}\le M$. Hence \eqref{eq:energy} holds. Every word of length at most $M^{100}$ represents an element of $B_T$ and has order at most $n^2\le M$, so \eqref{eq:short-powers} holds with zero error.

Apply \Cref{lem:dimension-reduction}. Its second alternative is excluded by \Cref{lem:no-small-rotations}, since $\log M'\ge A_0D'$. In the first alternative a return to the identity forces $\beta_w=0$. Let $\ell$ be the even length given by this alternative, and write $\pi$ for the distribution of a product of $\ell/2$ independent letters. The first half of the walk and the inverse of the second half are independent with common law $\pi$, by symmetry. Their agreement is exactly the event $w=\id$. Since $\ell/2\le M^{22000}\le T$, the support of $\pi$ lies in $B_T$. Thus Cauchy--Schwarz gives
\[
        1=\left(\sum_{g\in B_T}\pi(g)\right)^2
        \le |B_T|\sum_{g\in B_T}\pi(g)^2
        = |B_T|\Pr(w=\id).
\]
Consequently
\[
        \frac1{|B_T|}\le\Pr(w=\id)\le\Pr(\|\beta_w\|\le1)\le M^{-D/10^{13}},
\]
and $\log |B_T|\ge D\log M/10^{13}\ge H(\log n)^2$, as claimed.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}

\mainthm*

\begin{proof}
Suppose first that $n$ is sufficiently large, and put $L=\log n$. As in the proof of \Cref{lem:tuple-walk}, we may pass to a symmetric generating subset of $S\cup S^{-1}$ of size at most $2\log_2(n!)\le n^3$. Every word in the new generators has at most the same length in the original ones. We use $S$ for this smaller set.

Take $H$ from \Cref{prop:volume-to-diameter} and choose $C_1$ from \Cref{prop:bounded-order} for this value of $H$. Put $M=n^{C_1}$. If $\diam(A_n,S)\le M^{40}$ the result follows. Otherwise we show that either a word of small support occurs at polynomial radius or, for some $R=n^{O(1)}$,
\[
        \log|B_R|\ge HL^2.
\]

If some $h\in B_M$ has order greater than $n^2$, apply \Cref{prop:large-order} with $C'=2H+2$. Unless we obtain a word of small support, we can send a fixed ordered $K$-tuple to every other ordered $K$-tuple at a radius $R=Mn^{O_{C'}(1)}$, where $K=\ceil{C'L}$. Since $K\le n/2$ for large $n$, we have
\[
        |B_R|\ge(n)_K\ge(n/2)^K\ge n^{HL}.
\]
If all elements of $B_M$ have order at most $n^2$, then \Cref{prop:bounded-order} gives the required bound with $R=M$.

The group $A_n$ is $16$-transitive for $n\ge18$. If we have found a word of small support, \Cref{prop:small-support} gives a polynomial bound. In the remaining case $\log_n|B_R|\ge HL$, so \Cref{prop:volume-to-diameter} gives
\[
        \diam(A_n,S)\le R\exp\!\bigl(O(L)\bigr)\le n^C
\]
for an absolute $C$. For the finitely many smaller values of $n$, a shortest path has length at most $|A_n|-1$. Increasing $C$ completes the proof.
\end{proof}

\textbf{The symmetric group.} The same bound follows for $S_n$ by the index-two case of Schreier's lemma (see, for instance,~\cite[Lemma~3.8]{helf-seress}). 
For completeness, we give the short argument.

Let $S=S^{-1}$ be a generating set of $S_n$ and choose an odd permutation $s\in S$. Put
\[
    S'=B_3(S_n,S)\cap A_n.
\]
We claim that $S'$ generates $A_n$. Indeed, let $g=a_1\cdots a_m\in A_n$, where $a_i\in S$.
For $0\le i\le m$, let $t_i=\id$ or $s$ according as $a_1\cdots a_i$ is even or odd. Then
$t_0=t_m=\id$ and
\[
    g=\prod_{i=1}^{m}t_{i-1}a_it_i^{-1}.
\]
Each factor belongs to $S'$, proving the claim.
Consequently,
\[
    \diam(S_n,S)\le 3\diam(A_n,S')+1.
\]
The assertion now follows from \Cref{thm:main}
after increasing the absolute constant $C$.

\section{Concluding remarks}\label{sec:remarks}

The reason for retaining the transition law on tuples can be seen in \eqref{eq:orbit-growth}. With $M=|B_{3W}P|$, grouping the ordered images of $P$ by their underlying sets contributes at most
\[
        \frac1q\log\frac{M}{\binom nk}
        \le\frac{\log(k!)}q\le\frac{T\log T}{q}
\]
to the logarithm of the lower bound. Relative to $\log|B_W|=T\log n$, this contribution can be small when $\log T=o(\log n)$.

Even when the ball grows slowly, we can improve the law on tuples. In \Cref{prop:precision} the improvement is measured by the increase in $\log k$. Once either $k$ or $T$ reaches a fixed power of $n$, the volume estimate of \Cref{sec:last-range} suffices. The resulting logarithmic radius cost is $O(\log n)$, which is the bound needed to close the induction.

\begingroup
\small
\setlength{\parskip}{0pt}
\setlength{\bibsep}{4pt plus 1pt minus 1pt}
\renewcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\pdfbookmark[1]{References}{references}

\endgroup

\end{document}